\documentclass[11pt,a4paper]{article}
\usepackage[width=153mm,height=233mm,top=31mm,headheight=15pt,
            headsep=15pt,footskip=30pt]{geometry}
\usepackage{amsmath,amsthm}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,mathrsfs}
\input{glyphtounicode}
\usepackage{xcolor,enumitem,needspace,fancyhdr}
\usepackage[unicode,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1]{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{163F58}
\definecolor{quiet}{HTML}{455462}
\definecolor{internal}{HTML}{125A69}
\hypersetup{
  pdftitle={Cartier Bounds for Base-Change Kernels in THH Fixed-Point Towers},
  pdfauthor={Rui Hao},
  pdfsubject={Base-change kernels and the arithmetic Frobenius action in characteristic three.},
  pdfkeywords={topological Hochschild homology, de Rham-Witt complex,
               Cartier operator, Jacobian, arithmetic Frobenius},
  colorlinks=true,linkcolor=internal,citecolor=internal,urlcolor=internal,
  pdfdisplaydoctitle=true}
\fancypagestyle{opening}{%
 \fancyhf{}
 \fancyfoot[R]{\small\thepage}}
\setlist[enumerate]{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=2.1em}
\setlist[itemize]{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=1.6em}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheoremstyle{main}{9pt plus 2pt}{9pt plus 2pt}{\itshape}{}%
 {\bfseries\color{accent}}{.}{.5em}{}
\theoremstyle{main}
\newtheorem{mainthm}{Theorem}

\theoremstyle{plain}
\newtheorem{prop}{Proposition}[section]
\newtheorem{lemma}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[prop]{Example}
\newtheorem{remark}[prop]{Remark}
\newcommand{\FF}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\AAf}{\mathbb A}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\sL}{\mathscr L}
\newcommand{\sV}{\mathscr V}
\newcommand{\sB}{\mathscr B}
\newcommand{\sH}{\mathscr H}
\newcommand{\sX}{\mathscr X}
\newcommand{\cK}{\mathcal K}
\newcommand{\cN}{\mathcal N}
\newcommand{\cO}{\mathcal O}
\newcommand{\cC}{\mathcal C}
\newcommand{\calH}{\mathcal H}
\newcommand{\Rrel}{\mathrm{rel}}
\newcommand{\ellr}{\ell_{\Rrel}}
\newcommand{\Cr}{\cC_{\Rrel}}
\newcommand{\per}{\mathrm{per}}
\newcommand{\sep}{\mathrm{sep}}
\newcommand{\ks}{K^{\sep}}
\newcommand{\vk}{\overline K}
\newcommand{\tens}{\otimes_{\Lambda_m}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Div}{\operatorname{Div}}
\newcommand{\divi}{\operatorname{div}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\THH}{\operatorname{THH}}
\newcommand{\holim}{\operatorname*{holim}}
\newcommand{\dlog}{d\log}
\newcommand{\ccoh}{\check H}
\newcommand{\trans}{\mathsf t}
\newcommand{\mbf}[1]{\mathbf{#1}}
\newcommand{\proofpart}[1]{\par\medskip\noindent\textit{#1.}\enspace}
\newcommand{\papername}{Cartier Bounds for Base-Change Kernels\\
                         in THH Fixed-Point Towers}
\begin{document}
\thispagestyle{opening}
\pdfbookmark[0]{Cartier Bounds for Base-Change Kernels in THH Fixed-Point Towers}{title}
\begin{center}
 {\footnotesize\sffamily\color{quiet}27 December 2026\par}
 \vspace{13pt}
 {\fontsize{19}{23}\selectfont\bfseries\color{accent}\papername\par}
 \vspace{11pt}
 {\large Rui Hao\par}
 \vspace{2pt}

\end{center}
\begin{abstract}
We study finite étale base change on the Milnor term of the genuine
fixed-point tower of topological Hochschild homology in characteristic
three. Every kernel class modulo \(3^m\) has a periodic representative,
even with arbitrary paths in the denominator. A Čech description
identifies cyclotomic restriction with arithmetic Frobenius after
descent. On \(\Spec\FF_3[u,v^{\pm1}]\), marked paths correspond to
Galois translations on the generic Jacobian subject to one obstruction
at all vertical divisors. Under explicit ramification hypotheses,
the characteristic polynomial on the three-torsion of the stable
kernel divides that on a space of Cartier-fixed differentials. A
Picard term accounts for multiplicities arising at higher lengths.
For degree-nine covers with monodromy \(\PSL_2(8)\), specified
dihedral inertia and a noncube leading coefficient product, the
stable kernel embeds in \((\Z/9)^2\). For these covers the full
kernel at length one has order at most three. If it is nonzero,
the divisor class \(3[P-Q]\) of the two marked points generates
the rational three-torsion of the generic Jacobian. The kernels
then stabilize by length two at a cyclic group of order three or
nine, with return of order dividing six. The path with entries
\([u]\,d\log[v]\) at odd levels and zero at even levels has exact
order \(3^m\) modulo \(3^m\) after pullback.
\end{abstract}

\section{Introduction}\label{sec:intro}
For a finite étale cover of degree prime to three, the trace detects
divisibility by powers of three. When three divides the degree, the
trace still bounds the exponent of the kernel. We study which classes
gain divisibility after pullback in the derived inverse limit of the
fixed-point tower of \(\THH\). Two maps on the tower play
different roles. Inclusion of fixed points defines the inverse system.
Cyclotomic restriction induces an automorphism of the derived limit.
We call it the \emph{return} and denote it by \(\rho\).

The return makes a finite-dimensional obstruction visible. For a class
on a surface that vanishes after base change, we first find a periodic
representative, then pass to a differential on a curve. The generic
curve records two contributions. One comes from the differential equation
at length one. The other comes from line bundles on the covering surface.
Together they bound the characteristic polynomial of the return at all
depths, including repeated factors. The resulting divisibility is
\[
   \chi\big(\cK_\infty[3],\rho\big)\ \mid\
   \chi\big(\sV_0,\tau\big)
   \qquad\text{in }\FF_3[T],
\]
where \(\tau\) acts by arithmetic Frobenius on a subquotient of the
space of Cartier-fixed forms on the curve. In particular, one
coprimality test can exclude a prescribed return period at every depth.

\vfill
{\footnotesize\color{quiet}\noindent\rule{.24\linewidth}{.35pt}\par
\smallskip\noindent\textbf{Rights notice.} No permission is granted to use this manuscript or supplementary materials for training or fine-tuning AI models without the rights holder’s express written consent.\par}
\newpage

\subsection{The kernel and the return}
Throughout, \(k=\overline{\FF}_3\), \(m\ge1\), \(q=3^m\) and
\(\Lambda_m=\Z/q\). All Witt vectors are \(3\)-typical, and
\(W_j\Omega^\bullet\) denotes the absolute de Rham--Witt complex.
For a smooth affine \(\FF_3\)-algebra \(B\), put
\[
 X_j(B)=\THH(B)^{C_{3^{j-1}}},\qquad
 T(B)=\ker\left(\pi_0\holim_F X_j(B)\longrightarrow
                         \varprojlim_F W_jB\right).
\]
Set \(T_m(B)=T(B)/qT(B)\). The fixed points are genuine,
\(F:X_{j+1}\to X_j\) is inclusion,
and \(R:X_{j+1}\to X_j\) is cyclotomic restriction. On the product
description of the Milnor term, \(\rho\) sends \((x_j)\) to
\((Rx_{j+1})\). For \(X=\Spec B\) we also write \(T_m(X)\).
For a finite étale surjection \(p:X'\to X\), set
\[
  \cK_m(p)=\ker\big(T_m(X)\longrightarrow T_m(X')\big).
\]
Define the following groups on smooth affines, with \(W\Omega^i=\varprojlim_R W_j\Omega^i\),
\[
 Q_m=W\Omega^1/V^mW\Omega^1,\quad
 P_m^{\per}=\bigcup_{r>0}\ker(F^r-1:Q_m\to Q_m),\quad
 \sL_m=\Gm/(\Gm)^q .
\]
The last quotient is a sheaf on the small étale site. All cohomology
of sheaves below uses this site. Write
\[
 E_m=\ker\big(H^1(X_k,\sL_m)\longrightarrow H^1(X'_k,\sL_m)\big).
\]
Let \(\tau\) cube the constants in \(k\) and fix the original algebra,
and let \(\varphi\) denote Witt Frobenius.

\begin{mainthm}[Periodic descent]\label{thm:A}
\bookmark[dest=mainthm.1,level=3]{Theorem A. Periodic descent}
For smooth affine \(X\) of finite type over \(\FF_3\) there are natural
isomorphisms
\begin{equation}\label{eq:A}
 \cK_m(p)\simeq\ccoh^1(X'/X,P_m^{\per})
 \simeq\big(E_m\tens W_m(k)\big)^{\tau\otimes\varphi}.
\end{equation}
The return acts as \(F^{-1}\) on the first description and as
\(1\otimes\varphi^{-1}=\tau\otimes1\) on the second. Each class fixed
by \(\rho^r\) has an \(r\)-periodic representative in the complete
path model. For a cover of constant degree \(d\), with
\(b=\dim_{\FF_3}P_1^{\per}(X'\times_X X')\), one has
\[
 d\,\cK_m(p)=0,\qquad |\cK_m(p)|\le 3^{b\min\{m,\ord_3(d)\}}.
\]
For \(A=\FF_3[u,v^{\pm1}]\) and \(X=\Spec A\), multiplication by
three induces injections \(\cK_m\hookrightarrow\cK_{m+1}\).
Their direct limit \(\cK_\infty\) is finite and attained at a finite stage.
\end{mainthm}

A representative can be periodic even though the sequence witnessing
its vanishing after pullback need have no prescribed period. In
particular, the denominator throughout is the image of the difference
operator on a full product. On \(A\) the map on \(T\) before reduction
is injective. The kernel in \eqref{eq:A} measures the extra divisibility
acquired on \(X'\).

\subsection{Paths with marked coordinates}
From now on, unless specified otherwise, \(X=\Spec A\) and
\(X'=\Spec C\) for a connected finite étale \(A\)-algebra \(C\).
Put \(K_0=\FF_3(u)\), \(K=k(u)\), \(U=X'_k\) and
\(U_\eta=U\times_{\AAf^1_k}\Spec K\), using the coordinate \(u\).
Use \(L=\dlog[v]\) in the Witt complex and \(\ell=\dlog v\) in
ordinary differentials. For \(I=\{e\in\Z_{>0}:3\nmid e\}\), set
\begin{equation}\label{eq:words}
 \sB_m=\left(\prod_{i\ge0}\Lambda_m^{(I)}\right)
        \bigg/\left(\bigoplus_{i\ge0}\Lambda_m^{(I)}\right),
 \qquad
 \alpha(b)_i=\sum_{e\in I} b_{i,e}[u]^eL .
\end{equation}
Row \(i\) is at level \(j=i+1\) and has finite support, with
no uniform degree bound. Read the entries in \(Q_m\) via
\eqref{eq:path}, or lift their coefficients to integers and truncate
at each level before reducing the path class modulo \(q\).
Denote the kernels of \(\alpha\) in
\(T_m(C)\) and \(T_m(C\otimes_{\FF_3[u]}K_0)\) by
\(\cN_m^\circ\) and \(\cN_m^\eta\), respectively. The superscripts
distinguish the full open surface from its generic curve.

\paragraph{The curve hypothesis.}
Assume that \(U_\eta=Y^\circ=Y-\{P,Q\}\), where \(Y/K\) is smooth,
projective and geometrically integral. The map \(v:Y\to\PP^1_K\)
is separable of degree \(n=3^a\), \(a\ge1\), with
\(P,Q\in Y(K)\) and \(\divi_Y(v)=n(P-Q)\).
Thus the map is totally ramified at these two points and étale
elsewhere. Set \(D_0=[P-Q]\) in \(J=\Pic^0_{Y/K}\).
It has order \(n\), since order dividing \(n/3\) would give
\(v=c h^3\) and \(d_{Y/K}v=0\). Use the finite étale isogeny
\(\pi:J\to J'=J/\langle D_0\rangle\).
For a lift \(\pi R_0=z\in J'(K)\) define \(\partial z\) by
\begin{equation}\label{eq:translation}
 gR_0-R_0=-(\partial z)(g)D_0,\qquad
 \mathcal Z_m=\partial\big(J'[q](K)\big).
\end{equation}
Here \(g\in G_K=\Gal(\ks/K)\). Identify cyclic characters by
\(j\bmod n\mapsto j/n\bmod\Z\) and \(j\bmod q\mapsto j/q\bmod\Z\).
This puts \(\mathcal Z_m\) in \(H^1(K,\Lambda_m)\).

\begin{mainthm}[Marked paths and translations]\label{thm:B}
\bookmark[dest=mainthm.2,level=3]{Theorem B. Marked paths and translations}
Under the curve hypothesis, every character in \(\mathcal Z_m\) is
unramified at the finite points of the \(u\)-line. There is a natural
homomorphism
\[
 b_m:\mathcal Z_m\longrightarrow\Pic(U)/q .
\]
Write \(H_m^\eta=\mathcal Z_m\) and \(H_m^\circ=\ker b_m\).
For either superscript, every element of \(\cN_m\) has a unique
purely periodic word modulo finite prefixes, and for every \(r>0\)
\begin{equation}\label{eq:B}
 \cN_m^{\rho^r=1}\simeq
 \Hom_{\Lambda_m,\,\varphi\to\tau}\big(W_m(\FF_{3^r}),H_m\big).
\end{equation}
The right side consists of maps \(h\) satisfying \(h\varphi=\tau h\).
The explicit map from a word to its characters is \eqref{eq:phase}.
The return acts by postcomposition with \(\tau\). Compatible normal
bases give isomorphisms \((\cN_m,\rho)\simeq(H_m,\tau)\)
at all depths. The test for \(b_m(\chi)=0\) uses a single divisor
class over \(K=k(u)\) for all finite fibres.
\end{mainthm}

\subsection{The characteristic polynomial}
Our bound for arbitrary inputs uses two conditions on the projection
of the curve. Write \(V_P=1/v\) and \(V_Q=v\). At \(b=P,Q\) let
\(w\) be a \(K\)-rational uniformizer, \(A_b\) the coefficient of
\(w^{-n}\) in \(V_b\), and \(\delta_b\) the different exponent.
In addition to the curve hypothesis assume
\begin{equation}\label{eq:range}
  n=3^a\ge9,\qquad
  2n\le\delta_b<7n/3-1\quad(b=P,Q),\qquad
  A_\times:=A_PA_Q\notin K^3 .
\end{equation}
Changing a uniformizer multiplies its leading coefficient by an
\(n\)-th power. We require one of the following alternatives.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=2.5em]
\item[\textup{(L)}] At each end there is such a uniformizer for which
the polar part of \(V_b\) equals
\begin{equation}\label{eq:local}
 A_b\left(w^{-n}+
  \sum_{\substack{0<j<n\\3\mid j}} r_{b,j}^3 w^{-j}\right),
 \qquad r_{b,j}\in K .
\end{equation}
At each end some \(j>n/3\) satisfies \(9\nmid j\) and
\(r_{b,j}\ne0\). The indices at the two ends can differ.
\item[\textup{(G)}] Over some finite separable extension \(K'/K\),
the Galois closure of \(K'(Y)/K'(v)\) is the function field of a
smooth projective geometrically integral curve \(Z\). Its Galois
group \(G\) acts over \(K'\), and \(Z/H=Y_{K'}\) over \(K'\)
for a point stabilizer \(H\) in the degree-\(n\) action. All points
of \(Z\) above the two ends are \(K'\)-rational. Every homomorphism
\(G\to\FF_3\) vanishing on \(H\) is zero.
\end{enumerate}
Put \(\ellr=d_{Y/K}\log v\). This form is regular, with order
\(\delta_b-n\) at \(b\). Compute relative Cartier \(\Cr\) on
\(Y_{\vk}\), then impose the specified field of definition. Define
\begin{equation}\label{eq:spaces}
 \begin{split}
 \sV=\{\omega\in H^0(Y_{\ks},\Omega^1_{Y_{\ks}/\ks})\ :\
 &\Cr\omega=\omega,\\[-2pt]
 &g\omega-\omega\in\FF_3\ellr\text{ for all }g\in G_K\},\\
 \sV_0={}&\sV/\FF_3\ellr .
 \end{split}
\end{equation}
The action of \(\tau\) on \(U_\eta\) extends uniquely to \(Y\)
and preserves both marked points. Every extension to
\(\ks\) fixing \(u\) induces the same action on \(\sV_0\), by the
Galois difference condition. Write \(\chi(M,S)=\det(T\,\id_M-S)\) over \(\FF_3\).

\begin{mainthm}[Cartier bound]\label{thm:C}
\bookmark[dest=mainthm.3,level=3]{Theorem C. Cartier bound}
Under the curve hypothesis, \eqref{eq:range} and either \textup{(L)}
or \textup{(G)}, the return satisfies
\begin{equation}\label{eq:C}
 \chi(\cK_\infty[3],\rho)\mid\chi(\sV_0,\tau),\qquad
 \cK_\infty\hookrightarrow(\Z/n)^{\dim_{\FF_3}\sV_0}.
\end{equation}
The divisibility includes multiplicities. The embedding is one of
abelian groups. For every \(r>0\),
\[
 \gcd(T^r-1,\chi(\sV_0,\tau))=1
 \quad\Longrightarrow\quad
 \cK_m^{\rho^r=1}=0\quad\text{for every }m\ge1.
\]
\end{mainthm}

Theorem~\ref{thm:C} applies without a prescribed monodromy group
under the local condition. If the geometric three-rank of \(Y\) is
\(f_Y\), then \(\dim_{\FF_3}\sV_0\le f_Y-1\). In particular,
\(f_Y=1\) forces a zero kernel at every depth. For \(f_Y=2\)
the stable kernel is cyclic with return order dividing
\(2\cdot 3^{a-1}\). A common root of the two polynomials in the
coprimality test gives no converse.

\subsection{A family of degree-nine projections}
Use the curve hypothesis with \(n=9\). Assume that the Galois closure
over \(K(v)\) and its geometric base change have group
\(G=\PSL_2(8)\) in the natural action on nine points. In particular
this holds when the geometric monodromy on the surface is this group
and the generic geometric action is transitive, by normality and
simplicity. Assume that both inertia groups are dihedral of order \(18\), with
lower wild jumps \(1,7\). Thus their lower groups have orders
\(18,9,3,\ldots,3,1\), with order three at indices \(2\) through \(7\).
We retain \(A_\times\notin K^3\). Write \(\lambda\) for the path
\begin{equation}\label{eq:lambda}
 \lambda_j=
 \begin{cases}
 [u]\dlog[v],&j\ \text{odd},\\
 0,&j\ \text{even}.
 \end{cases}
\end{equation}

\begin{mainthm}[Dihedral ramification in degree nine]\label{thm:D}
\bookmark[dest=mainthm.4,level=3]{Theorem D. Dihedral ramification in degree nine}
Under the hypotheses of this subsection, put
\(D_1=3D_0\), \(d_K=\dim_{\FF_3}J[3](K)\) and
\(d_s=\dim_{\FF_3}J[3](\ks)\).
The union \(\mathcal Z_\infty=\bigcup_m\mathcal Z_m\) is cyclic of
order dividing nine. It is zero if \(d_s\ge3\).
The marked kernels on the open surface and on the generic curve
are cyclic of order dividing nine, with \(\rho^6=1\), also after
taking the union by multiplication by three. In particular
\begin{equation}\label{eq:D}
 \ord(\lambda_C\bmod 3^m T(C))=3^m,\qquad
 \cK_\infty\hookrightarrow(\Z/9)^2 .
\end{equation}
For each cover, one of \(18\) and \(24\) is a common period for
representatives of every class in every \(\cK_m\). If
\(\cN_1^\circ\ne0\), the entire stable kernel is cyclic and one
may take period six.

At length one,
\begin{equation}\label{eq:lineD}
       h_1:=\dim_{\FF_3}E_1=\dim_{\FF_3}\cK_1\le1 .
\end{equation}
If \(\cK_1\ne0\), then \(\cK_1\simeq\Z/3\) and the return acts
by \(+1\) or \(-1\). Every nonzero class in \(\cK_1\) then admits
a representative of least period one or two, respectively.
Under this same nonvanishing assumption,
\begin{equation}\label{eq:rationalD}
      J[3](K)=\FF_3D_1,\qquad d_K=1,\qquad
      \Pic(U)[3^\infty]=0 .
\end{equation}
Moreover the multiplication-by-three maps give
\begin{equation}\label{eq:stableD}
 \cK_2\xrightarrow{\sim}\cK_3\xrightarrow{\sim}\cdots,\qquad
 \cK_\infty\simeq\Z/3\ \text{or}\ \Z/9,\qquad
 \rho^6=1 .
\end{equation}
Every class in each \(\cK_m\) then has a six-periodic representative.
\end{mainthm}

\paragraph{How the two bounds interact.}
The marked inputs give a subgroup of the kernel for arbitrary inputs.
Their cyclicity restricts the Galois characters of this subgroup.
For the full kernel, consider the filtration on the geometric generic
curve
\[
  \FF_3\ellr\ \subseteq\ d\log_{\Rrel}J[3](K)\ \subseteq\ \sV
\]
constructed in Section~\ref{sec:cartier}. Its upper quotient bounds
the length-one obstruction. The lower quotient accounts for extra
three-torsion at higher lengths. In Theorem~\ref{thm:D} any
nonzero class in \(\cK_1\) forces this lower quotient to vanish,
even if the class is outside the marked subgroup.

\paragraph{Method and organization.}
The low-degree comparison of Hesselholt \cite{Hes} and the saturated
de Rham--Witt complex of Bhatt, Lurie and Mathew \cite{BLM} supply the
path model. Section~\ref{sec:period} proves Theorem~\ref{thm:A} by
separating the periodic part of its infinitely Frobenius-divisible
terms. Sections~\ref{sec:marks} and \ref{sec:trans} prove
Theorem~\ref{thm:B} using Witt trace duality and a divisor calculation.
Section~\ref{sec:cartier} proves Theorem~\ref{thm:C} independently of
the degree-nine geometry. Section~\ref{sec:nine} proves the marked
assertions and the general stable-kernel bound of Theorem~\ref{thm:D}
using Lemma~\ref{lem:two}. Sections~\ref{sec:trace}--\ref{sec:quadric}
prove that lemma by studying the projective models forced by two
independent differentials.

Section~\ref{sec:equality} proves
\eqref{eq:lineD}--\eqref{eq:stableD}. Two independent classes
in \(E_1\) would give an involution and a genus-three quotient.
A nonzero class in \(E_1\) and an extra rational three-torsion
class lead to the same geometry. In the latter case one derivative
vanishes. We prove independence of the differentials before
differentiating. The completed degree-nine projection constrains
both canonical models of the quotient. For nonconstant parameters
in the remaining quartic case, the coefficients of the two
differentials would generate a splitting field inside \(k(u)\)
with a \(k\)-automorphism of order six. Lüroth's theorem makes
this field rational, which rules out such an automorphism in
characteristic three.

\section{Periodic descent for the full path quotient}\label{sec:period}
\subsection{Passing to complete differentials}
In this section the base \(B\) can again be any smooth algebra of
finite type over \(\FF_3\). We also use the Witt description for
localizations and for extension of constants to \(k\).
Write \(M^i=W\Omega_B^i\), and let \(\sigma\) be the left shift on
sequences indexed by \(\mathbb N=\{0,1,\ldots\}\). Set \(\Delta=1-F\sigma\).
All products of sequences below are unrestricted.

\begin{prop}\label{prop:path}
There are natural descriptions
\begin{equation}\label{eq:path}
 \begin{aligned}
 T(B)&=(M^1)^{\mathbb N}/\Delta(M^1)^{\mathbb N},\\
 T_m(B)&=Q_m(B)^{\mathbb N}/\Delta Q_m(B)^{\mathbb N}.
 \end{aligned}
\end{equation}
On these quotients \(F=\sigma^{-1}\), \(V=3\sigma\) and
\(\rho=\sigma\). The map \(F:Q_m(B)\to Q_m(B)\) is injective.
\end{prop}

\begin{proof}
The comparison in \cite[Theorem B, Proposition 1.5.8 and
\S2.4]{Hes} identifies \(\pi_0 X_j\) and \(\pi_1 X_j\) with
\(W_jB\) and \(W_j\Omega_B^1\), compatibly with \(F,R\).
The extra polynomial generator has degree two. The Milnor exact
sequence for the countable tower identifies \(T(B)\) with
\(\varprojlim_F^1 W_j\Omega_B^1\), the cokernel of
\((x_j)\mapsto(x_j-Fx_{j+1})\).

We use the smooth comparison and strict saturation of the
de Rham--Witt complex \cite{Ill} and \cite[Sections 2, 4 and 5]{BLM}. The complex \(M^\bullet\) is three-torsion-free,
and satisfies
\begin{equation}\label{eq:sat}
 \begin{gathered}
 FV=VF=3,\qquad FdV=d,\qquad dF=3Fd,\qquad Vd=3dV,\\
 F^r M^i=\{x\in M^i:dx\in3^rM^{i+1}\}.
 \end{gathered}
\end{equation}
For the last identity one iterates saturation, using that a closed
element has a unique \(F\)-preimage, again closed. Strict completeness
gives the kernel \(V^jM^1+dV^jW(B)\) of the length-\(j\) projection.
The transition on the first summand is multiplication by three in
\(M^1\)-coordinates. The equation \(x_j-3x_{j+1}=a_j\) is solved by
\(\sum_{s\ge0}3^s a_{j+s}\), a finite sum at each truncation.
The transition on the second summand is surjective by \(FdV=d\).
Decompose any sequence in this kernel term by term and solve the
two difference equations. No direct sum hypothesis is needed.
The kernel tower has vanishing \(\varprojlim_F^1\), proving the first formula.

Both \(F\sigma\) and \(\sigma F\) act as the identity in the quotient.
This gives the asserted formula for \(V\). The restriction \(R\)
on the varying lengths becomes the left shift on complete lifts.
The exact sequence for \(V^m:M^1\hookrightarrow M^1\) now gives the
second formula, since the image of \(V^m\) on the quotient is \(qT(B)\).
In particular the term \(dV^mW(B)\) must be retained in \(Q_m\).
Finally, if \(Fx=V^my\), applying \(F^md\) gives
\(dy=3F^{m+1}dx\). By \eqref{eq:sat} we have \(y=Fz\), so
\(x=V^mz\).
\end{proof}

\subsection{The infinitely divisible part}
Use the following subgroups of \(Q_m\), with all differentials taken
in the complete complex before passing to the quotient,
\[
 D_m=\bigcap_{r\ge0}F^rQ_m,\qquad
 N_m=\bigcup_{s\ge0}F^s dW(B).
\]
Evaluation at the first term identifies \(\varprojlim_F Q_m\) with
\(D_m\), on which \(F\) is bijective.

\begin{lemma}\label{lem:split}
There is a natural direct sum
\[
 D_m=N_m\oplus P_m^{\per},\qquad
 P_m^{\per}[3]=V^{m-1}P_1^{\per}.
\]
For a finite type algebra over a finite field, \(P_m^{\per}\) is finite.
The direct sum also holds for the localizations and extensions of
constants just specified.
\end{lemma}

\begin{proof}
The relation \(FdV=d\) makes the union increasing and puts it in \(D_m\).
By injectivity and \eqref{eq:sat},
\begin{equation}\label{eq:dh}
 \begin{aligned}
 dh\in V^mM^1
 &\ \Longleftrightarrow\ F^mdh\in3^mM^1\\
 &\ \Longleftrightarrow\ dF^mh\in3^{2m}M^1
 \ \Longleftrightarrow\ h\in F^mW(B).
 \end{aligned}
\end{equation}
Consequently each \(F^sdW\) is a copy of \(W/F^mW\) on which
\(F^{-1}\) acts as \(V\). For \(r>0\) the inverse of \(1-F^{-r}\)
on this subgroup is induced by \(\sum_{j\ge0}V^{rj}\). The series
converges in the strict topology and preserves \(F^mW\).
The inverses agree on overlaps. In particular \(N_m\) has no
nonzero periodic element.

For \(m=1\), let \(\pi_1:Q_1\to\Omega_B^1\) be length-one projection.
The forms \(z_i=\pi_1 F^{-i}x\) for \(x\in D_1\) are closed and
satisfy \(z_{i+1}=\cC z_i\) by the Cartier isomorphism
\cite{Ill,Katz}. We recall the degree estimate that makes this
orbit eventually periodic. On an affine chart with étale coordinates
\(t_1,\ldots,t_e\), fix finitely many algebra generators including
these coordinates and any inverted generators. Measure coefficient
degree by the least degree of a polynomial expression in the
generators. A monomial of degree at most \(h\) is the cube of a monomial of
degree at most \(h/3\), times one of finitely many monomials
with each exponent below three. Expand these last monomials in the
\(3\)-basis \(t^\nu\), \(0\le\nu_j<3\), over the cubes. The cube
roots of the coefficients in this finite table have bounded degree.
Cartier extraction therefore sends the degree bound \(h\) to at most
\(h/3+c\), with \(c\) fixed on the chart. Over a finite field only
finitely many forms satisfy the resulting eventual bound.

Use a finite collection of such charts. For a localization or constants
in \(k\), one can work on each integral component with a finite type
model over a finite subfield containing the initial ordinary form and
the required coordinate data. Cartier preserves regularity of closed
forms there. At each step closedness can be tested at the generic point
by torsion-freeness of ordinary differentials. Thus the argument uses
a finite model only for the ordinary orbit. Since
\(\ker\pi_1\) is the image of \(dVW\), it lies in \(N_1\).
Invertibility of \(F\) on \(D_1/N_1\) now gives periodicity of
\(x\bmod N_1\).

For \(m>1\) use the exact sequence
\begin{equation}\label{eq:Vseq}
 0\longrightarrow Q_{m-1}\xrightarrow{V} Q_m
 \longrightarrow Q_1\longrightarrow0 .
\end{equation}
The map \(N_m\to N_1\) is onto, \(VN_{m-1}\subset N_m\), and
\(\ker(D_m\to D_1)=VD_{m-1}\). For the last assertion, every
\(F\)-preimage of a kernel element projects to zero by injectivity
on \(Q_1\). There is no need for \(D_m\to D_1\) to be onto.
Choose \(r\) so that \((F^{-r}-1)x\) projects into \(N_1\).
By induction this difference modulo \(N_m\) has a period \(s\).
Sum its translates by \(F^{-r}\) over \(sq\) steps.
The sum is zero modulo \(N_m\) since \(qQ_m=0\). Thus \(x\) is
periodic modulo \(N_m\). Bijectivity of \(1-F^{-rsq}\) on \(N_m\)
lets us subtract an element of \(N_m\) to obtain a periodic lift.

For a periodic ordinary orbit the degree estimate gives a uniform
bound on every term. For finite type over a finite field there are
finitely many such ordinary forms. The map \(\pi_1\) is injective on
\(P_1^{\per}\), and the kernel at the next step
\(P_m^{\per}\to P_1^{\per}\) is \(VP_{m-1}^{\per}\).
This proves finiteness by induction. For \(m>1\), \(3x=0\) in
\(Q_m\) means
\(VFx=0\), so \(x\) projects to zero in \(Q_{m-1}\) by injectivity
of \(F\). Taking periodic elements in the image of \(V^{m-1}\)
proves the last identity.
\end{proof}

\subsection{The Čech calculation}
For a covering of affines write \(\partial_{\rm c}\) for the alternating
Čech differential, beginning with the second pullback minus the first.
The augmented rows of \(Q_m\) and \(N_m\) are exact for a faithfully
flat étale map of the affines under consideration. Indeed, finite
length de Rham--Witt forms have étale base change \cite{Ill,LZ}.
The Witt lifts of the map are faithfully flat étale, and commute with
the tensor products of the Čech nerve by étaleness. This gives exact
rows at each finite length by faithfully flat descent. Restriction
maps are onto termwise. The short exact sequence expressing the
inverse limit as the kernel of \(1-R\sigma\) on products of these
rows proves exactness for \(M^i\). Taking cokernels of the injective
maps \(V^m\) on \(M^1\) and \(F^m\) on \(W\) proves it for \(Q_m\)
and \(W/F^mW\). By \eqref{eq:dh}, a filtered union gives the result
for \(N_m\).

Suppose that a representative \(\alpha\) of a base class becomes
\(\Delta y\) on \(X'\). Then \(\partial_{\rm c}y\) is a homogeneous
solution. Equivalently,
\[
 \partial_{\rm c}y_i=F^{-i}z,\qquad
 z\in D_m(X'\times_X X'),\qquad \partial_{\rm c}z=0 .
\]
Changing \(y\) adds a Čech boundary to \(z\), and changing the
representative of \(\alpha\) adds a pulled-back sequence to \(y\).
If \(z\) is a boundary, subtract the corresponding homogeneous solution
from \(y\). The resulting sequence descends and the base class vanishes.
Conversely, given such a cocycle \(z\), exactness for \(Q_m\) gives a
solution for each \(y_i\), and \(\Delta y\) descends. This proves
\[
 \cK_m\simeq\ccoh^1(X'/X,D_m)
          \simeq\ccoh^1(X'/X,P_m^{\per})
\]
by Lemma~\ref{lem:split} and exactness for \(N_m\). Shifting \(y\)
takes \(z\) to \(F^{-1}z\). One can solve for one period of a periodic
cocycle and repeat, obtaining a periodic base representative.

In fact, if \((1-\sigma^r)\alpha=\Delta y\), solve
\((1-\sigma^r)w=y\) separately on the \(r\) residue classes. Then
\(\alpha-\Delta w\) is \(r\)-periodic. This works even for the
least return period of a class. The construction depends on access
to the full product in \eqref{eq:path}.

For constant degree \(d\), the finite étale trace on Witt forms is
the sum of the sheets after an étale splitting, descended back
to the base. It commutes with \(F,R,V\) and its composite with pullback
is multiplication by \(d\). In particular \(d\cK_m=0\). The finite group
of periodic one-cochains has three-torsion dimension \(b\) by
Lemma~\ref{lem:split}. Every subquotient needs at most \(b\) generators,
so the order bound of Theorem~\ref{thm:A} follows. For varying rank
one applies the argument componentwise. On a localization the Čech
formula and periodicity remain valid without a uniform finiteness claim.

\subsection{Fixed forms and logarithmic classes}\label{sec:log}
Here and below \(\sL_m\) denotes the étale sheaf quotient, so its
sections can involve nonprincipal divisors. For any smooth integral
affine \(S\) in the stated setting, write \(F_S\) for its function field.

\begin{lemma}\label{lem:log}
The logarithmic differential gives natural identifications
\begin{equation}\label{eq:log}
 \begin{aligned}
 \sL_m(S)&=
 \frac{\{h\in F_S^\times:\divi_S h\in q\Div(S)\}}{F_S^{\times q}}
 \simeq Q_m(S)^{F=1},\\
 H^1(S,\sL_m)&\simeq Q_m(S)/(1-F)Q_m(S).
 \end{aligned}
\end{equation}
For disconnected smooth affines use the formula on each component.
\end{lemma}

\begin{proof}
The description by rational functions follows by restricting to the
generic point and using Hilbert 90 there. A rational function with
the stated orders can be written locally as \(h=a^q e\) with \(e\)
a unit, since regular local rings are factorial. Unit classes glue by
uniqueness of \(q\)-th roots. Conversely an étale local unit
representative at a codimension-one point forces the order to be
divisible by \(q\), since the ramification index is one. An étale
local unit that is a \(q\)-th power generically is already such a
power locally by normality.

Over a field \(F_S\) with \(3\)-basis \(t_i\), write a Cartier-fixed
closed form as \(\sum a_i\,dt_i\). Cartier extraction gives
\(\partial_i^2a_i=-a_i^3\). Indeed, closedness makes
\(\partial_i^2a_i\) a cube, and the coefficient of \(t_i^2\) in the
\(3\)-basis expansion supplies it with sign \(2=-1\).
The operators \(\partial_i-a_i\) commute and their cubes are
\(-(\partial_i^2 a_i+a_i^3)=0\), using \(\partial_i^3=0\).
On the finite-dimensional space over \(F_S^3\) they have a common
nonzero kernel vector \(h\), so the form is \(d\log h\), with
ambiguity \(F_S^{\times3}\). The kernel of \(\pi_1\) contains no
nonzero \(F\)-fixed element. Thus \(d\log[h]\) gives precisely the
\(F\)-fixed elements of \(Q_1(F_S)\). At higher length, subtract
the logarithm of a representative at length one and use
\eqref{eq:Vseq}. Injectivity of \(V\) and
\(Vd\log[h]=3d\log[h]\) give the claim inductively, including the
kernel \(F_S^{\times q}\).

The map \(Q_m(S)\to Q_m(F_S)\) is injective. In length one, ordinary
forms are torsion-free and the remaining term is \(dVh\).
By \eqref{eq:dh} this term vanishes over the field exactly when
\(h\in FW(F_S)\). Normality gives the coordinatewise cube roots
on \(S\). Higher lengths follow by \eqref{eq:Vseq}. In a height-one
local ring, write \(h=e t^a\) for a unit \(e\) and a uniformizer \(t\).
Ordinary regularity of \(d\log h\) forces \(3\mid a\), using the
nonzero absolute conormal of \(t\) over the perfect constant field.
Subtract \(d\log[e]\) and cancel \(V\) as above. This argument
forces \(q\mid a\) successively. Conversely the local logarithms
of the units glue in \(Q_m\), since \(qQ_m=0\).

Finally \(1-F:Q_m\to Q_m\) is locally surjective for the étale
topology. At length one express an ordinary form locally as
\(\sum a_i\,d\log e_i\) for units \(e_i\), and solve
\(w_i-w_i^3=a_i\) étale locally. After subtracting
\((1-F)\sum[w_i]d\log[e_i]\), the remainder lies in
\(\ker\pi_1\subseteq N_1\). The operator \(1-F\) is bijective on \(N_1\).
Use \eqref{eq:Vseq} to lift through the lengths. The exact Čech rows
for \(Q_m\) show \(H^1(S,Q_m)=0\), since a torsor is trivialized
by an affine étale cover, with finitely many affines sufficient on
a quasi-compact base. The resulting long exact sequence proves the
second identification.
\end{proof}

\subsection{Arithmetic descent and stabilization}
On a smooth affine over \(k\), scalar multiplication on \(Q_m\)
factors through \(W_m(k)\). There is a natural isomorphism
\begin{equation}\label{eq:trace}
 \sL_m(S)\tens W_m(k)\ \xrightarrow{\ \sim\ }\ P_m^{\per}(S).
\end{equation}
In fact \(F\) is \(\varphi\)-semilinear. For \(F^rx=x\) take
trace-dual bases \(c_i,d_i\) of \(W_m(\FF_{3^r})/\Lambda_m\). Then
\[
 x=\sum_i c_i\sum_{j=0}^{r-1}F^j(d_i x).
\]
The inner sums are fixed. This follows from the separability
idempotent, which gives
\(\sum_i c_i\varphi^j d_i=\mathbf1_{j\equiv0\bmod r}\).
The same trace operation recovers the coefficients of any finite
relation, proving injectivity. In particular this calculation works
when \(3\mid r\).

Since \(1-\varphi\) is surjective on \(W_m(k)\), \(1-F\) is
surjective on \(D_m(S)\). The constant-path map gives an isomorphism
\begin{equation}\label{eq:constant}
 H^1(S,\sL_m)\xrightarrow{\ \sim\ }T_m(S)^{\rho=1}
 \qquad(S\text{ over }k).
\end{equation}
To see this, a constant \(\Delta y\) has \(y-\sigma y\)
homogeneous. Surjectivity of \(1-F^{-1}\) on \(D_m\) lets us change
\(y\) by a homogeneous path to make it constant. The reverse direction
is the periodic representative construction with \(r=1\).
We use the connecting convention for \(1-F\) which sends a local
solution \(w\) to the cocycle \(gw-w\).

For \(S\) defined over \(\FF_3\), the elements on the right of
\eqref{eq:trace} for \(S_k\) have finite constant-field data.
Indeed the scalars have finite length and the finitely many rational
functions and local unit presentations of Lemma~\ref{lem:log} descend
to a finite extension. Pullback on \(Q_m\) to \(S_k\) is injective,
as one sees at length one on ordinary forms and on the \(dV\) term
by uniqueness of cube roots in a separable extension, then by
\eqref{eq:Vseq}. Thus \(\tau\)-fixed periodic elements descend by
finite étale descent. On the tensor product the descent action is
\(\tau\otimes\varphi\). Semilinear descent here is exact. For any
finite set of cocycles, relations and chosen lifts, pass to a common
finite constant field and use faithfully flat descent there. Equivalently,
to lift an invariant through a surjection, average a lift using a Witt
scalar of trace one. This argument applies to periodic elements without
any commutation of the full Witt inverse limit with an infinite union.

A torsor trivialized by the specified cover is classified by its Čech
one-cocycle for that cover. Thus applying \eqref{eq:trace} to the
Čech calculation and descending gives \eqref{eq:A}.
The \(F^{-1}\) action becomes \(1\otimes\varphi^{-1}\), equal to
\(\tau\otimes1\) on the invariants. In particular scalar extension
from \(\FF_3\) to \(k\) identifies the operators on
\(\cK_m[3]\) and \(E_m[3]\). One can first apply descent on finite
\(\tau\)-stable submodules. Every element belongs to one by its finite
field of definition and bounded exponent. Finiteness of the descended
kernel then gives finiteness of \(E_m\).

We will use the exact sequence
\begin{equation}\label{eq:picbr}
 0\longrightarrow\Pic(S)/q\longrightarrow H^1(S,\sL_m)
 \longrightarrow\Br'(S)[q]\longrightarrow0,\qquad
 \Br'(S)=H^2(S,\Gm)_{\rm tors}.
\end{equation}
It follows from injectivity of the \(q\)-th power map on units on
the smooth étale site. Although \(\Pic(X_k)=0\) for \(X=\Spec A\),
the covering surface can have a nonzero Picard term.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:A}]
For \(A\), the units of \(A_k\) are \(k^\times v^{\Z}\).
By factoriality, Lemma~\ref{lem:log} and \eqref{eq:trace},
\(P_m^{\per}(A)=\Lambda_m L\). Its elements lift to closed complete
forms. Elements of \(N_m\) do as well, by \(F^sdh\) and
\eqref{eq:sat}. Closed forms admit arbitrarily deep closed
\(F\)-preimages. Consequently \(\varprojlim_F M^1\to D_m(A)\)
is onto. The limit sequence for \(V^m\) now makes \(V^m\) injective
on \(T(A)\), so \(T(A)\) has no three-torsion.
Multiplication by an integer prime to three is already invertible.
The trace makes \(T(A)\to T(C)\) injective. It follows that
\begin{equation}\label{eq:updown}
 [x]_m\longmapsto[3x]_{m+1},\qquad [x]_{m+1}\longmapsto[x]_m
\end{equation}
give an injection and a reduction on the kernels, respectively.
Their composites are multiplication by three. The uniform order
bound proves eventual stability of the injections.
\end{proof}

\begin{remark}\label{rem:projection}
There is a separate descent argument for arbitrary paths. Choose a
basis of \(k/\FF_3\) containing \(1\). Its Teichmüller lifts give
compatible free bases of \(W_j(k)/(\Z/3^j)\), as follows by induction
on the three-adic filtration. Let \(\lambda_j^0\) extract the coefficient
of \(1\). At finite length, étale base change and filtered colimits give
\[
 W_j\Omega^1_{B_k}
   = W_j(k)\otimes_{\Z/3^j} W_j\Omega^1_B .
\]
Define
\begin{equation}\label{eq:project}
 p_j(c\otimes x)=\lambda_j^0(\varphi^{j-1}c)x.
\end{equation}
Then \(p_jF=Fp_{j+1}\), since coefficient extraction commutes with
truncation. The \(p_j\) split pullback on the varying-length product,
preserve \(q\)-multiples and hence split pullback on \(T_m\).
No compatibility with \(R\) is required.

A single element of the complete quotient need not descend
to any finite constant field. In \(W(k[u])\) choose \(h=(a_i u)_i\)
whose coefficients lie in no common finite subfield. Then
\(y_i=dV^{i+1}h\bmod VM^1\) is homogeneous. For each \(r>0\) the
first nonzero Witt coordinate of \(\tau^r h-h\) is a noncube.
By \eqref{eq:dh}, \(dVh'\) vanishes in \(Q_1\) exactly when \(h'\in FW\).
Thus \(y_0\) is fixed by no positive power of \(\tau\). Formula
\eqref{eq:project} avoids any finite-field assumption on such terms.
\end{remark}

\section{Witt coefficients and periodic words}\label{sec:marks}
We first identify the domain of marked inputs. This part uses the
coordinates on \(A\) and works without the curve hypothesis.

\begin{lemma}\label{lem:words}
The maps from \(\sB_m\) to \(T_m(A)\) and to
\(T_m(K_0[v^{\pm1}])\) in \eqref{eq:words} are injective. Their
images consist of all classes represented by sequences of the form
\(a_i L\) with \(a_i\in W_m(\FF_3[u])\). Both marked kernels have
unique purely periodic representatives, and
\(\cN_m^\circ\subseteq\cN_m^\eta\).
\end{lemma}

\begin{proof}
A finite prefix is a difference by backward substitution, taking zero
after the prefix. To test injectivity, map the finite-length Witt
differentials to those over \(K_0((v))\).
The local de Rham--Witt residue \cite[preprint, Proposition 3.10]{Rul}
commutes with restriction and Frobenius and sends \(aL\) to \(a\)
for \(a\in W_j(K_0)\). At degree zero the complete model
\eqref{eq:path} follows by the same argument, now with kernel \(V^jW\)
alone. The target modulo \(q\) is the path quotient for \(W_m(K_0)\)
and \(\varphi\). A word in the kernel therefore gives
\[
 z_i-\varphi z_{i+1}=\sum_e b_{i,e}[u]^e,\qquad z_i\in W_m(K_0).
\]
Project to the first Witt coordinate. For every \(N>0\),
\[
 \bar z_0=\sum_{i<N,e}\bar b_{i,e}u^{3^ie}+\bar z_N^{\,3^N}.
\]
Any finite pole order of \(\bar z_0\) would be divisible by all
\(3^N\). Thus every \(\bar z_N\) is a polynomial. The exponents
\(3^ie\) are distinct, and for \(i<N\) none can be cancelled by the
last term. It follows that \(\bar b_{i,e}=0\) in all sufficiently
late rows. On this tail the \(\bar z_i\) are one common constant,
since every term is a \(3^s\)-th power for all \(s\).
Subtract its homogeneous Teichmüller lift and write \(z_i=Vy_i\),
\(b_{i,e}=3b'_{i,e}\). Cancelling \(V\) gives
\[
 y_i-\varphi y_{i+1}=\varphi\sum_e b'_{i,e}[u]^e
 \quad\text{in }W_{m-1}(K_0).
\]
Frobenius is invertible on the path quotient, so induction proves
injectivity. Only the first-coordinate projection was used on
\(W_m(K_0)\), which is important for the imperfect field \(K_0\).

For the assertion about the image, successively subtract Teichmüller
monomials matching each first coordinate and factor the remaining
vector through \(V\). This expresses the input by Witt addition of
terms with \(V^a\). Multiplying by \(L\) respects \(V\), and on
paths \(V^a=3^a\sigma^a\). After these bounded shifts, move a term
\([u]^{3^se}L\) from position \(i\) to \([u]^e L\) at \(i+s\) using
\(F^s\). The telescoping differences are locally finite at each index,
since each contributing interval starts at or before that index.
Constant rows with arbitrary coefficients in \(\Lambda_m\) are
removed by solving the first-difference equation on sequences.
This operation uses Witt addition at every stage, including carries.

The Čech argument in Section~\ref{sec:period} applies to both bases.
A periodic class in either image gives an eventually periodic word
by injectivity. A periodic tail has a unique periodic extension to all
indices. Restriction to the generic fibre gives the inclusion.
\end{proof}

\subsection{Characters and all phases of a word}
The Artin--Schreier--Witt sequence, with the sign \(1-\varphi\),
gives the additive identification
\begin{equation}\label{eq:ASW}
 \sH_m:=H^1(\AAf^1_k,\Lambda_m)
  =W_m(k[u])/(1-\varphi)
  \simeq \bigoplus_{e\in I} W_m(k)[u]^e
  \ \subset H^1(K,\Lambda_m).
\end{equation}
The right-hand direct sum describes unique representatives as
\(\Lambda_m\)-modules. Multiplication by arbitrary Witt constants
does not descend to the quotient. In length one remove constants,
then exponents divisible by three. A reduced polynomial cannot be
an Artin--Schreier difference in \(K\) unless zero, by the finite
poles and the order at infinity. For the induction, \(V\) embeds
the preceding quotient as the kernel of projection to length one,
since Frobenius-fixed constants lift. The class of \(V(c[u]^e)\)
equals that of \(3\tilde c[u]^e\) for a lift \(\tilde c\), by
\(V\varphi=3\). This proves existence and uniqueness at every length
and injectivity into the field quotient. The cohomological formula
uses the successive additive quotients of the Witt sheaf on an affine
scheme \cite{Milne,SerreLF}.

Write \(\chi_a(g)=gw-w\) for \(w-\varphi w=a\). In \eqref{eq:constant}
the constant path \(\tilde aL\), for any complete lift, corresponds
to the logarithmic cocycle
\begin{equation}\label{eq:coc}
      g\longmapsto v^{\chi_a(g)} \quad\bmod (\Gm)^q ,
\end{equation}
as follows by taking \(wL\) for the local solution. The product of
a \(V^m\) term with \(L\) vanishes in \(Q_m\). Denote the subgroups
of \(\sH_m\) where \eqref{eq:coc} vanishes on \(U_\eta\) and on
\(U\) by \(H_m^\eta,H_m^\circ\) for now. Section~\ref{sec:trans}
identifies them with the groups in Theorem~\ref{thm:B}.

\begin{prop}\label{prop:word}
For either of these groups, \eqref{eq:B} is given by the map
\(b\mapsto h_b\) with
\begin{equation}\label{eq:phase}
 h_b(c)=\sum_{e\in I}
   \left(\sum_{i=0}^{r-1} b_{i,e}\varphi^{-i}(c)\right)[u]^e .
\end{equation}
For \(r\mid s\), repetition of an \(r\)-periodic word for \(s\)
positions corresponds to precomposition with the Witt trace from
\(\FF_{3^s}\) to \(\FF_{3^r}\).
\end{prop}

\begin{proof}
Over \(k\) let \(M_c\) multiply entry \(i\) of a path by
\(\varphi^{-i}c\). Semilinearity makes \(M_c\) commute with \(\Delta\).
For a purely \(r\)-periodic word the sum
\(\sum_{l=0}^{r-1}\sigma^l M_c\alpha(b)\) is the constant path
\(h_b(c)L\). Thus vanishing implies the character test for every \(c\).
Conversely, for trace-dual bases \(c_j,d_j\) the identity
\begin{equation}\label{eq:dual}
 \sum_j\varphi^{-i}(d_j)\varphi^{-l}(c_j)
    =\mathbf1_{i\equiv l\bmod r}
\end{equation}
recovers the word from these constant paths by applying \(M_{d_j}\)
and summing. This recovers a difference if each constant path is a
difference. Descend by \eqref{eq:project}. No division by \(r\)
occurs, even when \(3\mid r\).

Lift a normal element of \(\FF_{3^r}/\FF_3\) to a Witt vector
\(\theta\). The \(\varphi^{-i}\theta\), \(0\le i<r\), form a
\(\Lambda_m\)-basis. An equivariant map is determined by its value
at \(\theta\), which can be any element of \(H_m^{\tau^r=1}\).
Express the coefficients of that value in this basis. The resulting
rows in \eqref{eq:phase} give the unique word for the map.
Direct substitution gives \(h_{\sigma b}=\tau h_b\) and the trace
formula for repetition.
\end{proof}

Compatible normal elements may be chosen on a cofinal sequence of
factorial periods and increasing Witt lengths. Trace to a subfield
preserves normality, since the relevant conjugates are sums over
disjoint parts of a normal basis. Truncation preserves normality as
well. These finite nonempty sets of choices have the finite intersection
property by passage down from a common upper stage. Every character
in \eqref{eq:ASW} has finite constant-field data. Evaluation at the
compatible elements therefore identifies the two marked groups, with
their returns, with the respective \(H_m\) and \(\tau\). The
period-by-period formula \eqref{eq:B} is canonical, whereas evaluation
uses the chosen bases.

The upward arrow of \eqref{eq:updown} is multiplication by three on
coefficient representatives and corresponds to
\(\Lambda_m\hookrightarrow\Lambda_{m+1}\), or \(V\) in
\eqref{eq:ASW}. Reduction corresponds to Witt truncation.
These descriptions apply to the generic marked groups as well,
by the coefficient injection in Lemma~\ref{lem:words}.
For the word \eqref{eq:lambda} the test is the entire family
\[
       c[u],\qquad c\in W_m(\FF_9).
\]
Both phases are essential.

\section{Translations and a simultaneous divisor obstruction}\label{sec:trans}
Assume the curve hypothesis of Section~\ref{sec:intro}. We now
prove \(H_m^\eta=\mathcal Z_m\) and construct \(b_m\).
It is useful to start with any \(\Lambda_m\)-valued character
\(\chi\) of \(G_K\), without imposing the polynomial condition.

\subsection{The generic fibre}
Let \(K'/K\) be the cyclic splitting extension of \(\chi\), of degree
\(d\). Geometric integrality gives the field \(K'(Y)\).
The cocycle \(g\mapsto v^{\chi(g)}\) on the resulting étale cover
of \(Y^\circ\) is zero in cohomology exactly when there exists
\(f\in K'(Y)^\times\) with
\begin{equation}\label{eq:function}
 \frac{gf}{f}=v^{-\chi(g)}h_g^q,\qquad
 \divi_{Y^\circ_{K'}} f\in q\Div(Y^\circ_{K'}).
\end{equation}
This is Lemma~\ref{lem:log} and the Čech description of the
trivialization, taken with inverse sign. Integers representing
\(\chi(g)\) can be chosen arbitrarily.

At \(P\) comparison of orders gives \(q\mid n\chi(g)\). The degree
of the divisor gives
\begin{equation}\label{eq:div}
 \divi_{Y_{K'}} f=q A_0+r(P-Q),\qquad \deg A_0=0 .
\end{equation}
Consequently \(R_0=[A_0]\) satisfies
\begin{equation}\label{eq:lift}
 qR_0=-rD_0,\qquad gR_0-R_0=-\frac{n\chi(g)}q D_0 .
\end{equation}
The point \(\pi R_0\) belongs to \(J'[q](K)\) and its boundary is
\(\chi\) in the fractional convention of \eqref{eq:translation}.

Conversely, given \(z\in J'[q](K)\), choose a separable lift \(R_0\)
along the finite étale isogeny. It is rational over the splitting
field \(K'\) of \(\partial z\). The character has order dividing
\(q\), and the rational point \(P\) gives a \(K'\)-rational divisor
representative \(A_0\). Since \(qR_0\in\langle D_0\rangle\),
\eqref{eq:div} has a solution. The translation law gives the first
equation of \eqref{eq:function} up to a constant factor in \(K'^\times\).
These factors form a cocycle in \(K'^\times/K'^{\times q}\).
Indeed, algebraic closedness of \(K'\) in \(K'(Y)\) makes the map
\(K'^\times/K'^{\times q}\to K'(Y)^\times/K'(Y)^{\times q}\)
injective. By Hilbert 90 and
\(H^2(\Gal(K'/K),K'^\times)=0\), the cocycle is a coboundary.
The latter vanishing follows from Tsen's theorem for \(K=k(u)\)
and the relative Brauer group \cite{GS}. Rescaling \(f\) therefore
gives \eqref{eq:function} exactly.

\subsection{Automatic unramifiedness at finite points}
For a nonzero character choose a generator \(g\) with
\(\chi(g)=q/d\). Taking norms in \eqref{eq:function} yields
\begin{equation}\label{eq:norm}
                \Nm_{K'(Y)/K(Y)} h_g=v ,
\end{equation}
since a field of characteristic three has no nontrivial \(q\)-th
root of unity. Suppose \(K'/K\) ramifies at \(u=c\in k\) with
index \(e\ge3\). At any prime component of the fibre in \(U\),
\(u-c\) is a uniformizer and the residue field is finite separable
over \(k(v)\). Both assertions use finite étaleness over \(X_k\).
Above \(k((u-c))\) the local extensions from \(K'\) are totally
ramified of degree \(e\). Their Eisenstein equations stay Eisenstein
over the completed field of the component. All these branches are
isomorphic over that field, so we can multiply the norm preimages in
one branch. Equation~\eqref{eq:norm} gives a unit of norm \(v\).
Reduction makes \(v\) an \(e\)-th power in the residue field.
As \(3\mid e\), this contradicts separability over \(k(v)\).
It follows that every element of \(\mathcal Z_m\) lies in
\eqref{eq:ASW}. This proves \(H_m^\eta=\mathcal Z_m\).
For a curve supplied only over \(K\), one would have to intersect
with the polynomial characters.

\subsection{The open surface}\label{sec:vertical}
Normalize the affine \(u\)-line in \(K'\) and pull the resulting
finite étale cover back to \(U\), obtaining \(p':\widetilde U\to U\).
The divisor of \(f\) modulo \(q\) is invariant by \eqref{eq:function}
because \(v\) is a unit. Thus it is the pullback of a unique divisor
modulo \(q\) on \(U\). The horizontal orders vanish modulo \(q\),
so choose a vertical representative \(B_f\) and set
\begin{equation}\label{eq:obstruction}
 \divi_{\widetilde U} f\equiv p'^* B_f\pmod q,\qquad
 b_m(\chi)=[B_f]\in\Pic(U)/q .
\end{equation}
If \(f'\) is another choice, the ratio \(b=f'/f\) satisfies
\(gb/b=h_g^q\). Uniqueness of the roots and Hilbert 90 give
\(b=a h^q\), \(a\in K(Y)^\times\).
This proves independence of the class. Passing to a common splitting
field and multiplying functions proves additivity. The class vanishes
exactly when multiplication by a function in \(K(Y)^\times\)
makes \(\divi_{\widetilde U} f\) divisible by \(q\). By
Lemma~\ref{lem:log} this is precisely triviality on \(U\).

For clarity, put
\[
 V_{\rm vert}=
 \bigoplus_{c\in k}
 \left(\bigoplus_{Z\ \text{component of }U_c}\Z[Z]\right)
 \bigg/\left\langle\sum_{Z\subset U_c}[Z]\ :\ c\in k\right\rangle .
\]
Here \(U_c\) is the fibre over \(c\) and every component occurs
with multiplicity one. All but finitely many fibres are geometrically
integral by the hypothesis on the generic fibre. The group is free
of finite rank. The only generic units are \(K^\times v^{\Z}\), by
the order of \(D_0\). The divisor sequence gives
\begin{equation}\label{eq:vertseq}
 0\longrightarrow V_{\rm vert}\longrightarrow\Pic(U)
 \longrightarrow\Pic(Y^\circ)\longrightarrow0,\qquad
 \Pic(Y^\circ)=J(K)/\langle D_0\rangle .
\end{equation}
Indeed generic divisors extend by closure, and the vertical principal
relations are complete fibres. The identification on the right
uses the rational point \(P\) to remove degree.

In the vertical lattice the test in \eqref{eq:obstruction} is membership
of \(B_f\bmod q\) in the image of the single boundary
\begin{equation}\label{eq:vbound}
 \begin{aligned}
 \partial_{\rm vert}:\Pic(Y^\circ)[q]&\longrightarrow V_{\rm vert}/q,\\
 [D]&\longmapsto [q\bar D-\divi_U a],
 &\quad \divi_{Y^\circ}a=qD,\quad a\in K(Y)^\times .
 \end{aligned}
\end{equation}
Here \(\bar D\) is the closure. Both \(D\) and \(a\) are defined over
\(K\). For a nontrivial translation the divisor \(A_0\) and the
function \(f\) in \eqref{eq:div} are defined over \(K'\) and need
not descend to \(K\). Direct calculation over \(K'\) gives only
\[
 q\,\overline{A_0|_{Y^\circ_{K'}}}-\divi_{\widetilde U} f
           \equiv -p'^*B_f \pmod q .
\]
It does not produce an original-field boundary. Changing \(f\)
by \(a h^q\) changes the vertical vector by the negative of
\eqref{eq:vbound}, since its horizontal divisor on \(Y^\circ\)
is divisible by \(q\). One must use the same original-field divisor
class across every bad fibre. The boundary source is
\((J(K)/\langle D_0\rangle)[q]\), which can be smaller than
\(J'[q](K)\).

This proves \(H_m^\circ=\ker b_m\), and hence Theorem~\ref{thm:B}
by Proposition~\ref{prop:word}. Upward passage in \eqref{eq:updown}
keeps the fractional character, takes \(f\) to \(f^3\) and multiplies
the obstruction by three. Downward passage multiplies the fractional
character by three, keeps the function and reduces the obstruction.
These operations use the indicated splitting cover, or a common
refinement if the splitting field decreases.

\subsection{The two phases at length two}
At \(m=2\) the splitting extension for the full family \(c[u]\)
is \(E=K(w)\), with
\[
 (1-\varphi^2)w=[u]_2,\qquad
 H=\Gal(E/K)=W_2(\FF_9)^+\simeq(\Z/9)^2 .
\]
The first coordinate \(w_0-w_0^9=u\) has degree nine by its pole at
infinity. The translation group of the full equation surjects on the
first coordinate. Since the kernel of truncation on \(W_2(\FF_9)\)
is \(3W_2(\FF_9)\), this gives the whole group. For
\(c\in W_2(\FF_9)\) the vector \(cw+\varphi(cw)\) solves
\((1-\varphi)w'=c[u]\), so all characters are obtained by trace
duality. Choose a basis \(c_1,c_2\) and write
\(gw-w=\sum c_i\chi_i(g)\).
When \(n=9\) the precise generic condition on each character is
\[
 R_i\in J[81](E),\qquad 9R_i=-r_i D_0,\qquad
 gR_i-R_i=-\chi_i(g)D_0 .
\]
Both characters must pass \eqref{eq:obstruction}. If \(f_i\) satisfy
\eqref{eq:function} on this common extension with every order divisible
by nine on the open surface above \(U\), the element
\[
 y=wL+\sum_i c_i\,d\log[f_i]\quad\text{in }Q_2
\]
descends there to \(U\). Here the logarithms are taken on local unit
representatives. The two terms have opposite Galois differences and
\((1-F^2)y=[u]L\). The repeated pair \((y,Fy)\) solves the original
two-phase difference equation over \(k\). Formula~\eqref{eq:project}
returns a solution modulo nine over the given algebra. This
projection need not preserve the period of the solution.

One can see the carry directly in the complete model. For a path
\(\alpha\), retain the first solution \(A_1\) and its full error
in the next equation,
\begin{equation}\label{eq:carry}
 \Delta A_1-\alpha=dH_1+V b_1,\qquad
 \Delta A_2+b_1=dH_2+V b_2 .
\end{equation}
The same \(b_1\) occurs in both equations. The first equation chooses
the root \(x=-\sigma[b_1]\) in \(T(C)\), with \(3x=[\alpha]\).
Indeed exact differential paths are differences, as checked below.
The second equation gives \(x=-3\sigma^2[b_2]\). Conversely, if
this chosen \(x\) equals \(3z\), take a representative \(b_2\)
of \(-\sigma^{-2}z\). Then \([b_1]=[Vb_2]\), so the second equation
has a solution with \(H_2=0\). Adding \(V\) times the second
equality to the first gives the corrected path
\(A_1+VA_2\) with error \(d(H_1+3VH_2)+V^2b_2\).
A path \(dH\) is a difference. Extend \(H_i\) by zero for negative
indices, put \(Y_i=-\sum_{r\ge1}V^r H_{i-r}\), and use
\(FdV=d\) to obtain \(\Delta dY=dH\). Conversely, a solution modulo
\(V^2\) has a complete lift with error \(V^2 b_2\), which gives
\eqref{eq:carry} with \(b_1=V b_2\) and \(A_2=H_1=H_2=0\).
Thus the character calculation includes the full second Witt step.

\subsection{Two examples}
\begin{example}[Dependence on the marking]\label{ex:coordinates}
For \(d=3^r\), \(r=1,2\), compare the two covers
\[
 x-x^d=u+v+v^{-1},\qquad
 x-x^d=uv+v+v^{-1}.
\]
Each source has coordinate ring \(\FF_3[x,v^{\pm1}]\), and the
arrows become isomorphic under \(u\mapsto uv\) on the base.
Both have unique rational totally ramified ends, by the simple
poles on the generic curve. Every finite \(u\)-fibre is integral
by the simple pole at zero. Over \(k\) these covers are torsors
under the additive group \(G=\FF_{3^r}\). Since
\(\sL_m(U)=\Lambda_m\cdot v\) with trivial \(G\)-action,
the Čech description gives \(E_m=\Hom(G,\Lambda_m)\).
At length one, \(\sum_{j=0}^{r-1}(cx)^{3^j}\) realizes the trace
character for \(c\in\FF_{3^r}\). The terms involving only \(v\)
give zero, since the complete one-forms on the smooth one-dimensional
base are closed and \(F\) is surjective there. Thus the two kernels
are generated, respectively, by the classes of \(cu\ell\) and
\(cuv\ell\). At higher depths they are their images by multiplication
by \(3^{m-1}\), since the character groups have exponent three.

To distinguish the markings, restrict the classes on \(X_k\) to
\(\Spec K((v))\). Here \(cuv\) is an Artin--Schreier difference
by convergence in the maximal ideal. Thus every class of the second
kernel restricts to zero, also after passage to higher lengths.
A nonzero polynomial character of \(u\) yields a nontrivial
unramified constant extension. In that extension the valuation of
a norm is divisible by the degree. Therefore \(v\) cannot be the norm
required by the calculation in \eqref{eq:norm}. Only the first
cover has a nonzero marked kernel. There are no vertical corrections because
the finite fibres are integral. For \(r=2\) the word
\eqref{eq:lambda} vanishes modulo three on the first cover alone.
\end{example}

\begin{example}[A return of order six]\label{ex:six}
Over \(A\) impose the triangular Witt equation
\[
 z-2\varphi z=[u]+[v]+[v^{-1}]\quad\text{in }W_2.
\]
It defines a finite étale cover of degree nine. Over \(k\) choose
a unit \(\gamma\in W_2(k)\) with \(\varphi\gamma=2\gamma\),
solving successively in the two coordinates. Multiplication by
\(\gamma\) gives an Artin--Schreier--Witt equation with cyclic
translation group of order nine. On \(\PP^1_K\) the first coordinate
of the right side has a simple pole at each end. Thus geometric
inertia surjects onto the order-three
quotient, hence is the whole cyclic group. In particular the cover
is connected. For a complete lift \(\tilde z\), the path
\(y_i=2^i\tilde zL\) satisfies
\[
 y_i-Fy_{i+1}=2^i\big([u]+[v]+[v^{-1}]\big)L\bmod V^2 .
\]
Removing the one-dimensional \(v\)-terms gives the repeating
coefficient word
\[
                    1,\ 2,\ 4,\ 8,\ 7,\ 5\pmod 9.
\]
By Lemma~\ref{lem:words} this class on the base has order nine and
least period six. The example concerns cyclic monodromy. It does
not assert sharpness for the dihedral inertia in Theorem~\ref{thm:D}.
\end{example}

\section{Cartier differentials and the Picard contribution}\label{sec:cartier}
We prove Theorem~\ref{thm:C}. All forms called absolute in the
geometric calculation are taken over \(k\). On the generic curve we
distinguish the absolute differential \(d\) from \(d_{Y/K}\).
The first part of the proof bounds the length-one kernel. The second
explains why this alone can miss factors of the return polynomial.

\subsection{A Laurent normal form}
Write \(Z^1(S)\) for the closed ordinary one-forms on a smooth affine
\(S\) over \(k\). At length one, \eqref{eq:log} becomes
\begin{equation}\label{eq:Cartier}
 H^1(S,\sL_1)\simeq \Omega^1(S)/(1-\cC)Z^1(S).
\end{equation}
Indeed \(\pi_1 Fx\) is closed and \(\cC\pi_1 Fx=\pi_1x\).
Each closed form is obtained in this way. Lift its Cartier image,
then correct the remaining exact differential by \(FdV=d\).
Moreover \(\ker\pi_1\subset N_1\subset(1-F)Q_1\).
The images of the two signs of \(1-\cC\) agree. Thus a class
represented by \(\eta\) on \(X_k\) belongs to \(E_1\) exactly when
\begin{equation}\label{eq:z}
             \eta=z-\cC z,\qquad z\in Z^1(U).
\end{equation}

\begin{lemma}\label{lem:normal}
Every class in \eqref{eq:Cartier} for \(S=X_k\) has a unique representative
of the form
\begin{equation}\label{eq:normal}
 \begin{split}
 \eta&=b(u)\ell+
    \sum_{3\nmid j} a_j(u)v^jdu+
    \sum_{\substack{j\ne0\\3\mid j}} b_j(u)v^j\ell,\\
 b&\in\bigoplus_{e\in I} k u^e,\qquad
 a_j\in k[u],\qquad b_j\in u k[u^3]+u^2 k[u^3].
 \end{split}
\end{equation}
The sums have finite support.
\end{lemma}

\begin{proof}
At \(3\nmid j\), subtract \(d(v^jf/j)\) to remove the coefficient
\(f v^j\ell\). At a nonzero \(j\) divisible by three, the \(du\) part
and the cube part of the \(\ell\) coefficient are closed, and Cartier
reduces their index to \(j/3\). At index zero it lowers polynomial
degree on the \(du\) part until that part vanishes. Constants times
\(\ell\) disappear by algebraic closedness, and \eqref{eq:ASW}
reduces the remaining coefficient. This gives existence. For uniqueness,
if a normal form equals \(z-\cC z\) on \(X_k\), take an outermost
nonzero Laurent index of \(z\) on either side. Cartier contracts its
absolute value, so the term at this index in the difference must be
closed. Every nonzero term of \eqref{eq:normal} at a nonzero index
is nonclosed. At index zero, closedness makes the \(\ell\) coefficient
of \(z\) a cube and one applies \eqref{eq:ASW}.
\end{proof}

\subsection{Two residue equations}
Assume the curve hypothesis and \eqref{eq:range}.
For \(\eta\) in \eqref{eq:normal} and a solution of \eqref{eq:z},
use a rational parameter \(w\) at either end and the logarithmic
basis \(du,d\log w\) on \(K((w))\). Write \(\operatorname{pol}\)
for the maximum pole order of the coefficients, or zero if they
are regular. Differentiation does not increase this bound.
On closed forms Cartier divides the bound by three, rounding down.
Indeed, use \(u,w\) as a \(3\)-basis and separate the exponents of
\(w\) modulo three. At index \(3j\) the \(du\) coefficient contributes
its one-variable Cartier image at \(j\), and the \(d\log w\)
coefficient contributes its cube root there, by closedness.
Indices prime to three are exact for a closed form. The same pole
estimate holds for the relative projection after geometric base change.

\begin{lemma}\label{lem:res}
If \(\eta\in E_1\) and \(z\) is as in \eqref{eq:z}, then
\begin{equation}\label{eq:three}
 \eta=b(u)\ell+(a_-(u)/v+a_+(u)v)\,du ,
 \qquad a_\pm\in k[u].
\end{equation}
At either end \(\operatorname{pol}z\le n\) and
\(\operatorname{pol}(z-\eta)\le n/3\). Moreover
\(z_{\Rrel}\) is a regular relative differential on \(Y\).
\end{lemma}

\begin{proof}
At \(P\) take the most negative Laurent index of \(\eta\), at
\(Q\) the most positive. If the outward index has absolute value
\(i\ge2\), then \(\operatorname{pol}\eta\le ni\), whence
\(\operatorname{pol}z\le ni\) by \eqref{eq:z}. The coefficient
of \(du\wedge\ell\) in \(d\eta\) at that index is nonzero by
\eqref{eq:normal}. In the logarithmic basis the order of
\(du\wedge\ell\) is exactly \(\delta_b-n+1\), by the different
formula. Distinct exterior indices have distinct orders. Since
\(d\eta=-d\cC z\), we obtain
\[
 ni-(\delta_b-n+1)\le ni/3 .
\]
Already \(i=2\) contradicts the strict upper bound in
\eqref{eq:range}. This proves \eqref{eq:three} and the two pole bounds.

Project \eqref{eq:z} to relative forms on \(Y_{\vk}\).
The projection of \(\eta\) is \(b\ellr\), which is regular.
Naturality of Cartier and contraction of logarithmic pole orders
show that \(z_{\Rrel}\) has at most simple poles at the ends.
Write \(R_P,R_Q\) for their residues. The residue theorem gives
\(R_P+R_Q=0\). To obtain a second equation, use
\[
 c_P=-A_P'/A_P,\qquad c_Q=A_Q'/A_Q ,
 \qquad {}'=\frac{d}{du}.
\]
In the absolute form \(\ell\) the \(du\) coefficient at fixed \(w\)
is regular with constant term \(c_b\). The order of the relative
part is \(\delta_b-n\ge n\), which absorbs the possible pole of
the \(du\) coefficient of \(z\). Write \(z\wedge\ell=du\wedge\beta\),
where \(\beta\) is determined as a relative form. The residues
of \(\beta\) are thus \(-c_bR_b\), and it has no other poles.
Consequently
\[
 R_P+R_Q=0,\qquad c_PR_P+c_QR_Q=0 .
\]
Since \(c_P-c_Q=-A_\times'/A_\times\ne0\), both residues are
zero. The relative form is regular.
\end{proof}

\subsection{The first part of the filtration}
For a rational three-torsion point \(T_0=[D]\in J[3](K)\), take
\(\divi h=3D\) and write \(d\log_{\Rrel} T_0=d_{Y/K}\log h\).
The rational point \(P\) ensures a rational divisor representative.
The form is well defined and regular, and the map is injective.
Indeed, vanishing after extension to \(\vk\) makes \(h\) a cube
there and the geometric divisor class zero. The same argument works
over every finite separable extension of \(K\). Define
\[
 W_K=d\log_{\Rrel} J[3](K),\qquad
 \FF_3\ellr\subseteq W_K\subseteq\sV .
\]
The distinguished line is the image of \((n/3)D_0\).

\begin{prop}\label{prop:first}
Assume the curve hypothesis, \eqref{eq:range} and either
\textup{(L)} or \textup{(G)}. The following map is well defined,
injective and \(\tau\)-equivariant,
\begin{equation}\label{eq:first}
 E_1\longrightarrow\sV/W_K,\qquad
 \eta\longmapsto [z_{\Rrel}-t\ellr],\qquad t^3-t=b^3 .
\end{equation}
\end{prop}

\begin{proof}
Choose \(t\in\ks\). In the algebraic closure
\(t-t^{1/3}=b\), so \eqref{eq:z} and Lemma~\ref{lem:res}
show that \(z_{\Rrel}-t\ellr\) is regular and Cartier-fixed.
Its Galois differences lie in \(\FF_3\ellr\), as do the changes
from choosing another root. If \(z\) changes, the difference is
an absolute Cartier-fixed form, hence \(d\log h\) with \(h\in K(Y)^\times\)
by the field calculation in Lemma~\ref{lem:log}. The orders of \(h\)
on \(Y^\circ\) are divisible by three. For horizontal points with
inseparable residue over \(K\), this uses the absolute conormal at
the corresponding height-one point of the smooth \(k\)-surface \(U\).
At \(P,Q\) use relative regularity and rationality of the ends.
Thus \(\divi_Y h=3D\), and the change lies in \(W_K\).
The normal form and these choices are compatible with addition and
with \(\tau\) modulo \(W_K\).

Suppose the image vanishes. Subtract from \(z\) the absolute logarithm
giving its \(W_K\) part. This form is regular on the generic curve,
which suffices in the following argument. Now \(z_{\Rrel}=t\ellr\),
so \(t\in K\) by geometric integrality. Since
\(b^3=t^3-t\), also \(b=(t-b)^3-(t-b)\).
By \eqref{eq:ASW}, \(b=0\) and \(t\in\FF_3\).
Subtract \(t\ell\) to obtain
\[
 z=y\,du,\qquad
 \eta=(a_-/v+a_+v)\,du .
\]
We show that \(y\in K[v^{\pm1}]\) in each of the two cases.

\proofpart{The local condition}
Write \(a_P=a_-\), \(a_Q=a_+\). At an index \(j\) from
\eqref{eq:local} with \(j>n/3\) and \(3\parallel j\), the coefficient
of \(z\) at \(-j\) is \(A_b r_{b,j}^3 a_b\,du\), since
\(\operatorname{pol}\cC z\le n/3\). The term of \(z\) at \(-j/3\)
is its Cartier image, with no \(d\log w\) part. Indeed \(\eta\)
has no term at that exponent. Closedness forces this \(du\)
coefficient to vanish since \(3\nmid j/3\). As \(r_{b,j}\ne0\),
\(\cC_K(A_ba_b\,du)=0\). Take \(f_b\in K\) with
\begin{equation}\label{eq:primitive}
                     d(A_bf_b)=A_ba_b\,du .
\end{equation}
All other polar coefficients in \eqref{eq:local} have cube ratios
to \(A_b\). Thus \(F_0=f_P/v+f_Qv\) has the property that
\(\eta-dF_0\) is regular at both ends. The equation
\((1-\cC)(z-dF_0)=\eta-dF_0\) eliminates all negative logarithmic
indices in \(z-dF_0\). In particular the function
\(y-a_-/v-a_+v\) is regular at the ends and on \(Y^\circ\).
It therefore belongs to \(K\).

\proofpart{The group condition}
On the closure over \(K'\), \((gy-y)du\) is Cartier-fixed
for \(g\in G\), hence an absolute logarithm. At each point above
the ends, the \(du\) coefficient of a logarithm in the basis
\(du,d\log w\) is regular, by rationality over \(K'\).
The separability of \(K'/K\) ensures that \(du\) is a basis of
\(\Omega^1_{K'/k}\). Away from the ends both terms are regular.
Thus \(gy-y\in K'\), giving an additive homomorphism from \(G\)
which vanishes on \(H\). A nonzero image would give such a homomorphism
to \(\FF_3\) by a linear functional. Hence \(y\) is fixed and belongs
to \(K'(v)\cap K(Y)=K(v)\), by geometric integrality.
Regularity over the open part gives \(y\in K[v^{\pm1}]\).

In either case the same outer-index comparison as in
Lemma~\ref{lem:normal}, now over \(K\) with absolute differentials,
forces \(a_-=a_+=0\). This proves injectivity.
\end{proof}

\subsection{Higher lengths and multiplicities}
We first record the leading coefficient calculation for the rational
Picard group. Over a finite separable extension \(K'/K\), evaluate
\(v\) on a degree-zero divisor by multiplying its values, with residue
norms and multiplicities. At \(P,Q\) use its leading coefficients
\(A_P^{-1},A_Q\). Weil reciprocity in the tame-symbol form
\cite{SerreAG} gives a homomorphism
\begin{equation}\label{eq:tame}
 \tau_v:J(K')\longrightarrow K'^\times/K'^{\times n},
 \qquad \tau_v(D_0)=A_\times^{-1}.
\end{equation}
Indeed the factors involving the other function at \(P,Q\) have
exponents \(\pm n\), and the signs are \(n\)-th powers. Changes of
uniformizer have the same ambiguity. A separable extension adds no
cube root of an element of \(K\). Thus \(3T_0=jD_0\) implies
\(3\mid j\). Subtracting \((j/3)D_0\) gives a rational three-torsion
point, uniquely modulo \(\langle(n/3)D_0\rangle\).

Put \(P'=\Pic(U)[3^{m-1}]\), with \(P'=0\) when \(m=1\).
The vertical lattice in \eqref{eq:vertseq} is free, so \(P'\)
injects into \((J(K)/\langle D_0\rangle)[3^{m-1}]\). This group
is finite, since representatives lie in \(J[n3^{m-1}](K)\).
The adjustment just proved gives a \(\tau\)-equivariant injection
\begin{equation}\label{eq:picinject}
             P'[3]\hookrightarrow W_K/\FF_3\ellr .
\end{equation}

\begin{lemma}\label{lem:Pic}
With \(E_1\) included by the power map \(h\mapsto h^{3^{m-1}}\)
on the logarithmic sheaves,
\begin{equation}\label{eq:higher}
       E_m[3]/E_1\ \hookrightarrow\
        \im\big(P'\longrightarrow\Pic(U)/3\big)
\end{equation}
equivariantly for \(\tau\).
\end{lemma}

\begin{proof}
Apply \eqref{eq:picbr} to the map \(\sL_1\to\sL_m\).
In the two power sequences for \(\Gm\) the left vertical map is
the identity and the middle one raises to \(3^{m-1}\).
Thus on the Brauer term the map is inclusion, while on the Picard
term it is multiplication by \(3^{m-1}\). Since \(\Pic(X_k)=0\),
every element of \(E_m[3]\) comes from a unique class of
\(H^1(X_k,\sL_1)\). Its restriction to \(U\) has zero Brauer image
and is represented by \(x\bmod3\) in \(\Pic(U)/3\). It vanishes
at length \(m\) precisely when
\[
          3^{m-1}x\in 3^m\Pic(U).
\]
Equivalently \(x\) has a representative in \(P'\), by subtracting
\(3y\) if \(3^{m-1}x=3^my\). The kernel of this assignment is
\(E_1\). This proves \eqref{eq:higher}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
The two exact sequences
\[
 \begin{aligned}
 0&\longrightarrow P'[3]\longrightarrow P'
     \xrightarrow{3}3P'\longrightarrow0,\\
 0&\longrightarrow 3P'\longrightarrow P'
     \longrightarrow P'/3P'\longrightarrow0
 \end{aligned}
\]
show that \(P'/3P'\) and \(P'[3]\) have identical composition
factors, with multiplicities, as finite groups with operator \(\tau\).
For instance, filter by invariant subgroups with simple quotients.
Each simple quotient is killed by three, and cancellation of the
factors of \(3P'\) gives the assertion. Characteristic polynomials
on the resulting \(\FF_3\)-spaces are therefore equal.
The target of \eqref{eq:higher} is a quotient of \(P'/3P'\).
Using \eqref{eq:first} and \eqref{eq:picinject} we get
\begin{equation}\label{eq:mult}
 \begin{aligned}
 \chi(E_1,\tau)&\mid\chi(\sV/W_K,\tau),\\
 \chi(E_m[3]/E_1,\tau)&\mid\chi(W_K/\FF_3\ellr,\tau).
 \end{aligned}
\end{equation}
The two right sides multiply to \(\chi(\sV_0,\tau)\).
Theorem~\ref{thm:A} identifies the characteristic polynomial on
\(E_m[3]\) with that on \(\cK_m[3]\) after scalar extension.
Passing to the stable stage proves divisibility in \eqref{eq:C}.
The trace kills \(\cK_\infty\) by \(n\), and its three-torsion
dimension bounds the number of cyclic factors. This proves the
abstract embedding.

Any nonzero class fixed by \(\rho^r\) has a nonzero multiple of
order three fixed by \(\rho^r\). Coprimality excludes such a multiple.
Finally the dimension of the geometric space of regular Cartier-fixed
forms is the geometric three-rank, by the logarithm description on
the geometric curve. The distinguished line accounts for one
dimension. When the resulting bound is one, the return on a cyclic
group of order dividing \(3^a\) has order dividing \(2\cdot3^{a-1}\).
\end{proof}

Formula~\eqref{eq:mult} uses two distinct subquotients of the same
filtration. It requires no semisimplicity and implies no equivariant
splitting. It does not determine Jordan blocks or lifts of the operator
to higher three-power coefficients.

\section{The noncube case in degree nine}\label{sec:nine}
We now work under all the hypotheses of Theorem~\ref{thm:D}.
We first extract the local coefficients from the inertia groups.
A geometric lemma gives the assertions on marked inputs, the
general bound on the stable kernel and a preliminary bound at
length one. Sections~\ref{sec:trace}--\ref{sec:quadric} prove
the lemma. Section~\ref{sec:equality} sharpens the preliminary
bound and treats the case of a nonzero first kernel.

\subsection{The two ends}
The action of \(\PSL_2(8)=\operatorname{PGL}_2(8)\) on
\(\PP^1(\FF_8)\) is sharply triply transitive. It is primitive,
so each element of \(\vk(Y)\) outside \(\vk(v)\) generates an
extension of degree nine over \(\vk(v)\). A point stabilizer has order \(56\).
A nonsplit torus \(S\) of order nine acts regularly. It is obtained
from \(\FF_{64}^\times/\FF_8^\times\) on the one-dimensional
\(\FF_8\)-subspaces of \(\FF_{64}\). The normalizer has order
eighteen, adding the involution of \(\FF_{64}/\FF_8\) which acts by
inversion. An element of order three acts irreducibly on the
two-dimensional vector space, with projective centralizer \(S\).
Thus distinct such Sylow subgroups intersect trivially. Inertia
at either end is the full normalizer of its wild subgroup.

Let \(Z\) be the normalization in the Galois closure. Over the
open part it is étale over \(Y^\circ\). Above the rational ends
the map \(Z\to Y\) is Galois of order \(56\), prime to three.
The residue degrees divide \(56\) by the degree formula for a
Galois cover. Hence the residue extensions there are separable,
and the regular curve is smooth at these points.
The model is geometrically integral by the group assumption.
The points above each end correspond geometrically to the cosets
of the normalizer of \(S\), and hence to the Sylow subgroups.
Exactly one is fixed by \(S\). It is \(K\)-rational, since it is
unique and has separable residue. At it the stabilizer for
\(Z\to Y\) has order two, generated by a reflection. By the lower
ramification formula \cite{SerreLF}, the different exponent on
\(Z\) over the line is
\[
              (18-1)+(9-1)+6(3-1)=37.
\]
The tame quadratic map to \(Y\) gives \(37=1+2\delta_b\).
Riemann--Hurwitz and the different formula now give
\begin{equation}\label{eq:gY}
 \delta_P=\delta_Q=18,\qquad
 g_Y=10,\qquad \divi(\ellr)=9P+9Q\sim18P .
\end{equation}

\begin{lemma}\label{lem:leading}
In any rational uniformizer \(w\) at \(b\) we have
\begin{equation}\label{eq:lead}
 V_b=A_bw^{-9}+B_bw^{-6}+C_bw^{-3}+O(1),\qquad
 B_b/A_b,\ C_b/A_b\in K^3,\qquad B_b\ne0 .
\end{equation}
In particular the alternative \textup{(L)} holds.
\end{lemma}

\begin{proof}
The relative derivative of \(V_b\) has order zero there, so the
only negative powers are multiples of three. On \(Z\) choose a
parameter \(z\) on which the reflection acts by negation, by taking
the anti-invariant part of a uniformizer. For this reflection \(t\)
the completed local ring below is
\(\widehat{\cO}_{Y,b}=K[[z]]^{\langle t\rangle}=K[[z^2]]\).
First use \(w=z^2\) in this completion. Over \(\vk\) write
\[
 h=w^{-3}+\beta_1 w^{-2}+\beta_2w^{-1},
 \qquad h^3\equiv V_b/A_b\pmod{\cO}.
\]
For a generator \(s\) of \(S\), \(s(h)-h\) is integral because
its cube is. Write \(s(z)=z(1+a z+\cdots)\) with \(a\in K^\times\)
by the first lower jump. The coefficient of \(z^{-3}\) in the
difference is \(a^3-a\beta_1\). Hence \(\beta_1=a^2\ne0\).
The coefficient of \(z^{-1}\) is \(a\beta_2\) plus an element
of \(K\), forcing \(\beta_2\in K\). A rational change of parameter
substitutes in this cube root of the principal part and renormalizes
its leading coefficient. In characteristic three \(w^{-3}\) adds
no term of order \(-2\) under such a substitution, so nonvanishing
is preserved.
\end{proof}

\subsection{A space of coefficients over separable extensions}
Let \(\mathcal L(D)=H^0(Y,\cO_Y(D))\), using the base-changed
space over an indicated extension when necessary. Define derivations
on \(K(Y)\) by
\[
 D=v\partial_v|_u,\qquad \delta=\partial_u|_v,\qquad
 \theta_b=\delta+c_bD,\qquad
 c_P=-A'_P/A_P,\quad c_Q=A'_Q/A_Q.
\]
They extend uniquely through separable extensions. We use \(D\)
over geometric constants as well, killing those constants.
No extension of \(\partial_u\) through a cube root of \(u\) is used.
We have \(D^3=D\) and \(c_P\ne c_Q\).

Let \(\sX\) be the \(\FF_3\)-space of functions defined over some
finite separable \(K'/K\) in \(\ks\) which satisfy
\begin{equation}\label{eq:X}
 \begin{aligned}
 x&=a+v b_0,\qquad a,b_0\in\mathcal L_{Y_{K'}}(9P),\\
 D^2x&=x-x^3,\\
 \theta_P a+v\theta_Q b_0+c_Qv b_0&\in K'(v).
 \end{aligned}
\end{equation}
The ambiguity in the first line comes from
\(\mathcal L(9P)\cap\mathcal L(9Q)=K'\), so the last condition
is independent of the decomposition. Put
\(\overline{\sX}=\sX/\FF_3\).
Over geometric constants use \(v\) as a \(3\)-basis.
The operator \(1-D^2\) extracts the part of a function with
\(v\)-exponent divisible by three. Hence \(D^2x=x-x^3\)
is equivalent to \(\Cr(x\ellr)=x\ellr\). The pole bounds make
this differential regular.

\begin{lemma}[Two independent coefficients]\label{lem:two}
If the classes of \(x_1,x_2\) in \(\overline{\sX}\) are independent,
there exists a \(K\)-involution \(\iota\) of \(Y\) interchanging
\(P,Q\), with
\begin{equation}\label{eq:invol}
 \iota^* v=\kappa/v,\qquad x_i+\iota^*x_i\in\FF_3\quad(i=1,2),
 \qquad \kappa\in K^\times .
\end{equation}
Moreover \(\dim_{\FF_3}\overline{\sX}\le2\).
\end{lemma}

The last line of \eqref{eq:X} permits an arbitrary error on the base.
This is essential for applying the lemma to solutions of
\eqref{eq:z}, which need not be logarithms of torsion divisors.

\begin{lemma}\label{lem:coeff}
The relative logarithms of \(J[3](\ks)\) have coefficients in
\(\sX\) with respect to \(\ellr\). The map \eqref{eq:first} for
this family takes values in
\[
 \sV'/W_K,\qquad
 \sV'=\sV\cap\{x\ellr:x\in\sX\}.
\]
\end{lemma}

\begin{proof}
For an absolute regular form \(\zeta=x\ell+y\,du\) on \(Y_{K'}\)
the relative projection bounds the poles of \(x\) by \(9P+9Q\).
By \eqref{eq:lead} the \(du\) coefficient of \(\ell\) at fixed
parameter is \(c_b+O(w^9)\). Thus \(y+c_bx\) is regular at \(b\)
and has pole order at most nine at the other end. Since
\(c_P\ne c_Q\), subtraction gives
\begin{equation}\label{eq:splitxy}
 x=a+vb_0,\qquad y=-c_Pa-c_Qvb_0+d_0,\qquad
 a,b_0\in\mathcal L(9P),\quad d_0\in K' .
\end{equation}
Here \(v\mathcal L(9P)=\mathcal L(9Q)\). If the form is closed,
\(\delta x-Dy=0\), giving the last line of \eqref{eq:X} with
right side zero. This applies to \(d\log h\) with \(\divi h=3D'\),
which is absolute regular by local removal of the triple powers.
Its relative part is Cartier-fixed.

For \(\eta\in E_1\) take any solution \(z\) on \(U\).
The local argument for \eqref{eq:primitive} applies before
subtracting any logarithm. At \(-6\) the coefficient of \(z\) is
\(B_ba_b\,du\), since \(\ell\) is regular and
\(\operatorname{pol}\cC z\le3\). At \(-2\) the form \(\eta\) has
no term, so closedness forces \(\cC_K(B_ba_b\,du)=0\).
The nonzero cube ratio \(B_b/A_b\) gives \eqref{eq:primitive}.
The analogous comparison from \(-9\) to \(-3\) would encounter
an additional term. Now \(\zeta=z-dF_0\) with
\(F_0=f_P/v+f_Qv\) has no negative logarithmic indices, by contraction.
Its relative residues vanish by Lemma~\ref{lem:res} and exactness
of the correction. Thus \(\zeta\) is absolutely regular on \(Y\).

Write \(z=x\ell+y\,du\). Restoring \(dF_0\) in \eqref{eq:splitxy}
adds only base Laurent terms to the two coefficients. Subtracting the
separable root \(t\) of \(t^3-t=b^3\) from \(x\) also changes the
last line of \eqref{eq:X} only by a base function.
By \eqref{eq:first}, \((x-t)\ellr\) is Cartier-fixed. Hence
\(x-t\in\sX\), as claimed.
\end{proof}

\subsection{All separable translations}
Put \(D_1=3D_0\) and \(W=J[3](\ks)\). The pairing
\eqref{eq:tame} implies
\begin{equation}\label{eq:seplift}
 J'[3](\ks)=W/\langle D_1\rangle,\qquad
 J'[9](\ks)=J[9](\ks)/\langle D_0\rangle .
\end{equation}
Indeed a lift with \(3T_0=jD_0\) can be adjusted as above. For
\(9T_0=jD_0\), the pairing forces \(9\mid j\), since a noncube
has order nine modulo ninth powers over every separable extension.
The equalities concern field-valued points throughout.

If \(D_1,T_1,T_2\) are independent in \(W\), their relative
logarithms are independent and \(D_1\) corresponds to \(\ellr\).
Lemmas~\ref{lem:two} and \ref{lem:coeff} give an involution
for this pair, with
\[
 d\log_{\Rrel}\big((1-\iota^*)T_i\big)
      =(x_i+\iota^*x_i)\ellr .
\]
By injectivity of the relative logarithm,
\((1-\iota^*)T_i\in\langle D_1\rangle\).
The involution preserves \(\langle D_0\rangle\) and so induces an
involution on \(J'\) fixing both \(\pi T_i\).

\begin{proof}[Proof of the marked assertions of Theorem~\ref{thm:D}]
Suppose first that \(d_s\ge3\) and a nonzero translation exists.
Choose \(z\in J'(K)[3^\infty]\) with \(\partial z\ne0\) of
least possible order \(3^s\) among such rational points.
By \eqref{eq:seplift} lift \(3^{s-1}z\ne0\) to \(T_1\in W\)
and complete \(D_1,T_1\) to an independent triple.
The resulting involution fixes \(3^{s-1}z\) and acts by negation
on \(D_0\). Since it is defined over \(K\),
\[
  3^{s-1}(1-\iota^*)z=0,\qquad
  \partial((1-\iota^*)z)=2\partial z\ne0 .
\]
This contradicts minimality. It is the order of a rational preimage
that must be minimized here.

If \(d_s\le2\), \eqref{eq:seplift} bounds
\(\dim_{\FF_3}J'[3](K)\) by one. Each finite group \(J'[q](K)\)
is therefore cyclic. The images \(\mathcal Z_m\) are nested cyclic
groups of exponent dividing nine, so their union is cyclic of order
dividing nine. When \(d_s=1\) it is zero.

Theorem~\ref{thm:B} now makes the marked unions cyclic with return
given by multiplication by a fixed unit modulo nine, or its reduction
modulo three. The unit has order dividing six. In particular each
nonzero marked kernel word on its periodic tail satisfies
\[
                  b_{i+1,e}=\varepsilon b_{i,e}
              \quad\text{for all }e,\qquad
              \varepsilon\in(\Z/9)^\times ,
\]
where a lift of the unit acts on the subgroup killed by nine.
The word \(3^{m-1}\lambda\) has infinitely many zero rows and
infinitely many nonzero rows modulo \(3^m\). It cannot satisfy this
recurrence, so \(\lambda_C\) has exact order \(3^m\) modulo \(3^m\).
The same holds over the generic base.
\end{proof}

\subsection{The full kernel}
The space \(\sV'\) in Lemma~\ref{lem:coeff} is \(\tau\)-stable.
The two ends are distinguished by \(v\), the logarithmic derivatives
\(c_b\) are independent of rational uniformizers, and the definition
of \(\sX\) uses the given coordinates. We may therefore use
\(\sV'\) in place of \(\sV\) in \eqref{eq:mult}.
Lemma~\ref{lem:two} bounds the degree of the resulting polynomial
by two. To analyze a nonzero marked class and the case of equality
we need a further rank comparison.

\begin{prop}\label{prop:rank}
Let \(h_1=\dim_{\FF_3} E_1\) and
\(m_1=\dim_{\FF_3}H_1^\circ\). Then
\begin{equation}\label{eq:rank}
 h_1\le2,\qquad (d_s-1)+(h_1-m_1)\le2 .
\end{equation}
If \(h_1=2\), then \(d_s=1\) and all the normal forms
\eqref{eq:three} in \(E_1\) satisfy
\begin{equation}\label{eq:symmetric}
                   b=0,\qquad a_-=\kappa a_+
\end{equation}
for one common \(\kappa\) as in \eqref{eq:invol}.
\end{prop}

\begin{proof}
Choose solutions \(z=x\ell+y\,du\) and roots \(t\) as in
\eqref{eq:first} on a basis of \(E_1\) and extend linearly.
The resulting map \(E_1\to\overline{\sX}\), \(\eta\mapsto[x-t]\),
is injective by Proposition~\ref{prop:first}.
Now quotient the target by the image of
\(W/\langle D_1\rangle\). If a class maps to zero, subtract the
absolute logarithm of the corresponding separable three-torsion
point over a finite separable extension \(K'\). Its relative
coefficient then lies in \(K'\).

We detail the descent of the other coefficient. On a regular form
of the shape \eqref{eq:splitxy}, if \(x\in K'(v)\) then the
terms of \(a\) and \(v b_0\) outside \(K'(v)\) vanish separately.
Indeed, take \(1,f_1,\ldots,f_{h-2}\) a basis of \(\mathcal L(8P)\)
with distinct pole orders, \(h=\dim\mathcal L(9P)\).
These orders are distinct modulo nine, so the functions are
independent over \(K'(v)\). Adjoining \(1/v\) gives a basis of
\(\mathcal L(9P)\) over \(K'\), and each coefficient
of an \(f_i\) in \(x\) has the form \(A+vB\). Its vanishing forces \(A=B=0\).
Thus \(y\) is also a base Laurent polynomial.
The same implication holds after adding \(dF_0\), or subtracting
an absolute logarithm regular on the generic curve.

It follows that the changed solution descends to the base Laurent
ring over \(K'\). The outer-index argument gives \(a_-=a_+=0\).
Such a class belongs to the marked part of \(E_1\), isomorphic
to \(H_1^\circ\) by \eqref{eq:ASW}, \eqref{eq:coc} and
Lemma~\ref{lem:normal}. The kernel after quotienting thus has
dimension at most \(m_1\), proving \eqref{eq:rank}.

If \(h_1=2\), choose the two basis images and the involution of
Lemma~\ref{lem:two}. Then \(x_i+\iota^*x_i\in2t_i+\FF_3\).
The left side belongs to \(K(Y)\), so \(t_i\in K\) by geometric
integrality. Hence \(b_i=0\). As
\(\iota^*\ell=d\log\kappa-\ell\), the \(\ell\) coefficient of
\(z_i-\iota^*z_i\) is a base function. After removing
\(d(F_{0i}-\iota^*F_{0i})\) the difference is absolutely regular.
The preceding argument applies to give a base Laurent form.
Thus \(\eta_i-\iota^*\eta_i\) represents zero in the Cartier
quotient over \(K[v^{\pm1}]\). At indices \(1,-1\) any nonzero
term would be nonclosed. The outer-index argument therefore gives
\eqref{eq:symmetric}.
The same involution works on the span of these two forms.
In particular \(m_1=0\), and \eqref{eq:rank} forces \(d_s=1\).
\end{proof}

\begin{proof}[Proof of the stable-kernel assertions of Theorem~\ref{thm:D}]
We prove here the assertions preceding \eqref{eq:lineD}.
The degree-two bound from \(\sV'\) and the trace give the embedding
in \eqref{eq:D}, hence \(|\cK_\infty|\le81\).
When \(m_1>0\), cyclicity gives \(m_1=1\), and
Proposition~\ref{prop:rank} gives \(h_1=1\).
A nonzero translation then forces \(d_s=2\). The rational point of
\(J'[3]\) giving it has a lift in \(W\) which cannot be rational.
Thus \(d_K=1\). Equations~\eqref{eq:picinject} and \eqref{eq:higher}
leave no extra three-torsion, proving cyclicity of the full kernel.

On \(\cK_\infty/3\cK_\infty\) the return is an invertible linear
map in dimension at most two. Its order divides eight when its
characteristic polynomial is irreducible quadratic, and divides
six in the split case, by Jordan form. An automorphism \(1+N\)
which is trivial on this quotient satisfies \(N^2=3N=0\) because
\(9\cK_\infty=0\), hence \((1+N)^3=1\). Thus one exponent,
\(24\) or \(18\), suffices on every level of a given cover.
The common multiple \(72\) works for all such covers. For a cyclic
group of order dividing nine the exponent for automorphisms divides
six. The representative statement follows from Theorem~\ref{thm:A}.
\end{proof}

We record the length-two analogue of Lemma~\ref{lem:Pic}.
For \(m\ge2\), identify \(H^1(X_k,\sL_2)\) with the nine-torsion
of \(H^1(X_k,\sL_m)\) by the \(3^{m-2}\)-power map. This follows
from \eqref{eq:picbr} and \(\Pic(X_k)=0\). Since \(9E_m=0\)
by trace, the group \(E_m\) corresponds exactly to the classes
of length two whose pullbacks to \(U\) lie in
\begin{equation}\label{eq:depthtwo}
 \frac{\Pic(U)[3^{m-2}]+9\Pic(U)}{9\Pic(U)}
       \ \subseteq\ \Pic(U)/9
       \ \hookrightarrow\ H^1(U,\sL_2) .
\end{equation}
Indeed the map on the Brauer terms is inclusion. A pullback
with zero Brauer image is given by \(x\bmod9\) on the Picard
term. Its image vanishes at length \(m\) if and only if
\(3^{m-2}x=3^m y\) for some \(y\in\Pic(U)\), or equivalently
\(x-9y\in\Pic(U)[3^{m-2}]\). This proves \eqref{eq:depthtwo}.
In particular \(d_K=1\) implies stabilization from length two,
since \eqref{eq:picinject} then excludes all three-primary Picard
torsion.

\section{From two differentials to a projective model}\label{sec:trace}
We prove Lemma~\ref{lem:two}. Work with two independent classes
as in that lemma over a common finite separable field \(K'/K\).
All geometric dimension and intersection calculations may be made
over \(\vk\). A constant in a calculation over \(K'(v)\) means an
element of \(K'\), possibly varying with \(u\).

\subsection{The complete linear system}
Set \(s=1/v\), \(\calH=\cO_Y(9P)\), \(h=h^0(\calH)\). By
\eqref{eq:gY}, \(\omega_{Y/K}\simeq\calH^{\otimes2}\) and
\[
                  h^0(2\calH)=10,\qquad h^0(3\calH)=18 ,
\]
where additive notation for line bundles is used. Choose a basis
\(1,f_1,\ldots,f_{h-2}\) of \(\mathcal L(8P)\) over \(K\) with
distinct pole orders. Let \(\mathcal M\) be their span over the
rational function field in \(v\), and \(\mathcal M^2\) the linear
span of their products. The \(2(h-1)+1\) functions given by this
basis, its products by \(s\), and \(s^2\), are independent over
the constants by pole order. Passing to the rational function
field loses at least \(h\) dimensions in \(\mathcal L(18P)\).
Hence
\[
                   h-1\le\dim\mathcal M^2\le 10-h .
\]
In particular \(h\le5\). If \(h=5\), evaluation on the nine
geometric sheets gives nine points spanning projective three-space.
This follows by splitting the separable algebra and evaluating
the four independent functions. Triple transitivity makes any
three points independent. Choose four as the coordinate points.
Each of the remaining points has at least three nonzero coordinates,
and the off-diagonal quadratic monomials recover its coordinate
ratios. Two of these remaining points thus give two independent
vectors of off-diagonal monomials. Together with the four coordinate
points, quadratic evaluation has rank at least six, contradicting
\(10-h=5\). Therefore
\begin{equation}\label{eq:h}
                         2\le h\le4 .
\end{equation}

With \(f\) the column of nonconstant basis functions, write
\begin{equation}\label{eq:pencil}
 \mbf x=\begin{pmatrix}x_1\\x_2\end{pmatrix}
     =\Pi(v) f+\mbf r(v),\qquad
 \Pi=A+v B,\qquad
 \mbf r\in\langle1,v,v^{-1}\rangle_{K'}^2 .
\end{equation}
Here \(A,B\) are coefficient matrices, local to the geometric proof.
The three forms \(\ellr,x_1\ellr,x_2\ellr\) are linearly independent
even over geometric constants. In a shortest relation normalize one
coefficient to one, apply Cartier, and subtract. Minimality forces
all coefficients into \(\FF_3\), a contradiction. The span also
meets \(\ker\Cr\) trivially. Since \(v\ellr\) and
\(v^{-1}\ellr\) are independent exact forms, a constant dependence
of the two rows of \((A\ B)\) is impossible.

Suppose the two rows of \(\Pi\) are dependent over \(K'(v)\).
Factoring out a common primitive polynomial row, its degree cannot
be one, since that would give constant dependence. Thus the rows
are \((\alpha_i+v\beta_i)e\) for a common constant row \(e\),
with two independent coefficient pairs. Put \(g=e f\).
Use the last line of \eqref{eq:X} modulo \(K'(v)+K'(v)g\).
It gives \(\alpha_i\theta_P g+v\beta_i\theta_Qg=0\) in the quotient
for both \(i\). Hence \(\theta_Pg,\theta_Qg\) belong to this
two-dimensional space, which is then stable under \(D\) since
\(c_P\ne c_Q\). For each \(i\), \(1,x_i\) form a basis of this
space. The second line of \eqref{eq:X} then puts \(x_i^3\) in
\(K'(v)+K'(v)x_i\). This makes the degree of \(x_i\) at most
three, contrary to primitivity. We conclude that
\begin{equation}\label{eq:fullpencil}
                    h=4,\qquad \det\Pi\ne0 .
\end{equation}
The complete linear system gives
\[
       Y\longrightarrow\PP^3,\qquad
       [X:S:x:y]=[1:s:f_1:f_2].
\]
The sections \(X,S\) have divisors \(9P,9Q\), so the image avoids
the centre \(X=S=0\). Primitivity makes the map birational onto
a nondegenerate integral curve \(\Gamma\) of degree nine, with
normalization \(Y\).

\subsection{The trace identities}
Write \(\Tr\) for the trace of the degree-nine extension.
For a function regular on \(Y^\circ\) with pole orders at most
\(i,j\) at \(P,Q\), the orders of its trace at \(0,\infty\)
are at least
\begin{equation}\label{eq:trbound}
       \left\lfloor\frac{18-i}{9}\right\rfloor,\qquad
       \left\lfloor\frac{18-j}{9}\right\rfloor ,
\end{equation}
by the inverse different. Every product of at most three of the
\(f_i\) has zero trace, including the empty product, since
\((i,j)=(24,0)\) gives \((-1,2)\). Put
\(q_f=(f_1^2,f_1f_2,f_2^2)^{\trans}\).
For a matrix \(M\) write \(M^{[3]}\) for entrywise cubing.
Use the matrices
\begin{equation}\label{eq:tables}
 \begin{aligned}
 H_4&=v^2\Tr(q_f q_f^{\trans}),&
 C_f&=v^2\Tr(f^{[3]} f^{\trans}),\\
 T_P&=v\Tr((\theta_P f)q_f^{\trans}),&
 T_Q&=v^2\Tr((\theta_Q f)q_f^{\trans}),\\
 G_f&=v^2\Tr((Df)(Df)^{\trans}).
 \end{aligned}
\end{equation}

Each \(\theta_b\) is regular at its own end. Indeed the \(du\)
coefficient of \(\ell\) differs from \(c_b\) by \(O(w^9)\), while
\(\ellr\) has order nine. At the opposite end \(\theta_b w\)
has pole order at most nine. On the open curve the derivations are
regular by étaleness. Thus the unscaled products for
\(H_4,C_f,T_P,T_Q,G_f\) have respective pole bounds
\[
             (32,0),\ (32,0),\ (25,9),\ (34,0),\ (36,18).
\]
For \(T_P,T_Q\) these use the fact that a regular function has
regular derivative in a local parameter. Formula~\eqref{eq:trbound}
makes the first four matrices constant and \(G_f\) polynomial in
\(v\) of degree at most two. Removing one undifferentiated factor
from each \(T\) gives bounds \((17,9),(26,0)\), hence
\begin{equation}\label{eq:short}
 \Tr(\nabla f_i)=\Tr((\nabla f_i) f_j)=0,\qquad
                 \nabla=\theta_P,\theta_Q,D .
\end{equation}
For \(D\) take the difference of the other two derivations.
The tensors \(T_P,T_Q\) are symmetric in all three indices.
Differentiate the vanishing traces of cubic monomials, using
\(2a+b=0\Rightarrow a=b\) in characteristic three for repeated
indices. Derivations commute with trace by separability.

Multiply the last line of \eqref{eq:X} by \(q_f^{\trans}\) and
take trace. Terms from derivatives of constants and the arbitrary
base error vanish by the short traces. Also
\(\Tr((Dx_i)x_j)=0\) by \eqref{eq:short}. Differentiating this
identity and using \(D^2x_i=x_i-x_i^3\) gives
\(\Tr((Dx_i)(Dx_j))=\Tr(x_i^3x_j)\).
After expanding and cancelling \(\Pi^{\trans}\), we get
\begin{equation}\label{eq:matrix}
             AT_P+BT_Q=0,\qquad
             \Pi G_f=\Pi^{[3]}C_f .
\end{equation}
All these identities respect changes \(f\mapsto M f+b_0+b_1s\)
with invertible constant \(M\) and constant columns \(b_i\).
Indeed, \(\widetilde\Pi=\Pi M^{-1}\) and
\(\widetilde{\mbf r}=\mbf r-\widetilde\Pi(b_0+b_1s)\), so the
base terms still have exponents in \(\{-1,0,1\}\).
Derivatives on the coefficients and the added base terms contribute
only short traces. Pole estimates are made in the initial basis
before these changes.

\subsection{Which quadratic relations are geometric}
The trace form over \(K(v)\) is nondegenerate and \(\mathcal M\)
is totally isotropic. Thus \(\mathcal M^\perp/\mathcal M\) is a
nondegenerate three-dimensional space. The following argument
recovers its constant structure. Set
\[
 V_2=\mathcal L(18P),\qquad
 N_2=\langle1,s,s^2,f_1,f_2,sf_1,sf_2\rangle_K,\qquad B_2=V_2/N_2 .
\]
If the nonconstant pole orders are \(a<b\le8\), those of the seven
generators are distinct. Complete them to a basis of \(V_2\)
with distinct pole orders, using the rational point \(P\).
The three additional orders belong to \(10,\ldots,17\) and avoid
\(9+a,9+b\). Hence the three added functions and \(1,f_1,f_2\)
have distinct orders modulo nine and are independent over \(K(v)\).
For \(g\in V_2\) the trace of \(g f_i\) vanishes by the bound
\((26,0)\), and \(\Tr g=0\) as well. Consequently
\[
 B_2\otimes_K K(v)\simeq\mathcal M^\perp/\mathcal M,\qquad
 \langle\bar g,\bar h\rangle=v^2\Tr(gh)\in K\quad(g,h\in V_2).
\]
The last assertion uses the bound \((36,0)\). The induced
constant pairing is nondegenerate. Write \(B_*\) for its matrix
and \(T_q\) for the columns of the three entries of \(q_f\)
in \(B_2\). Then
\begin{equation}\label{eq:gram}
                   H_4=T_q^{\trans} B_*T_q,\qquad \det B_*\ne0 .
\end{equation}
A geometric quadratic relation is precisely a vector of
\(\ker T_q\), extended by the uniquely determined terms from \(N_2\).
This remains true after geometric extension. A vector in
\(\ker H_4\) alone need not give such a relation if the restricted
pairing is degenerate.

If \(\det H_4=0\), there is a quadric over \(K\), unique up to
scalar even geometrically. Two independent quadrics without a
common factor have intersection of degree four, and a common
linear factor would put the integral image in a plane.
The quadric has rank three or four. The image can have singularities. We compute intersection lengths
on its normalization \(Y\).
If \(\det H_4\ne0\) there is no quadratic relation.
There are at least two independent cubic equations, since
\(20>h^0(3\calH)=18\). They have no common factor by integrality
and the absence of relations of smaller degree. Their complete
intersection is pure of degree nine and arithmetic genus ten
by the Koszul resolution. The integral image accounts for its
whole degree and there are no embedded components. The normalization
also has genus ten, so the image is smooth geometrically and equals
\(Y\). Both models retain the projection \([X:S]\).

\subsection{A common endpoint calculation}\label{sec:edge}
For a local parameter \(w\) at either end,
\(Dw=\gamma w^{-9}+O(w^{-8})\) with \(\gamma\ne0\), by
\eqref{eq:gY}. For \(g=cw^j+O(w^{j+1})\) the coefficient of
\(w^{j-20}\) in \(D^2g\) is
\begin{equation}\label{eq:j}
                       c\gamma^2 j(j-10) .
\end{equation}
In particular the derivative has a pole for \(j=2,5,8\)
and \(c\ne0\). If both entries of \(\Pi f\) in \eqref{eq:pencil} are
regular at an end, then so are the entries of \(\mbf r\).
Otherwise \(x_i^3\) would have a pole of order \(27\), while
\(D^2\) on a regular part has pole order at most \(19\) and on
the Laurent base term at most nine. This contradicts
\eqref{eq:X}. Consequently \(D^2\) of either entry of \(\Pi f\)
is regular there, as it is for any constant linear combination
plus any regular base function. This uses linearity of \(D^2\) alone. General constant
combinations need not preserve a Cartier-fixed equation.

\section{The intersection of two cubics}\label{sec:cubic}
Assume \(\det H_4\ne0\). We first show that \(C_f\) is invertible
on the actual projective model. This step uses the curve and its
projection, with no assumption on a Galois difference of \(x_i\).

\subsection{The highest binary cubics and the Jacobian}
Let \(F,G\) be the two homogeneous equations of degree three.
Here \(F\) is a polynomial, local to this proof. Subscripts \(0,1,2,3\)
on the equations denote the degree in the fibre coordinates \(x,y\).
Their top binary cubics \(F_3,G_3\) are coprime because the curve
avoids the projection centre. Write
\[
 m_i=v^2\Tr(f_1^{4-i}f_2^i),\qquad
 \Phi=\begin{pmatrix}m_0&m_1&m_2&m_3\\m_1&m_2&m_3&m_4\end{pmatrix}.
\]
Multiplying each cubic by \(f_1,f_2\) on \(X=1\) and taking traces
gives \(\Phi F_3=\Phi G_3=0\) in coefficient notation. The first
three columns are the first two rows of \(H_4\), so \(\Phi\) has
rank two. Thus
\begin{equation}\label{eq:Phi}
 \ker\Phi=\langle F_3,G_3\rangle,\qquad
 \Phi|_{\langle x^3,y^3\rangle}=C_f^{\trans}.
\end{equation}
Over \(\vk\) the subspace of pure cubes in the pencil of highest
forms has dimension \(2-\rank C_f\).

The fibre Jacobian \(\mathcal J=F_xG_y-F_yG_x\) satisfies the
polynomial identity
\begin{equation}\label{eq:jac}
           \mathcal J=\gamma X^2 S^2+L_F F+L_G G,\qquad
           \gamma\ne0 ,
\end{equation}
where \(L_F,L_G\) are linear forms. To see this, use the two
charts \(X=1\) and \(S=1\). In local coordinates \((t,\xi,\eta)\)
with \(t\) the base coordinate, the vector of signed minors of the
full Jacobian generates the tangent kernel over the local ring.
The derivatives of \((t,\xi,\eta)\) in a uniformizer give another
primitive generator, since their coordinate differences generate the
maximal ideal. Thus the order of the fibre minor equals the order
of the derivative of \(t\), namely the different exponent.
The divisor of \(\mathcal J|_Y\) is \(18P+18Q\), also the divisor
of \(X^2S^2|_Y\). The ratio is constant. The ideal of a projective
complete intersection here is saturated, by depth two of its
homogeneous coordinate ring, so the degree-four identity follows.
If \(F_3=x^3\), there is no degree-four fibre term on the left.
Coprimeness of \(F_3,G_3\) forces \(L_F,L_G\) to be base forms.

\subsection{Excluding rank one}
By \eqref{eq:Phi} and a geometric linear change take
\[
 F_3=x^3,\qquad G_3=y^3+\alpha x^2y+\beta xy^2,\qquad
 (\alpha,\beta)\ne(0,0).
\]
Set \(l=\beta y-\alpha x\). The gradient of \(G_3\) is
\((yl,-xl)\). In fibre degrees three and two,
\[
  \mathcal J_3=l F_2=L_F F_3+L_G G_3,\qquad
  \mathcal J_2=-l F_1+\det\partial_{x,y}(F_2,G_2).
\]
If \(F_2=0\), the first equation makes both multipliers zero,
and the second gives \(F_1=0\), contradicting \eqref{eq:jac}.
The pencil of highest cubics has a one-dimensional subspace divisible
by \(l\), by evaluation at the point \(l=0\).
Thus \(F_2=M Q_2\), \(L_F=\mu M,L_G=\nu M\), where \(M\) is
a nonzero base linear form and \(Q_2\) a nonzero constant binary
quadratic. At \(M=0\) the degree-two identity implies \(F_1=0\)
on that fibre, so \(M\) divides all coefficients of \(F_1\).
There both fibre derivatives of \(F\) vanish. By \eqref{eq:jac}
this is one of the two ends. Interchange \(X,S\) if necessary
and scale so that \(M=X\). In this subsection \(s=S/X\) denotes
the resulting coordinate. On \(X=1\), \(F_2\) is constant and
\(F_1\) has coefficients of degree at most one in \(s\).

\proofpart{Case \(\beta\ne0\)}
Translate \(y\) by \((\alpha/\beta)x\) and remove a pure \(x^3\)
term from \(G_3\). Then \(G_3=y^2(y+\beta x)\) and \(Q_2\) is
proportional to \(y(y+\beta x)\). In coordinates
\(Y_1=y,\ Z=y+\beta x\), rescale \(F\) and translate \(Y_1,Z\)
by base linear forms to eliminate the two linear terms of \(F\).
This is possible because the cross coefficient is nonzero and
cubing adds only base terms under translations. We obtain
\[
 F=(Z-Y_1)^3+dY_1Z+p(s),\qquad G_3=Y_1^2 Z,\qquad d\ne0 .
\]
Comparing cubic parts of \eqref{eq:jac} gives, with a possibly
rescaled \(\gamma\ne0\),
\[
             d(ZG_Z-Y_1G_{Y_1}+G)=\gamma s^2 .
\]
The weight \(j-i+1\) on \(Y_1^iZ^j\) vanishes modulo three in
positive degree at most three only for \(Y_1^2 Z,Z^2,Y_1\).
It follows that
\[
 G=Y_1^2Z+B(s)Z^2+E(s)Y_1+(\gamma/d)s^2,\qquad
           \deg B\le1,\quad\deg E\le2 .
\]
On \(X=0,S=1\) the last term vanishes after homogenization.
Write \(r^3=-[s^3]p,\ B_1=[s]B,\ E_2=[s^2]E\), with brackets
denoting coefficient extraction. On the support \(Z=Y_1+r\).
The resulting cubic is
\[
 Y_1^3+(r+B_1)Y_1^2+(E_2-rB_1)Y_1+B_1r^2 .
\]
The fibre has one point, so \(B_1=-r,\ E_2=-r^2\), giving
\((Y_1,Z)=(r,-r)\). The original fibre derivatives of \(G\)
are \(-Y_1 Z+E_2,\ Y_1^2-B_1 Z\), both zero there, as are those
of \(F\). This contradicts smoothness of the complete intersection.

\proofpart{Case \(\beta=0\)}
Here \(\alpha\ne0\) and \(Q_2=d x^2\) with \(d\ne0\).
A base linear translation of \(x\) removes its linear term in \(F\).
On \(X=1\) write
\[
 \begin{aligned}
 F&=x^3+d x^2+c y+p,\\
 G&=y^3+\alpha x^2y+A x^2+Bxy+D_2 y^2+E x+H y+N,\\
 \mathcal J&=-\alpha d F+\gamma s^2 .
 \end{aligned}
\]
The coefficients \(c,A,B,D_2\) have degree at most one,
\(E,H\) at most two and \(p,N\) at most three. The coefficient
of \(xy\) in the Jacobian gives \(dD_2+\alpha c=0\).
At \(X=0,S=1\), \(F\) fixes \(x\) uniquely. The monic cubic
in \(y\) on this fibre has one root, so \([s]D_2=0\).
Thus \(c\) is constant. If it were zero, \(x\) would have degree at most
three over the base field, contrary to primitivity.
All fibre coordinate changes used here are invertible over the base
field of rational functions, and \(1,x,y\) remain independent there.

Put \(W=-(x^3+dx^2+p)/c\), \(R(s,x)=G(s,x,W)\).
The substitution is valid also at the other end \(s=0\). We have
\[
 R_x=-\mathcal J(s,x,W)/c=-(\gamma/c)s^2,\qquad
 [x^9]R=-c^{-3},\qquad
 [x^6]R=-d^3/c^3+D_2/c^2 .
\]
In particular the sixth-degree coefficient is constant. At \(s=0\)
the degree-nine polynomial has a single root, hence is a scalar
multiple of a ninth power of a linear polynomial. Its sixth-degree
coefficient therefore vanishes identically. The remaining equation is
\[
           -c^{-3}x^9+r_3(s)x^3-(\gamma/c)s^2x+r_0(s)=0 .
\]
The nonconstant part is separable additive. Its kernel has nine
elements, and the roots form a torsor for that two-dimensional
\(\FF_3\)-space. This is the original degree-nine field, since
\(y=W\). Its geometric monodromy would embed in
\(\operatorname{AGL}_2(3)\), of order \(432\), impossible for a
group of order \(504\). This completes the rank-one case.

\subsection{Excluding rank zero}
If \(C_f=0\), choose \(F_3=x^3,\ G_3=y^3\). Comparison of degree
three in \eqref{eq:jac} gives \(L_F=L_G=0\), so
\(\mathcal J=\gamma X^2S^2\) identically. For coefficient rows
\((a,b,c)\), \((d,e,f_*)\) of \(F_2,G_2\) in \(x^2,xy,y^2\),
the coefficients of the quadratic part of the Jacobian are
\[
               bd-ae,\qquad af_*-cd,\qquad ce-bf_* .
\]
Their vanishing says the rows are proportional over the generic
base. If both vanish, the generic system is
\(z^{[3]}+L_0 z+\text{constant}=0\) for \(z=(x,y)^{\trans}\)
and \(L_0\) invertible. Its nine distinct solutions again form
an affine plane over \(\FF_3\), which is impossible.

Otherwise write the quadratic part as \(\mbf h\,Q_2\) and the
linear part as \(L_0z\), over the generic base. The derivative matrix
is \(L_0+\mbf h(\nabla Q_2)^{\trans}\), and comparison of constant
and linear terms gives
\[
        \det L_0\ne0,\qquad
        (\nabla Q_2)^{\trans}L_0^{-1}\mbf h=0 .
\]
Thus the polarization of \(Q_2\) has a nonzero kernel, so \(Q_2\)
is a scalar times a square. In a nonzero original row
\(XQ_0+S Q_1\) the direction of that square is constant.
Indeed the determinant of the polarization vanishes identically.
If \(Q_0,Q_1\) were nonzero squares up to scale with distinct
directions, in coordinates adapted to the two directions this
determinant would be a nonzero multiple of \(XS\). The other row
has the same direction by proportionality. A constant fibre change,
followed by the inverse of its entrywise cube on the equations,
gives homogeneous equations
\[
 \begin{aligned}
 F&=x^3+v_1 y^2+Ax+By+p,\\
 G&=y^3+w_1 y^2+C_1 x+Dy+q_0,\\
 Aw_1-v_1 C_1&=0,\qquad AD-BC_1=\gamma X^2S^2 .
 \end{aligned}
\]
Here \(v_1,w_1\) are base linear forms and \(A,B,C_1,D\)
are base quadratics.

Suppose \(w_1\ne0\) at one end. Translate its unique point to the
origin. The second column of the linear part changes by a multiple
of \((v_1,w_1)^{\trans}\), preserving the relations.
At that end let \(r=v_1/w_1\) and \(b=B-rD\).
Then \(F-rG=x^3-r y^3+b y\) and \(b C_1=0\).
If \(b=0\), substitute \(x=\rho_0 y\) on the support, with
\(\rho_0^3=r\). If \(b\ne0\), then \(C_1=0\), and every root
of \(G\) in \(y\) lifts to a unique \(x\). In either case a monic
cubic in \(y\) with nonzero quadratic coefficient \(w_1\) must
have only one root. This is impossible in characteristic three.
Thus \(w_1\) vanishes at both ends and is identically zero.
Now \(v_1\ne0\) as a form, so \(C_1=0\) identically. The second
equation gives \(y\) degree at most three over the base field,
again impossible by the independence of \(1,x,y\) and primitivity. We have proved
\begin{equation}\label{eq:fullC}
                 \det H_4\ne0\quad\Longrightarrow\quad\det C_f\ne0 .
\end{equation}

\subsection{The matrix pencil is scalar up to a constant factor}
In the nondegenerate space \(\mathcal M^\perp/\mathcal M\)
the entries of \(q_f\) are now a basis. By \eqref{eq:short} the
entries of \(Df\) belong to \(\mathcal M^\perp\). Therefore
\begin{equation}\label{eq:GH}
 T(v)=v^2\Tr((Df)q_f^{\trans})
      =\frac{vT_P-T_Q}{c_P-c_Q},\qquad
 G_f=T(v)H_4^{-1}T(v)^{\trans} .
\end{equation}
Take \(v_0\in k^\times\) with \(\Pi(v_0)\) invertible and replace
\(f\) by \(\Pi(v_0)f\), keeping the two given solutions.
With \(w=v-v_0\) we have \(\Pi=I+wR_0\).
By \eqref{eq:matrix}, \(T(v)=\Pi(v)T(v_0)\) and
\(G_f(v_0)=C_f\). Indeed \(A=I-v_0R_0,\ B=R_0\) gives
\(T_P=R_0(v_0T_P-T_Q)\). Thus \(C_f\) is symmetric and
\[
        (I+wR_0)^2 C_f(I+wR_0)^{\trans}
             =(I+w^3 R_0^{[3]}) C_f .
\]
The linear coefficient gives \(R_0C_f=C_fR_0^{\trans}\).
Moving the transpose factor to the left and using \eqref{eq:fullC}
then gives \(R_0^3=R_0^{[3]}\). If the eigenvalue is repeated,
the matrix cube is scalar and hence so is \(R_0\). If the eigenvalues
are distinct, their cubes are distinct. The equality forces each
eigenline to be stable under coordinatewise cubing, hence defined
over \(\FF_3\). A simultaneous change of the two solutions and
the functions over \(\FF_3\) diagonalizes \(R_0\).

In the latter basis \(C_f\) is diagonal. Both \(T(v_0)\) and
\(R_0T(v_0)\) are symmetric three-index tensors, so mixed indices
vanish. The fourth moments then give
\[
 T(v_0)=
 \begin{pmatrix}r&0&0\\0&0&t\end{pmatrix},\qquad
 H_4=\begin{pmatrix}a&0&c\\0&c&0\\c&0&e\end{pmatrix}.
\]
Here \(rtc(ae-c^2)\ne0\) by invertibility. Formula~\eqref{eq:GH}
gives the off-diagonal entry \(-rtc/(ae-c^2)\ne0\) of \(C_f\),
a contradiction. Returning to the original basis proves
\begin{equation}\label{eq:proportion}
               \Pi=(\alpha+\beta v)M_0,\qquad
               M_0\in\GL_2(K') .
\end{equation}

Let \(a<b\) be the two nonconstant pole orders at \(P\).
If \(a\le6\), each \(f_1^3 f_j\) has pole order at most \(26\),
so \eqref{eq:trbound} makes the first row of \(C_f\) zero.
Thus \((a,b)=(7,8)\). At the other end use
\(g_i=v(f_i-f_i(Q))\) in \(\mathcal L(8Q)\). If a linear combination
of the \(g_i\) were a nonzero constant, division by \(v\) would
give a pole of order nine at \(P\), while each \(f_i-f_i(Q)\)
has pole order at most eight. A nontrivial combination equal to zero
would contradict independence of \(1,f_1,f_2\). Thus \(1,g_1,g_2\) form a basis.
The short traces give the same matrix \(C_f\) after exchanging
the ends. Applying the pole-order argument to this basis shows
that the first and second jets of \(f_i-f_i(Q)\) at \(Q\) are
independent. If \(\beta=0\), both entries of \(\Pi f\) are regular
at \(Q\) and a combination after subtracting a constant has order two. Section~\ref{sec:edge} gives a contradiction. When
\(\alpha=0\), exchange the ends and use the \(g_i\) to obtain the
same contradiction.

\subsection{A reflection on the complete intersection}
Write \(\Pi=(1+\lambda_0v)M_0\). By \eqref{eq:GH} the two \(T\)
matrices cannot both be zero. The equation
\(T_P+\lambda_0T_Q=0\) in the original \(K\)-basis implies
\(\lambda_0\in K^\times\). Put \(s_*=-\lambda_0\).
On the étale fibre \(s=s_*\), both the first and second \(D\)
derivatives of \(1+\lambda_0v\) are \(-1\), giving
\[
        D^2\big((1+\lambda_0 v)f\big)=Df-f
           \qquad\text{on that fibre}.
\]
By \eqref{eq:X} and invertibility of \(M_0\), \(Df-f\) has a
common value \(c\) at the nine points. This value belongs to \(K^2\)
by descent of the diagonal scalar in the finite étale fibre algebra.
The tangent vector \([0:-s_*:Df]\) at each point shows that all
nine tangent lines contain \([1:-s_*:-c]\).

Set \(W=S+s_*X,\ R=S-s_*X\) and
\(\mbf Y=(x,y)^{\trans}+cX\). The common point is the \(R\)-coordinate
point and the nine points lie in \(R=0\). The derivatives of both
cubics with respect to \(R\) restrict to quadrics vanishing at those
points. The reduced plane section is a complete intersection of two
cubics and its homogeneous ideal is saturated, so it contains no
nonzero quadric. Thus the equations take the vector form
\begin{equation}\label{eq:reflection}
       \mbf F=A_3(W,\mbf Y)+R^2 L_1(W,\mbf Y)+R^3\mbf e .
\end{equation}
We prove \(\mbf e=0\). Suppose otherwise. On \(W=1\) let \(r=R/W\)
and use \(x,y\) for the new fibre coordinates. A constant combination
of equations sends \(\mbf e\) to \((0,a)^{\trans}\), \(a\ne0\).
The two ends \(r=\pm1\) have plane equations
\[
                   p(x,y)=0,\qquad q_*(x,y)=\pm a .
\]
Each has length nine at a single point, denoted \(U_+,U_-\) according
to the sign on the right. The points are distinct. At infinity the
two highest binary cubics are coprime, and no nonzero combination
is a pure cube by \eqref{eq:Phi} and \eqref{eq:fullC}.

The fibre minor of the full system, before specializing \(r\),
has order eighteen at either end by the argument for \eqref{eq:jac}.
Since \(r\mp1\) has order nine, this minor vanishes on each entire
fibre scheme. Its specialization in both cases is
\(J_*=p_x(q_*)_y-p_y(q_*)_x\).
Euler's formula in characteristic three shows that both top
gradients annihilate the radial vector. Thus the degree-four part
of \(J_*\) vanishes. Homogenizing to degree three and using the
saturated ideals of the two plane complete intersections gives
\begin{equation}\label{eq:double}
 J_*\in\langle p,q_*-a\rangle\cap\langle p,q_*+a\rangle
                       =\langle p\rangle
\end{equation}
as constant linear spans. We work over \(\vk\) for the next three
cases. If \(p\) is irreducible, \eqref{eq:double} implies that
\(q_*\) has zero differential in its function field, hence is a cube.

\proofpart{Smooth irreducible cubic}
The cube root has poles bounded by the line section at infinity.
On a smooth plane cubic its three sections are spanned by \(1,x,y\).
Hence \(q_*\) differs from the cube of an affine linear function
by a constant multiple of \(p\). This gives a pure cube in the
highest pencil, impossible.

\proofpart{Singular irreducible cubic}
The normalization has genus zero. If one of \(U_\pm\) has two
branches, they are smooth and transverse, since the arithmetic genus
is one. There \(dp=0\) and smoothness of the space curve forces
\(dq_*\ne0\). Thus \(q_*\mp a\) has a simple zero on at least one
branch, contradicting the cube condition. Otherwise each \(U_\pm\)
has a unique point \(V_\pm\) on the normalization, including the
unibranch case. Coprimeness at infinity and intersection degree nine give
\[
             \divi\left(\frac{q_*-a}{q_*+a}\right)
                         =9(V_+-V_-).
\]
On the projective line this ratio is a ninth power. Inverting the
fractional linear change shows that \(q_*\) is a ninth power.
The highest binary cubic of \(p\) has at least one simple root
because it is not a pure cube. The corresponding point at infinity
is smooth with line intersection one, and \(q_*\) has a pole of
order three there, a contradiction.

\proofpart{Reducible cubic}
Every component passes through both \(U_\pm\), by positive
intersection with each of \(q_*\mp a\) and the absence of common
points at infinity. Two distinct lines cannot do this, and a triple
line is excluded by its highest cubic. Only a line and an irreducible
conic remain. They meet transversely at both points by Bézout's
theorem. The two contact orders with \(q_*\mp a\) are three and
six, making \(dq_*\) vanish on independent tangent directions.
Here \(dp=0\) as well, contradicting smoothness of the space curve.

This proves \(\mbf e=0\). The reflection \(R\mapsto-R\) in
\eqref{eq:reflection} is a \(K\)-involution. For \(t_0=s_*v\)
its formulas in the original coordinates are
\begin{equation}\label{eq:CIinv}
             \iota^*v=1/(s_*^2v),\qquad
             \iota^*f=t_0(f+c)-c .
\end{equation}
Thus \((1-t_0)f+(1-t_0^{-1})\iota^*f=(t_0-1)^2c/t_0\),
so \(x_i+\iota^*x_i\) is a base Laurent polynomial. This is
the conclusion needed from the complete intersection. We finish
the common argument after the quadric case.

\section{The quadric case and the involution}\label{sec:quadric}
Assume \(\det H_4=0\). The unique quadric of \eqref{eq:gram}
has a nonzero binary part on \(X=S=0\).
Its rank as a quaternary quadratic form determines the ruling
degrees. The rank of the binary part determines the shape of the
projection. We keep these two distinctions separate.

\subsection{Rulings and projected equations}
On a smooth quadric over \(\vk\), let \(U_1,U_2\) be the two
ruling classes, with degrees \(a\le b\) on \(Y\). We have
\(a+b=9\) and \(p_a(\Gamma)=(a-1)(b-1)\ge10\).
The possibilities are \((3,6)\) and \((4,5)\). In the former
case the curve is smooth, and adjunction gives
\[
        (4U_1+U_2)|_Y=K_Y=2(U_1+U_2)|_Y
\]
as divisor classes. Thus \(\calH\simeq3U_1|_Y\).
The four pullbacks of cubic sections under the degree-three
ruling map would span \(H^0(\calH)\), contrary to birationality.
The ruling degrees are therefore four and five.

For a cone use its resolution by the Hirzebruch surface
\(\mathbf F_2\), with negative section \(E_0\) and ruling \(F_0\).
The hyperplane pullback is \(H=E_0+2F_0\),
\(K_{\mathbf F_2}=-2H\), \(E_0^2=-2\),
\(E_0F_0=1\) and \(F_0^2=0\) \cite[Chapter V]{Hart}.
The strict transform has class \(aE_0+9F_0\), so
\[
          9-2a\ge0,\qquad (a-1)(8-a)\ge10 .
\]
Thus \(a=3\) or \(4\). For \(a=3\) the strict transform is smooth.
Adjunction gives \((E_0+5F_0)|_Y=2H|_Y\), leading to
\(\calH\simeq3F_0|_Y\) and the same contradiction.
Consequently a ruling has degree four on \(Y\) and \(E_0|_Y\)
is a single point \(V_*\) of multiplicity one. These restrictions
include pullback to the normalization.

Change coordinates by a constant fibre matrix and add base linear
forms, as allowed after \eqref{eq:matrix}. A binary part of rank one
gives, by completing the square,
\begin{equation}\label{eq:par}
                     Z^2=\Lambda W+r(X,S),
\end{equation}
where \(\Lambda\) is a nonzero base linear form. Its vanishing
identically would give \(Z/X\) degree at most two over the base,
contrary to primitivity and the independence of the fibre coordinates.
This form is a cone exactly when \(\Lambda\mid r\), in which case
absorb \(r/\Lambda\) into \(W\).
For rank two, eliminate both cross terms with the base and split
the binary form over an extension of degree at most two, giving
\begin{equation}\label{eq:hyp}
                       ZW=r(X,S).
\end{equation}
The form \(r\) is nonzero. Distinct roots give a smooth quadric.
A double root gives \(ZW=\Lambda^2\) after rescaling. The
translation eliminating the cross terms is unique over \(K\),
and the double root is rational over \(K\). These changes use
at most a finite separable extension for the coordinates needed
below. The names parabolic and hyperbolic refer to
\eqref{eq:par} and \eqref{eq:hyp}, respectively, after splitting.

\subsection{Smooth quadrics}
In \eqref{eq:par}, take a base form \(M\) nonzero at \(\Lambda=0\).
On that fibre \(Z/M\) takes the two values \(\pm r_0\) for
\(r_0^2=r/M^2\ne0\). The corresponding two lines intersect on
the projection centre and thus off the curve. The two values have
multiplicities four and five. Trace in a finite flat algebra
specializes to the sum of the residual values with their lengths,
also for a nonreduced fibre. But the short traces give
\(0=\Tr(Z/M)=\pm(4-5)r_0\), a contradiction.

In \eqref{eq:hyp} take \(M\) nonzero at both roots of \(r\).
Write \(z=Z/M,\ w=W/M\). Since \(zw\) is a base function,
\eqref{eq:short} gives
\[
 D\log \Nm(z)=\Tr(Dz/z)=\Tr((Dz)w)/(zw)=0 .
\]
Here \(D\log h\) means \(Dh/h\). Thus \(\Nm(z)\in\vk(v^3)\),
so every order is divisible by three. Yet the divisor \(Z=0\)
on the quadric consists of two rulings over the two roots.
The norm has orders four and five there by divisor pushforward,
again impossible.

\subsection{Contact at an end of a cone}
The conic parametrizations of the two cones are
\[
     [\Lambda:Z:W]=[1:z:z^2]\quad\text{or}\quad [1:z:z^{-1}].
\]
The ruling coordinate \(z\) has degree four on \(Y\).
Writing \(F_0(z),F_\infty(z)\) for its zero and pole divisors,
the pullbacks of \(\Lambda=0\) are respectively
\[
          V_*+2F_\infty(z),\qquad V_*+F_0(z)+F_\infty(z).
\]
These formulas follow from the quadratic parametrization of the
base conic and the single exceptional section.

\begin{lemma}\label{lem:contact}
Use a base parameter \(t\) with an end at \(t=t_0\) finite.
Suppose \(\deg(z:Y\to\PP^1)=4\), that \(z\) is integral there,
and that it generates the degree-nine field with monic minimal polynomial
\(P(Z,t)\) satisfying
\[
                P_Z(z,t)=(t-t_0)^2 J_0 .
\]
If \(J_0\) is a unit or a unit times \(z-z_0\), where \(z_0\)
is the value at the end, then
\(\ord_Y(z-z_0)\in\{1,2,4\}\) there.
\end{lemma}

\begin{proof}
Work over geometric constants and localize at \(t_0\).
Let \(B\) be the order generated by \(z\) over the base discrete
valuation ring and \(R\) its integral closure.
Trace duals satisfy
\[
 B^\vee=P_Z(z,t)^{-1}B,\qquad R^\vee=(t-t_0)^{-2}R .
\]
For the first equality Lagrange interpolation gives
\(\Tr(z^j/P_Z(z,t))=0\) for \(0\le j<8\), and one for \(j=8\).
This gives a unimodular pairing with the power basis.
The second equality is the different formula with index nine
and different exponent eighteen. The reversed inclusion of duals
gives \(J_0R\subset B\). By the equality of colengths for dual
lattices,
\[
 \operatorname{length}(B/J_0R)=\operatorname{length}(R/B),
 \qquad \ord_Y J_0=2\operatorname{length}(R/B).
\]
There is one point with residual degree one. If \(J_0\) is a unit
then \(B=R\), whose maximal ideal is generated by \(t-t_0,z-z_0\).
The first generator has order nine, so the second has order one.
Otherwise the contact order is even and at most four since \(\deg z=4\).
\end{proof}

If the entries of \(\Pi f\) are regular at the end and their span is
a common base unit times \(z,z^2\), one can subtract regular base
terms to obtain the same unit times \(z-z_0\) or \((z-z_0)^2\).
For \(z,z^{-1}\) with \(z_0\ne0\) use \(z-z_0\) or
\((z-z_0)^2/z\). For contact two choose the first expression,
and for contact one or four choose the second. The order is then
two or eight, contradicting \eqref{eq:j} under the regularity
conclusion of Section~\ref{sec:edge}.

We record also the consequence of \eqref{eq:proportion} that will
be used on both cones, once that proportionality has been proved
for each. Define
\begin{equation}\label{eq:theta}
 \lambda_*=\alpha+\beta v,\quad
 c_*=\frac{c_P\alpha+c_Q\beta v}{\alpha+\beta v},\qquad
 \theta=\delta+c_*D .
\end{equation}
Insert \(\alpha M_0 f,\beta M_0 f\) for the two coefficient columns
in the last line of \eqref{eq:X}, absorbing all terms from the base
in the error. We get
\begin{equation}\label{eq:ThetaR}
 \begin{split}
 \theta f&=R_* f+\mbf e,\qquad \mbf e\in K'(v)^2,\\
 R_*&=-M_0^{-1}M_0'-
     \frac{\alpha'+v\beta'+c_Qv\beta}{\alpha+\beta v}\,I .
 \end{split}
\end{equation}
In particular the difference of the diagonal entries and both
off-diagonal entries are constant in \(v\). The base vector
\(\mbf e\) is unrestricted.

\Needspace{9\baselineskip}
\subsection{The parabolic cone}
The fibre \(V_*+2F_\infty(z)\) cannot be étale, so it is an end.
After exchanging the ends if necessary it is \(9P\).
This exchange preserves \eqref{eq:X} with new \(v'=1/v\),
\(x'=-x,\ a_{\rm new}=-v b_0,\ v'b_{\rm new}=-a\), where the
subscript indicates the new coefficients.
Indeed \(D\) changes sign and the two \(\theta_b\) interchange.
Thus \(V_*=P,\ F_\infty(z)=4P\) and
\(f=(z,z^2)^{\trans}\) completes \(1\) to a basis of
\(\mathcal L(8P)\).

The short traces give \(\Tr z^j=0\) for \(0\le j\le6\).
Write \(\Tr z^7=a s^2,\ \Tr z^8=b s^2\).
The function \(z\) is integral at all finite \(s\). Newton's
identities and the power sums give
\begin{equation}\label{eq:parpoly}
 \begin{aligned}
 C_f&=\begin{pmatrix}0&0\\a&b\end{pmatrix},\\
 P(Z,s)&=Z^9+A_6(s)Z^6+A_3(s)Z^3-a s^2Z^2+b s^2 Z+A_0(s),\\
 P_Z(z,s)&=s^2(az+b).
 \end{aligned}
\end{equation}
The polynomial is separable. If \(a=0\), then \(b\ne0\)
and over the entire finite \(s\)-line the duals of the order
\(B=\vk[s,z]\) and its normalization \(R\) are \(s^{-2}B\)
and \(s^{-2}R\), respectively. The reversed inclusion gives \(B=R\).
In this case \(\mathcal L(18P)\) is spanned by monomials
\(s^i z^j\) with \(i\ge0,\ 0\le j\le8,\ 9i+4j\le18\),
since the pole orders in this range of \(j\) are all distinct.
There are \(5+3+1=9\) such monomials, contradicting dimension ten.
Thus \(a\ne0\). Replace \(z\) by \(z+b/a\) to make the eighth
trace zero, leaving the seventh unchanged. Lemma~\ref{lem:contact}
applies at \(Q\), since \(az\) is a unit or a unit times \(z-z(Q)\).

Write \(\Pi=[\mbf p,\mbf q]\). The second identity of
\eqref{eq:matrix} and symmetry now give
\[
 G_f=\begin{pmatrix}g&0\\0&0\end{pmatrix},\qquad
  g\mbf p=a\mbf q^{[3]},\qquad 0\ne g\in K'[v],\qquad\deg g\le2 .
\]
The ratio of two nonzero coordinates of \(\mbf q\) must be
constant. Otherwise its cube has degree three as a rational map
and the ratio for \(\mbf p\) has degree at most one. With a zero
coordinate the direction is already constant. Thus
\(\mbf q=\lambda_*\mbf q_0,\ \mbf p=\mu\mbf q_0^{[3]}\).
The identity \(g\mu=a\lambda_*^3\), with \(\deg\lambda_*,\deg\mu\le1\),
forces \(\mu\) proportional to \(\lambda_*\) by degrees and roots.
This proves \eqref{eq:proportion}.

Compare the two rows of \eqref{eq:ThetaR} with
\(\theta(z^2)=2z\theta z\). Since \(z\) has degree nine over the
base, the resulting identity of degree at most three gives
\[
 (R_*)_{12}=0,\qquad (R_*)_{22}=2(R_*)_{11},\qquad
 \theta z=(R_*)_{11}z+e_1,\quad (R_*)_{11}\in K'.
\]
Differentiate \(\Tr z^7=a s^2\) by \(\theta\). The sixth trace is
zero, so \(a'/a-2c_*=7(R_*)_{11}\). Thus \(c_*\) is constant in
\(v\) and \(\alpha\beta=0\) by \(c_P\ne c_Q\).
If \(\beta=0\), apply the contact argument at \(Q\) to \(z,z^2\).
If \(\alpha=0\), the terms \(vz,vz^2\) are regular at
\(P\) with orders five and one. The first violates \eqref{eq:j}.
Hence no independent pair occurs on the parabolic cone.

\subsection{The hyperbolic cone}
The fibre \(V_*+F_0(z)+F_\infty(z)\) cannot be a single end,
since the nonempty zero and pole divisors of \(z\) are disjoint.
It lies at \(v=\nu\in K^\times\). Indeed the vertex is rational
as the radical of the rank-three quadric and lies off the centre.
This étale fibre consists of four simple zeros, four simple poles
and the point \(V_*\) where \(z\) is a unit. Take
\(\Lambda=X-\nu S\) and use the notation
\begin{equation}\label{eq:hypercoords}
 l=1-\nu/v,\qquad U_0=1/l=\frac v{v-\nu},\qquad H=U_0(U_0-1),
 \qquad f=\begin{pmatrix}lz\\l/z\end{pmatrix}.
\end{equation}
These are changes allowed after \eqref{eq:matrix}. Since
\(f_1f_2=l^2\), the short traces give \(C_f=\operatorname{diag}(c,d)\).
Both entries are nonzero. At \(v=\nu\), \(f_1\) has four nonzero
values at the poles of \(z\), and \(f_2\) has four at the zeros.
For either set of values the first three power sums vanish.
Newton's identities make the fourth power sum \(-4\) times the
product, nonzero even if some values coincide.

Let \(W_D=Dz/z\). Using that the degree nine is zero in the field,
\[
       (G_f)_{12}=-v^2 l^2\Tr(W_D^2),\qquad
       (G_f)_{12}(\nu)=-8\nu^2\ne0 .
\]
For the specialization, \(v-\nu\) is a uniformizer on each branch.
At the eight simple zeros and poles \(W_D=\pm\nu/(v-\nu)+O(1)\).
It is regular at \(V_*\). Thus the specialization of
\(-v^2 l^2\Tr(W_D^2)\) has eight contributions of \(-\nu^2\).

\proofpart{Proportionality}
We have \(\det G_f=(\det\Pi)^2 cd\ne0\).
The middle columns of \(T_P,T_Q\) vanish since \(f_1f_2\) is a
base function. Symmetry removes all their mixed indices.
The two tensors cannot both vanish. Otherwise the images of
\(Df_1,Df_2\) in \(\mathcal M^\perp/\mathcal M\) are orthogonal
to \(f_1^2,f_2^2\), whose Gram matrix is \(v^{-2}\operatorname{diag}(c,d)\).
That orthogonal complement has dimension one, contradicting
\(\det G_f\ne0\).

By \(AT_P+BT_Q=0\), at least one column of \(\Pi\) has a nontrivial
constant relation between its constant and linear coefficients.
Interchanging \(z\) and \(z^{-1}\) if necessary, write
\(\Pi=[\mbf p,\mbf q]\) with \(\mbf p=\lambda_*\mbf p_0\)
for a constant column \(\mbf p_0\). Taking determinants in
\eqref{eq:matrix} gives
\begin{equation}\label{eq:fourfactors}
 c\det(\mbf p,\mbf p^{[3]})
    =(G_f)_{12}\det(\mbf p,\mbf q)
    =-d\det(\mbf q,\mbf q^{[3]})\ne0 .
\end{equation}
The left side is a nonzero constant times \(\lambda_*^4\).
The determinant on the right is
\(q_1q_2(q_2-q_1)(q_2+q_1)\), with all four factors of degree
at most one, where \(\mbf q=(q_1,q_2)^{\trans}\).
If \(\lambda_*\) is linear all four factors are proportional to it.
If it is constant, they are constant. This proves \eqref{eq:proportion}
also on this cone.

\proofpart{The degree-nine equation}
Both \(z,z^{-1}\) are integral over the finite \(U_0\)-line and
their norms are nonzero constants. The equation of \(z\) is
\begin{equation}\label{eq:poly}
 P(Z,U_0)=Z^9+a(U_0)Z^6+b H^2 Z^5+c_1 H^2 Z^4+d_1(U_0)Z^3+e,
 \qquad b c_1 e\ne0 .
\end{equation}
Indeed the first two power sums for both \(z\) and \(z^{-1}\)
remove the powers \(8,7,2,1\). The fourth power sums are
\[
 \Tr z^4=(c/\nu^2)H^2,\qquad
 \Tr z^{-4}=(d/\nu^2)H^2 .
\]
The Newton identities for the polynomial and its reciprocal give
\(b=-c/(4\nu^2)\), \(c_1=-ed/(4\nu^2)\), \(e=-\Nm(z)\).
At \(U_0=\infty\) each conjugate of \(z\) and \(z^{-1}\) has
pole order at most one, so the third elementary symmetric functions
give \(\deg a,\deg d_1\le3\).

At either end \(U_0=0,1\) the characteristic polynomial of
multiplication by \(z\) specializes to \((Z-z_0)^9\).
One computes this in an integral basis of the normalization,
since \(z-z_0\) acts nilpotently on the entire length-nine fibre.
The power basis need not remain a basis there. Consequently
\begin{equation}\label{eq:apol}
 H\mid a,\qquad H\mid d_1,\qquad
 P_Z(z,U_0)=H^2 z^3(c_1-bz) .
\end{equation}
Since \(z\) is a unit at both ends, Lemma~\ref{lem:contact} applies
at both. If \(\beta=0\), \(\lambda_* l\) is a unit at \(Q\).
If \(\alpha=0\), it is a unit at \(P\). Both cases contradict the
contact argument with \(z,z^{-1}\). Thus \(\alpha\beta\ne0\)
and \(c_*\) in \eqref{eq:theta} is nonconstant in \(v\).

\proofpart{The derivation and the involution}
Insert \eqref{eq:ThetaR} into \(\theta(f_1 f_2)=\theta(l^2)\).
The functions \(1,z,z^{-1},z^2,z^{-2}\) are independent over
\(K'(v)\) by degree nine. Comparing terms gives
\[
 (R_*)_{12}=(R_*)_{21}=e_1=e_2=0,\qquad
 \frac{\theta z}{z}=\frac{(R_*)_{11}-(R_*)_{22}}2=:\rho_0\in K'.
\]
Set \(m_0=c/\nu^2\) and \(H_U=2U_0-1\).
Differentiate \(\Tr z^4=m_0 H^2\) by \(\theta\) to obtain
\[
 \theta U_0=\zeta\,H/H_U,\qquad
 \zeta=(4\rho_0-m_0'/m_0)/2\in K' .
\]
Direct differentiation of \eqref{eq:hypercoords} gives
\(DU_0=-H,\ \delta U_0=(\nu'/\nu)H\), and hence
\[
                 \nu'/\nu-c_*=\zeta/H_U .
\]
Here \(\zeta\ne0\), since \(c_*\) is nonconstant. The right side
has a pole at \(v=-\nu\). The only possible pole on the left is
a zero of \(\alpha+\beta v\), so
\[
         \alpha=\beta\nu,\qquad
         \lambda_*l=\beta(v-\nu^2/v).
\]

Apply \(\theta\) to \(P(z,U_0)=0\). By \(\theta z=\rho_0 z\)
the resulting relation has degree at most six in \(z\) and each
coefficient is zero. In particular the coefficients at degrees
six and three give \(\theta a=\theta d_1=0\).
By \eqref{eq:apol}, either of these two functions is
\(H(jU_0+n_0)\) with \(j,n_0\in K'\). Its derivative divided by
\(H\) is
\[
       j'U_0+n_0'+\zeta(jU_0+n_0)+j\zeta\,H/H_U=0 .
\]
Since \(H\ne0\) at \(H_U=0\), the pole there gives \(j=0\).
All coefficients of \eqref{eq:poly} thus belong to \(K'[H]\).
It follows from the minimal polynomial of the original field generator
that
\begin{equation}\label{eq:hypinv}
          \iota^*U_0=1-U_0,\qquad \iota^*z=z,\qquad
          \iota^*v=\nu^2/v
\end{equation}
defines a function field involution. It extends to the smooth
projective normalization. To check its definition over \(K\), take
the two \(K\)-coordinates obtained by the unique translation in
\eqref{eq:hyp} and divide both by \(\Lambda\). Over the splitting
field they are constant linear combinations of \(z,z^{-1}\), so
both are fixed. Together with \(v\) they generate \(K(Y)\) by
birationality. As \(\nu\in K^\times\), the involution descends,
also for a nonsplit highest binary form.
Finally \eqref{eq:pencil} becomes
\[
       \mbf x=\beta(v-\nu^2/v) M_0 (z,z^{-1})^{\trans}+\mbf r(v).
\]
Thus \(x_i+\iota^*x_i\) is again a base Laurent polynomial.

\subsection{Conclusion for the two coefficients}
\begin{proof}[Proof of Lemma~\ref{lem:two}]
The two remaining cases give \eqref{eq:CIinv} and \eqref{eq:hypinv}.
Both exchange the ends and satisfy \(D\iota^*=-\iota^*D\)
by uniqueness of the extension of \(D\). Each Laurent polynomial
\(b_i^*=x_i+\iota^*x_i\) therefore satisfies
\(D^2b_i^*=b_i^*-(b_i^*)^3\). A highest positive or lowest negative
exponent after cubing could not occur on the left. The polynomials
are constants in \(\FF_3\), proving \eqref{eq:invol}.

If three independent classes existed, apply the argument to the
first and second, then to the first and third. In a fixed basis
each pair has the common scalar factor of \eqref{eq:proportion}.
The first row is nonzero, so the two scalar factors are proportional
over \(K'\). Changes of fibre basis only multiply the coefficient matrix
\(\Pi\) on the right by a constant matrix. Hence the four independent fixed forms,
including \(\ellr\), belong to the space
\[
        \ellr\langle1,v,v^{-1},\lambda_*(v)f_1,
                          \lambda_*(v)f_2\rangle_{\vk}.
\]
This space has dimension at most five and contains the independent
exact forms \(dv\) and \(d(1/v)\) in relative notation.
The span of the four fixed forms meets the Cartier kernel trivially,
which would require dimension at least six. This proves the bound.
\end{proof}

\section{The first kernel and rational three-torsion}\label{sec:equality}
We prove \eqref{eq:lineD}--\eqref{eq:stableD} under the hypotheses
of Theorem~\ref{thm:D}. Proposition~\ref{prop:rank} gives the
initial bound \(h_1\le2\). We shall rule out two possibilities
by a single argument on a curve of genus three.

\subsection{Two sources of independent differentials}\label{sec:pair}
Consider the following alternatives.
\begin{enumerate}[label=\textup{(\alph*)}]
 \item \(h_1=2\). Take a basis \(\eta_1,\eta_2\) of \(E_1\) in
 normal form, with solutions \(\widetilde z_i\) of \eqref{eq:z}
 on \(U\).
 \item \(h_1=1\) and \(d_K\ge2\). Take a nonzero normal form
 \(\eta_1\) in \(E_1\) and a solution \(\widetilde z_1\) on \(U\).
 Choose \(T_0\in J[3](K)\setminus\FF_3D_1\), a \(K\)-divisor \(B\)
 representing it and \(H\in K(Y)^\times\) with \(\divi H=3B\).
 Put \(\eta_2=0\) and \(\widetilde z_2=d\log H\) on \(Y\).
\end{enumerate}
The point \(P\) ensures the divisor representative in (b).
The logarithm in (b) is an auxiliary form on the generic curve.
We place no condition on its residues at the vertical divisors
of \(U\).

In either case write
\[
 \eta_i=b_i\ell+L_i\,du,\qquad
 L_i=a_{i,-}/v+a_{i,+}v,\qquad
 \widetilde z_i=x_i\ell+y_i\,du,\qquad
 \omega_i=\widetilde z_i-\eta_i .
\]
Thus \(d\widetilde z_i=0\) and
\((1-\cC)\widetilde z_i=\eta_i\). In (b) all the coefficients of
\(\eta_2\) are zero. The equations here concern absolute forms
over \(k\).

\begin{lemma}\label{lem:pair}
In both alternatives the \(\omega_i\) are absolutely regular on \(Y\).
There is a common involution as in Lemma~\ref{lem:two} such that,
with \(s=v+\kappa/v\),
\begin{equation}\label{eq:pair}
 \begin{gathered}
   \iota^*v=\kappa/v,\qquad c_i:=x_i+\iota^*x_i\in\FF_3,\qquad
   \eta_i=a_i s\,du,\\
   a_i=a_{i,+},\qquad a_i,\kappa a_i\in k[u],\qquad a_1\ne0 .
 \end{gathered}
\end{equation}
The classes of \(x_1,x_2\) in \(\overline{\sX}\) are independent
over \(\FF_3\). In (a) the two \(a_i\) are independent over
\(\FF_3\). In (b) we have \(a_2=0\).
\end{lemma}

\begin{proof}
For a genuine input, the proof of Lemma~\ref{lem:coeff} constructs
\(F_i=f_{i,P}/v+f_{i,Q}v\) using \eqref{eq:primitive}.
The polar ratios in \eqref{eq:lead} are cubes and all polar
exponents are multiples of three. Thus \(\eta_i-dF_i\) is
absolutely regular, as is \(\widetilde z_i-dF_i\) by the two
residue equations. Their difference \(\omega_i\) is absolutely
regular. This does not require \(d\omega_i=0\).
In (b) the same regularity for \(\omega_2=d\log H\) follows
by removing local cubes.

In (a) the proof of Proposition~\ref{prop:rank} gives
\eqref{eq:symmetric} and the common involution. The roots in
\eqref{eq:first} are now in \(\FF_3\), so the independence
there gives independence of the classes of the \(x_i\).
The normal forms and \(\eta_i=a_{i,+}s\,du\) give the asserted
independence of the \(a_i\).

\proofpart{Separation over \(K\) in case \textup{(b)}}
Write \(b=b_1\), and take \(\beta\in\ks\) with
\(\beta^3-\beta=b^3\). By Lemma~\ref{lem:coeff},
\(x_1-\beta\) and \(x_2\) belong to \(\sX\).
Indeed \(\beta-\beta^{1/3}=b\) corrects the relative Cartier
equation. For \(\omega_1\), the closedness expression following
\eqref{eq:splitxy} is
\(\delta(x_1-b)-D(y_1-L_1)=D L_1-b'\), a base function.
Adding \(b-\beta\) to its first coefficient changes only this
base error. For \(d\log H\) the error is zero.

The logarithm of \(D_1\) is \(\ellr\). Thus \(x_2\notin\FF_3\)
by injectivity of the relative logarithm, whereas
\((x_1-\beta)\ellr\) is nonzero modulo \(W_K\) by
Proposition~\ref{prop:first}. To make the field of definition
explicit, suppose
\[
                 x_1-\beta=c x_2+d_0,\qquad c,d_0\in\FF_3 .
\]
Then \(\beta\in K(Y)\) since \(H\) is defined over \(K\).
Geometric integrality gives \(\beta\in K\). In
\[
                    b=(\beta-b)^3-(\beta-b)
\]
the left side has no finite poles and has only positive exponents
prime to three. Thus \(\beta-b\) is a polynomial, and comparison
of leading degrees forces \(b=0\), \(\beta\in\FF_3\).
Now \(\widetilde z_1-c\,d\log H-(\beta+d_0)\ell\) is closed
with zero relative part. Subtracting \(\eta_1\) leaves an
absolutely regular form with zero relative part, hence \(g\,du\)
for some \(g\in K\). Closedness of \((L_1+g)\,du\) forces
\(DL_1=0\), so \(a_{1,-}=a_{1,+}=0\). This contradicts
\(\eta_1\ne0\). The argument uses rational three-torsion over
\(K\) at the step placing \(\beta\) in \(K(Y)\).

\proofpart{The common involution in case \textup{(b)}}
Apply Lemma~\ref{lem:two} to \(x_1-\beta,x_2\), now known
to be independent modulo \(\FF_3\). Extend its \(K\)-involution
by fixing \(\beta\). Then
\(x_1+\iota^*x_1\in2\beta+\FF_3\) belongs to \(K(Y)\).
The same polynomial argument gives \(b=0\) and
\(\beta\in\FF_3\). Thus both \(c_i\) lie in \(\FF_3\) and the
classes of \(x_i\) remain independent.

Since \(\iota^*\ell=d\log\kappa-\ell\), the regular absolute
form \(\omega_1-\iota^*\omega_1-c_1\ell\) has zero relative
part. Consequently
\[
 \widetilde z_1-\iota^*\widetilde z_1
       =c_1\ell+(g_1+L_1-\iota^*L_1)\,du,\qquad g_1\in K .
\]
Closedness gives
\[
  0=D(L_1-\iota^*L_1)
    =-(a_{1,-}-\kappa a_{1,+})(v^{-1}+v/\kappa).
\]
This proves \eqref{eq:pair} in (b), including \(a_1\ne0\).
\end{proof}

\subsection{The common quotient and its derivation}

\begin{prop}\label{prop:quot}
Under either alternative of Section~\ref{sec:pair}, the
involution in \eqref{eq:pair} descends to \(\FF_3(u)\) and has
ten geometric fixed points.
Let \(p_0:Y\to Y_0=Y/\iota\), \(s=v+\kappa/v\). Then
\[
                 g(Y_0)=3,\qquad [K(Y_0):K(s)]=9 .
\]
The map \(s\) has one rational pole \(P_0\) of order nine and
different exponent eighteen. There is a single finite branch
value \(\alpha\in K\), with \(\alpha^2=\kappa\), whose fibre is
\(2D+O\), where \(D\) is a sum of
four distinct geometric points and \(O\) is a fifth point.
One has \(\divi(d_{Y_0/K}s)=D\). Geometrically the Cartier
stable image has dimension two and the kernel is spanned by
\(d_{Y_0/K}s\).
\end{prop}

\begin{proof}
By Lemma~\ref{lem:pair}, all nonzero normal forms in \(E_1\)
give the same \(\kappa=a_-/a_+\). Since \(E_1\) is stable
under \(\tau\) and the normal form is unique, we get
\(\kappa\in\FF_3(u)\). Two lifts of the same base involution differ by
a deck transformation of the degree-nine projection. Its geometric
deck group is trivial because the centralizer of the doubly transitive
action on nine points is trivial. Thus the lift is unique and descends
by the constant-field action.

In the complete intersection case the plane \(R=0\) in
\eqref{eq:reflection} gives nine fixed points, and the coordinate
point \(W=\mbf Y=0\) also belongs to the two even equations.
These are exactly the fixed points. In the hyperbolic cone case
the four simple zeros and four simple poles of \(z\) at \(v=\nu\)
cannot be fixed. At a fixed point the fixed parameter \(z\) or
\(1/z\) would have tangent action \(+1\), whereas the action on
the étale base parameter is \(-1\). Thus only \(V_*\) is fixed
there. At \(v=-\nu\) we have \(U_0=1/2,\ H\ne0\).
The derivative of \eqref{eq:poly} is \(H^2Z^3(c_1-bZ)\)
and the constant term is nonzero. At most one repeated root can
occur and that root has multiplicity two, because the derivative
has a simple zero there. The characteristic polynomial records
actual multiplicities on the étale fibre. Since \(z\) is fixed,
at least seven points there are fixed. The total count is between
eight and ten. Riemann--Hurwitz for this tame double cover gives
\[
               18=4g(Y_0)-4+\#\operatorname{Fix}(\iota).
\]
Only ten is possible. In each case one fixed base value has nine
fixed points and the other has one.

Since \(v\) is not invariant and the quotient has degree two,
\(K(Y)=K(Y_0)(v)\). Thus \(Y\) is the normalization of the
pullback along \(v\mapsto s\), and \([K(Y_0):K(s)]=9\).
The rational map \(v\mapsto s\) is tamely ramified at the two fixed
base values \(v^2=\kappa\), whose images \(s=2v\) satisfy
\(s^2=\kappa\). Comparing ramification in the commutative square with
\(Y\to Y_0\) shows that the fibre with nine fixed points gives an
unramified fibre of \(s\) on \(Y_0\). The other yields the four
double points and one simple point stated above. Its branch value
\(\alpha\) is separable and unique, hence belongs to \(K\). The fibre
upstairs is étale over the corresponding fixed base point. Thus \(D\)
splits over a finite separable extension and its unique complementary
simple point \(O\) is \(K\)-rational. At the pole both quadratic maps
are unramified, so the different exponent remains eighteen. This
proves the divisor formula.

Let \(\operatorname{Av}=(1+\iota^*)/2\).
The relative images of the two \(\widetilde z_i\) are regular
and Cartier-fixed by Lemma~\ref{lem:pair} and \eqref{eq:X}.
We have
\begin{equation}\label{eq:average}
       (\operatorname{Av}\widetilde z_i)_{\Rrel}
                  =(x_i-c_i/2)\ellr .
\end{equation}
Since the two \(x_i\) are independent modulo \(\FF_3\), so
are their classes after subtracting these constants. The two
averages are therefore linearly independent over \(\FF_3\).
If proportional over geometric constants, they would have
ratio in \(\FF_3\) by Cartier fixedness. They descend to
regular differentials on \(Y_0\), as is seen at a tame fixed
point in a parameter \(w\mapsto w^2\). Their geometric span
meets the Cartier kernel trivially. The nonzero exact form
\(d_{Y_0/K}s\) belongs to this kernel. Genus three proves
the last claims.
\end{proof}

\Needspace{10\baselineskip}
\begin{prop}\label{prop:ks}
Under either alternative of Section~\ref{sec:pair}, every
regular relative differential on \(Y_0\) lifts to an absolute
regular differential, and
\begin{equation}\label{eq:abs}
             \dim_K H^0(Y_0,\Omega^1_{Y_0/k})=4.
\end{equation}
There is a unique regular derivation \(\Theta\) on \(Y_0\) lifting
\(\partial_u\). It satisfies
\[
               \Theta^3=0,\qquad \Theta\big((s-\alpha)/A_Q\big)=0 .
\]
There are absolute regular forms \(\Omega_i\) on \(Y_0\) with
\(p_0^*\Omega_i=\operatorname{Av}\omega_i\). The forms
\(z_i:=\Omega_i+a_i s\,du\) are closed and satisfy
\begin{equation}\label{eq:liftpair}
 p_0^* z_i=\operatorname{Av}\widetilde z_i,\qquad
 (1-\cC)z_i=a_i s\,du .
\end{equation}
For some \(f_i\in K\) with
\(d(A_Q f_i)=A_Qa_i\,du\), each \(\xi_i=z_i-d(f_i s)\)
is closed and absolutely regular. In \textup{(b)} one can take
\(f_2=0\).
\end{prop}

\begin{proof}
The invariant absolute forms \(\operatorname{Av}\omega_i\) are
regular by Lemma~\ref{lem:pair}. They descend over the étale
locus. At a fixed point, after a finite separable extension,
take an anti-invariant parameter \(w\). Such an extension
suffices because the point lies on an étale fibre over a
separable base value. The \(du\) coefficient is even and the
\(dw\) coefficient odd. Since \(d(w^2)=2w\,dw\), the descended
forms \(\Omega_i\) are regular there as well. Invariance of
\(\eta_i\), injectivity of separable pullback and naturality of
Cartier on closed forms give \eqref{eq:liftpair} and closedness.

Comparison of leading coefficients under the exchange of the
ends gives \(\kappa A_P/A_Q\in K^{\times9}\). For a genuine
input take \(f_i=f_{i,Q}\) in \eqref{eq:primitive}. Since
\(d(\kappa A_P/A_Q)=0\), we also have
\(d(A_P\kappa f_i)=A_P\kappa a_i\,du\). Thus \(f_i s\)
works simultaneously at both ends in the regularity argument
of Lemma~\ref{lem:coeff}. Averaging preserves \(d(f_i s)\).
This proves the assertion for \(\xi_i\), including the second
form in (b), where \(\xi_2=\Omega_2\).

The forms \(\Omega_i\) lift the two relative averages of
\eqref{eq:average} on the quotient. The form \(ds-c_Qs\,du\)
lifts \(d_{Y_0/K}s\) regularly, since the polar coefficients of
\(s/A_Q\) at \(P_0\) are cubes by \eqref{eq:lead} and the
unramified identification with the end \(Q\).
Together with the kernel \(K\,du\) this proves \eqref{eq:abs}.

For completeness, the absolute cotangent sequence has extension
class in \(H^1(Y_0,T_{Y_0/K})\) after choosing \(du\).
By \eqref{eq:abs} its connecting map on global relative forms
vanishes. By Serre duality the class annihilates every product
of two canonical forms. On a nonhyperelliptic genus-three curve
these products span the bicanonical space, since a canonical plane
quartic has no quadratic relation. In the hyperelliptic case the
extension class is invariant under the canonical involution.
Over geometric constants the invariant bicanonical forms in
\(y^2=h(x)\) are spanned by \(x^j(dx/y)^2\), \(0\le j\le4\),
again products. The anti-invariant part pairs to zero, since two
is invertible. Thus the extension class is zero in both cases.

Splitting yields a regular lift \(\Theta\), unique since a curve
of genus greater than one has no regular relative vector field.
Its cube is a regular relative vector field, hence zero.
Evaluating \(ds-c_Qs\,du\) on \(\Theta\) gives a constant
\(\Theta s-c_Qs\in K\). Evaluate it at a finite ramification point
over a separable extension. There \(s-\alpha\) vanishes to order two,
so \(\Theta(s-\alpha)\) vanishes there as well. The constant is
\(\alpha'-c_Q\alpha\). Since \(c_Q=A_Q'/A_Q\), the asserted equation
follows.
\end{proof}

In particular the quotient curve with the normalized function
\((s-\alpha)/A_Q\) descends to \(K^3\). On an inverse image of either
standard affine chart of this function, decompose a regular function
\(b=b_0+u b_1+u^2b_2\) by
\(b_2=\Theta^2 b/2,\ b_1=\Theta b-2ub_2\) and subtraction.
All \(b_i\) lie in the kernel of \(\Theta\), and the unique
decomposition commutes with localization at the normalized function.
This gives descent of the two charts and their gluing. It makes no
assertion that the ideal of the pole is preserved.

\Needspace{12\baselineskip}
\subsection{The vertical condition for actual inputs}\label{sec:residuepair}
For each genuine input in either alternative of Section~\ref{sec:pair},
put \(z_i^0=p_0^*z_i\). By \eqref{eq:pair} and \eqref{eq:liftpair},
\[
  \widetilde z_i-z_i^0
    =(\widetilde z_i-\iota^*\widetilde z_i)/2
    \in \FF_3\ell+K\,du .
\]
Indeed, after removing \(c_i\ell/2\), the difference is absolutely
regular on \(Y\) and has zero relative part. The difference is
Cartier-fixed. A fixed rational differential on the \(u\)-line has
at most simple poles and its residues are in \(\FF_3\).
Subtracting the corresponding logarithms leaves a regular
differential on \(\PP^1_k\), hence zero. Thus
\(\widetilde z_i-z_i^0=c_i\ell/2+d\log q_i(u)\) for some
\(q_i\in K^\times\).

Every component \(\Gamma\) of a finite fibre \(U_c\) has
\(\ord_\Gamma(u-c)=1\) by étaleness. Both \(\widetilde z_i\)
and \(\ell\) are regular on \(U\). It follows that
\begin{equation}\label{eq:vertpair}
 \begin{gathered}
   \operatorname{res}_\Gamma z_i^0
      =-\ord_c(q_i)\bmod3=:\epsilon_i(c)
            \qquad(\Gamma\in\operatorname{Irr}(U_c)),\\
   z_i^0-\sum_{c\in k}\epsilon_i(c)\,d\log(u-c)
                  =\widetilde z_i-c_i\ell/2 .
 \end{gathered}
\end{equation}
Only finitely many terms occur. This one correction treats all
prime components, including those in reducible fibres. It does
not require an extension of \(\iota\) over bad fibres.
In (b) the auxiliary \(d\log H\) may have residues
\(\ord_\Gamma H\bmod3\) varying among components. It supplies
no second input to the following criterion.

\Needspace{16\baselineskip}
\begin{cor}\label{cor:genus3}
Under the assumptions of Theorem~\ref{thm:D}, \(h_1=2\) holds
if and only if there is a \(K\)-involution \(\iota\) of \(Y\)
interchanging \(P,Q\), with \(\iota^*v=\kappa/v\) for
\(\kappa\in K^\times\), and a quotient \(p_0:Y\to Y_0=Y/\iota\)
of genus three for which the following test holds.
Put \(s=v+\kappa/v\). There are two \(\FF_3\)-independent
polynomials \(a_i\in k[u]\), with \(\kappa a_i\in k[u]\), satisfying
the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item There exist \(f_i\in K\) such that
 \(d(A_Q f_i)=A_Q a_i\,du\).
 \item There exist closed absolute regular forms \(\xi_i\) on
 \(Y_0\) with
 \begin{equation}\label{eq:genus3}
             \xi_i-\cC\xi_i=a_i s\,du-d(f_i s).
 \end{equation}
 \item For every \(i\) and \(c\in k\), the logarithmic residues of
 \(z_i^0=p_0^*(\xi_i+d(f_i s))\) on all prime components of \(U_c\)
 have one common value, which may depend on \(i\) and \(c\).
\end{enumerate}
\end{cor}

\begin{proof}
If \(h_1=2\), we are in case (a). Lemma~\ref{lem:pair} gives
the two independent polynomials, and Propositions~\ref{prop:quot}
and~\ref{prop:ks} give the quotient and conditions (i) and (ii).
Equation~\eqref{eq:vertpair} gives (iii).

Conversely, \eqref{eq:genus3} gives
\((1-\cC)z_i^0=a_i s\,du\), regular on \(U\) by the two
polynomial conditions. The forms are regular on the horizontal
open part. At a vertical component use \(t=u-c\) and the
separating residue parameter \(v\). Contraction of logarithmic
pole orders implies that the forms have at most logarithmic poles.
Closedness makes the constant coefficient of \(d\log t\) a cube
in the residue field. Cartier takes its cube root, so regularity
of the difference puts the residue in \(\FF_3\).
Write \(r_i(c)\) for the common value on this fibre.
Only finitely many are nonzero. Then
\[
          \widetilde z_i=z_i^0-\sum_{c\in k}r_i(c)\,d\log(u-c)
\]
are regular at all height-one points, hence on \(U\) by normality
and local freeness of the differentials. These corrections preserve
the Cartier differences. The two forms \(a_i s\,du\) are independent
normal forms in \eqref{eq:normal}. Thus \(h_1\ge2\), and
Proposition~\ref{prop:rank} gives equality. By Theorem~\ref{thm:A}
this is also the dimension of \(\cK_1\) over \(\FF_3\).
\end{proof}

The space of absolute regular forms in \eqref{eq:genus3} has
dimension at most four by the cotangent sequence. For the
contradiction in case (a) we will only need (i) and (ii) on
the quotient constructed above. For (b) we use the auxiliary
logarithm in place of the second input.

\subsection{Two Cartier-fixed differentials on the quotient}\label{sec:rows}
Continue under either alternative of Section~\ref{sec:pair}. Write
\[
 Z=Y_0,\qquad R=P_0=p_0(P)=p_0(Q),\qquad
 t=\frac{s-\alpha}{A_Q},\qquad T=t^{-1}.
\]
Here \(T\) is a local coordinate on the target at the pole of \(t\).
We use \(\divi\) for divisors on \(Z\) and \(d_{\Rrel}=d_{Z/K}\).
By Propositions~\ref{prop:quot} and~\ref{prop:ks},
\begin{equation}\label{eq:Zdata}
 \begin{gathered}
 g(Z)=3,\quad [K(Z):K(t)]=9,\quad \alpha^2=\kappa,\quad
 \divi(t)=2D+O-9R,\\
 \divi(d_{\Rrel}t)=D,\qquad \Theta u=1,\qquad \Theta t=0 .
 \end{gathered}
\end{equation}
In particular \(d_{\Rrel}t\) is a unit differential at \(R\).
The maps \(p_0\) at \(Q\) and \(v\mapsto t\) at \(v=\infty\)
are unramified of local degree one. They induce isomorphisms of
completed local fields. Thus the completed degree-nine extension
at \(R\) retains the original geometric normal closure, with
dihedral inertia of order \(18\) and lower jumps \(1,7\).

In this section \(\delta\) denotes the \(K\)-derivation of \(K(Z)\)
with \(\delta t=1\). The commutator of \(\delta\) and \(\Theta\)
vanishes on the \(3\)-basis \(u,t\), hence is zero. Call a function
\emph{horizontal} if it is killed by \(\Theta\). Over a finite
separable extension \(L/K\), the derivation extends and the horizontal
scalars are \(L^3\), since \(u\) remains a \(3\)-basis of \(L\).
After such an extension splitting \(D\), the ideals of its points
and of \(O\) are stable under \(\Theta\). Indeed, in \(t=e w^j\)
with \(e\) a unit and \(j=1,2\), the identity \(\Theta t=0\)
forces \(\Theta w\in(w)\). We impose no stability condition on
the ideal of \(R\).

Take the forms \(z_i\) of \eqref{eq:liftpair}. The values
\(\Omega_i(\Theta)\) are global regular functions on \(Z\),
hence belong to \(K\). Since \(s=A_Qt+\alpha\), we obtain
\[
        z_i=X_i\,dt+(A_Q a_i t+g_i)\,du,\qquad g_i\in K .
\]
Set \(\mathcal L_Z(D)=H^0(Z,\cO_Z(D))\). We claim that
\begin{equation}\label{eq:fixedZ}
  X_i\in\mathcal L_Z(D),\qquad -\delta^2 X_i=X_i^3,\qquad
  \Theta X_i=A_Q a_i .
\end{equation}
The last equation is closedness. The relative image of \(z_i\)
is the regular relative image of \(\Omega_i\). It is
Cartier-fixed by \eqref{eq:liftpair}.
Indeed a closed absolute form has a decomposition
\(dH+A^3 u^2\,du+B^3 t^2\,dt\) in the two-element \(3\)-basis.
Its Cartier image projects to \(B\,d_{\Rrel}t\), the relative
Cartier image after geometric base change. In that field write
\(X_i=c_0^3+c_1^3t+c_2^3t^2\). Fixedness means \(c_2=X_i\),
which is exactly the middle equation.

In (a) the two derivatives in \eqref{eq:fixedZ} are independent
over \(\FF_3\), which also gives independence of the two fixed
differentials. In (b) we have instead
\[
                 \Theta X_1=A_Q a_1\ne0,\qquad \Theta X_2=0 .
\]
Here independence comes from separation over \(K\) in
Lemma~\ref{lem:pair} and averaging in \eqref{eq:average}.
In both cases the two relative differentials are defined over
\(K\) and geometrically independent, each \(\Theta X_i\) lies
in \(K\), and \(\Theta X_1\ne0\). These are the only independence
and derivative conditions we use below. The geometric span of
the two fixed forms meets the Cartier kernel trivially, whereas
\(d_{\Rrel}t\) belongs to that kernel. Since \(D\) is canonical,
\(1,X_1,X_2\) form a basis of \(\mathcal L_Z(D)\).

In any horizontal basis \(1,x,y\) of this space over \(L\), write
\begin{equation}\label{eq:horizontal}
 \binom{X_1}{X_2}=B_*\binom{x}{y}+\binom{d_1}{d_2}.
\end{equation}
Then \(B_*\in\GL_2(L^3)\) and \(d_i'=A_Q a_i\), by applying
\(\Theta\). In the calculations below we allow a scaling
\(t\mapsto\gamma t\), \(\gamma\in L^{\times 3}\).
This replaces \(X_i,\delta\) by \(X_i/\gamma,\delta/\gamma\).
It preserves the relative differentials, the first two assertions
of \eqref{eq:fixedZ} and the nonvanishing of \(\Theta X_1\).
After scaling the derivatives still belong to the scalar field
\(L\).

\begin{lemma}\label{lem:constantZ}
In such a horizontal basis the model of \(Z\) and its projection \(t\)
cannot both be defined over \(k\) in the given coordinates.
\end{lemma}

\begin{proof}
If both are defined over \(k\), the operator \(\delta\) in these
coordinates is defined over \(k\) as well. Equations
\eqref{eq:fixedZ} and \eqref{eq:horizontal} and the invertibility
of \(B_*\) put the images of \(1,x,y\) under \(-\delta^2\) in the
span of \(1,x^3,y^3\). The coefficients are unique and lie in \(k\)
by scalar extension. Hence each solution has three coordinates whose
cubes are linear combinations of those coordinates over \(k\).
The resulting algebra is spanned by monomials of degree at most two
in each variable. All coordinates are therefore algebraic over the
algebraically closed field \(k\), and lie in \(k\). Horizontality
now gives \(\Theta X_1=0\), a contradiction.
\end{proof}

\subsection{Two necessary equations at the pole}\label{sec:localZ}
The following calculation applies to both canonical models of \(Z\)
and after each of the horizontal scalings above. We work in geometric
completed fields and abbreviate \(d_{\Rrel}t\) to \(dt\) in local
calculations.

\begin{lemma}\label{lem:wildZ}
Choose a parameter \(w\) at \(R\) with \(dw=dt\). In the expansion
\[
 t=A_0w^{-9}+B_0w^{-6}+C_0w^{-3}+\text{constant}+w+O(w^3)
\]
the coefficients satisfy
\begin{equation}\label{eq:wildZ}
 B_0\ne0,\qquad A_0C_0+B_0^2=0,\qquad B_0^{10}=-A_0^7 .
\end{equation}
If \(x\) is unramified and finite at \(R\), put
\[
 z_0=x-x(R),\qquad v_0=(\delta x)(R),\qquad
 j_0=(\delta^2 x)(R)/v_0^2 .
\]
For principal part \(Az_0^{-9}+Bz_0^{-6}+Cz_0^{-3}\) of \(t\) one has
\begin{equation}\label{eq:localZ}
 B\ne0,\qquad A(C-Bj_0^3)+B^2=0,\qquad B^{10}v_0^3+A^7=0 .
\end{equation}
\end{lemma}

\begin{proof}
Since \(dt\) is a unit at \(R\), all negative powers in any parameter
have exponents divisible by three. Subtracting the principal part and
the constant from \(t\) gives a parameter \(w\) with \(dw=dt\).
In the normal closure the extension over the field of one sheet
is tame quadratic. Write \(w=z^2\). A generator \(\sigma\) of the
cyclic wild group of order nine has
\(\ord_z(\sigma z-z)=2\) by the first lower jump. Thus
\(\epsilon=\sigma w-w\) has order three. Since \(d\epsilon=0\),
\[
       \epsilon=c z^3+c_1z^6+\cdots,\qquad c\ne0 .
\]
Set \(H=\epsilon/w\). With common denominator \(1+H^9\), the
numerators of \((1+H)^{-j}-1\) for \(j=9,6,3\) are respectively
\[
             -H^9,\qquad H^3-H^9,\qquad -H^3+H^6-H^9 .
\]
In particular \(H^3\in z^3\vk[[z^9]]\) and
\(H^9\in z^9\vk[[z^{27}]]\). In
\((1+H^9)(\sigma t-t)\) only the leading coefficient \(c\) of
\(\epsilon\) contributes at \(z^{-9},z^{-3},z^3\). Terms of
order at least three in \(w\) make no contribution there.
Reading the three coefficients gives
\[
 -A_0c^9+B_0c^3=0,\qquad -B_0c^9-C_0c^3=0,\qquad
 c-C_0c^9=0 .
\]
It follows that \(B_0=A_0c^6,\ C_0=-A_0c^{12}\) and \(A_0c^{20}=-1\),
which prove \eqref{eq:wildZ}.

Finally \(z_0=v_0w-j_0v_0^2w^2+O(w^3)\). Substitution gives
\[
   A_0=A/v_0^9,\quad B_0=B/v_0^6,\quad
   C_0=(C-Bj_0^3)/v_0^3 .
\]
In particular the pole of order six contributes to the coefficient
at order three. Substitution in \eqref{eq:wildZ} gives
\eqref{eq:localZ}.
\end{proof}

We record how to use these equations after elimination. Suppose that
\(z\) is finite at \(R\), \(\zeta=z(R)\), and
\begin{equation}\label{eq:eliminateZ}
 0=c_0(z-\zeta)^9+T R_1(z)+T^2R_2(z)+O(T^3),\qquad
 c_0 R_1(\zeta)\ne0 .
\end{equation}
The order of \(T\) is nine, so \(z-\zeta\) is a parameter. Conversely,
if we know this last fact and \(c_0\ne0\), cancellation at order
nine forces \(R_1(\zeta)\ne0\). Dividing by \(T\) and substituting
once gives
\begin{equation}\label{eq:principalZ}
 t=-\frac{R_1(z)}{c_0(z-\zeta)^9}
                +\frac{R_2(z)}{R_1(z)}+O((z-\zeta)^9).
\end{equation}
In each application \(R_1(z)=U_0+U_3(z-\zeta)^3+U_6(z-\zeta)^6\).
With primes now denoting \(z\)-derivatives, the data in
\eqref{eq:localZ} for \(x=z\) are
\begin{equation}\label{eq:readZ}
 (A,B,C)=-\frac{1}{c_0}(U_0,U_3,U_6),\qquad
 v_0=\frac{U_0}{R_2'(\zeta)},\qquad
 j_0=-\frac{R_2''(\zeta)}{R_2'(\zeta)} .
\end{equation}
The denominators are nonzero since \(dt\) is a unit differential.

\subsection{The hyperelliptic quotient}\label{sec:hypZ}
Suppose first that \(Z\) is hyperelliptic. Its canonical system is
the pullback of the complete system of degree two on the quotient line. The reduced canonical
divisor \(D\) therefore consists of two distinct unramified fibres.
Over a finite separable extension \(L/K\) splitting \(D\) the quotient
has a rational point. Take a coordinate \(z\) putting these fibres at
\(0,\infty\), with \(z(O)=-1\). Then \(1,z,z^{-1}\) form a horizontal
basis. Indeed stability of the ideals in \(D\) makes \(\Theta z/z\)
regular everywhere, and stability at \(O\) makes its value there zero.

Write \(p=z(R)\ne0,\infty\), and denote the hyperelliptic involution
by a bar. The odd degree of \(t\) implies \(t\ne\bar t\). The form
\(d_{\Rrel}t\) is anti-invariant, so the trace \(t+\bar t\) has
zero derivative in \(z\). Its only possible pole is at \(p\), of
order at most nine, and it vanishes to order at least two at both
zero and infinity. Multiplication by \((z-p)^9\) leaves only the
powers \(z^3,z^6\). Pushing down \(\divi(t)\) gives the norm, hence
\begin{equation}\label{eq:doubleZ}
 (z-p)^9t^2+z^3(ez^3+d)t+bz^4(z+1)=0,\qquad b\ne0 .
\end{equation}
This allows cancellation when \(p=-1\). Applying \(\Theta\) and
using the independence of \(1,t\) over \(L(z)\) gives \(e,d,b\in L^3\).

\proofpart{The multiple root}
Put \(H=ez^3+d\). After removing the square factor \(z^4\) the
discriminant is
\[
 G=z^2H^2-b(z-p)^9(z+1),\qquad G'=-zH^2-b(z-p)^9 .
\]
It has degree ten with \(G(0)\ne0\). If \(H(p)=0\), removing a
square factor of degree at least six leaves degree at most four,
impossible for genus three. Since
\(G-(z+1)G'=z(1-z)H^2\), a multiple root can occur only at \(1\).
Ten simple roots would give genus four by Riemann--Hurwitz.
Consequently \(1\) is a multiple root, \(p\ne1\) and \(H(1)\ne0\).
As \(G''(1)=-H(1)^2\), the root is exactly double. This gives
\begin{equation}\label{eq:doubleRootZ}
                      (e+d)^2=-b(1-p^9).
\end{equation}

\proofpart{The local constraints}
Set \(X=p^3,\ W=eX+d\ne0,\ \sigma=(eX-d)/W\). Divide
\eqref{eq:doubleZ} by \(t^2\). In \eqref{eq:eliminateZ} we now have
\(c_0=1,\ \zeta=p,\ R_1=z^3H,\ R_2=bz^4(z+1)\).
Thus \(R_1(p)=XW\ne0\), and \eqref{eq:readZ} gives
\[
 (A,B,C)=(-XW,\sigma W,-e),\qquad
 v_0=\frac{W}{b(1-p)},\qquad j_0=\frac1{1-p}.
\]
In particular \(\sigma\ne0\). Since \(eX/W=-(1+\sigma)\)
and \(d/W=\sigma-1\), equations \eqref{eq:localZ} reduce to
\begin{equation}\label{eq:hypScaleZ}
 \sigma^2-\sigma-1+\frac{X\sigma}{1-X}=0,\qquad
 \sigma^{10}=X^7(1-X)(b/W^2)^3 .
\end{equation}
For \(N=\sigma^2-\sigma-1\) and \(D_*=\sigma^2+\sigma-1\), the
first equation gives \(N=XD_*\). Both are nonzero since
\(X\ne0\) and \(D_*-N=2\sigma\ne0\). Substitution into
\eqref{eq:doubleRootZ} gives
\[
 X=\frac N{D_*},\quad
 \frac{e+d}W=-\frac{\sigma^2+1}{N},\quad
 \frac b{W^2}=\frac{D_*^3(\sigma^2+1)^2}{\sigma^3 N^2}.
\]
Using \(ND_*=\sigma^4+1\) in the second equation of
\eqref{eq:hypScaleZ} yields
\[
             \sigma^{18}+(\sigma^4+1)(\sigma^2+1)^6=0 .
\]
This monic equation puts \(\sigma\) in \(k\), whence
\(p,e/W,d/W,b/W^2\in k\). Since \(W\in L^3\), replacing \(t\)
by \(t/W\) and dividing \eqref{eq:doubleZ} by \(W^2\) defines
both the curve and the projection over \(k\). This contradicts
Lemma~\ref{lem:constantZ}.

\subsection{The canonical quartic and its projection}\label{sec:quartZ}
Suppose now that \(Z\) is nonhyperelliptic. Choose
\[
              x=X_1-X_1(O),\qquad y=X_2-X_2(O).
\]
These coordinates are horizontal by \eqref{eq:fixedZ} and stability
of the ideal of \(O\). The canonical map \([1:x:y]\) embeds \(Z\)
as a smooth plane quartic, with line at infinity cutting out \(D\).
We work over \(K\) until a specified quadratic change of coordinates.

\proofpart{A pair of cubics}
Since the poles of \(T\) form \(2D+O\), the functions \(Tx,Ty\)
belong to \(\mathcal L_Z(3D)\). The ten monomials of degree at most
three are independent and span this space by Riemann--Roch. Hence
there is a unique pair of polynomials of degree at most three with
\begin{equation}\label{eq:cubicsZ}
        TV=\Phi(V),\qquad V=(x,y)^{\trans},\qquad
        \Phi=(P^\circ,Q^\circ)^{\trans}.
\end{equation}
Applying \(\Theta\) puts their coefficients in \(K^3\).
At least one coordinate vanishes simply at \(O\), where \(T\) has
a simple pole. Thus \(\Phi(0)\ne0\) and
\(G=xQ^\circ-yP^\circ\) has a nonzero linear part. It is the
quartic equation up to a scalar. If the two leading cubics shared
a direction, it would lie on the quartic at infinity and so belong
to \(D\). At that point at least one row of \(TV\) has pole order
three, contradicting the common vanishing of the leading forms.
Thus both leading forms have degree three and are independent.

The intersection \(P^\circ=Q^\circ=0\) has length nine by Bézout
and is supported at \(R\). Indeed every intersection point lies on
the quartic, away from infinity and \(O\), so \eqref{eq:cubicsZ}
forces \(T=0\). At \(R\) one entry of \(V\) is a unit. The quartic
equation and the corresponding cubic then generate the intersection
ideal locally, giving precisely \(\cO_{Z,R}/(T)\).

\proofpart{Trace and determinant}
Write \(J\) for the Jacobian matrix of \(\Phi\), and
\(D_G=(-G_y,G_x)^{\trans}\) for the tangent vector and its derivation.
The adjunction differential \(dx/(-G_y)=dy/G_x\) of the plane
quartic has divisor \(D\). Its ratio to \(d_{\Rrel}t\) is constant,
so \(D_G(t)\) is a nonzero scalar. On the curve,
\[
 D_G=\big((T-\operatorname{tr}J)I+J\big)V
      =\operatorname{adj}(TI-J)V .
\]
Differentiating \eqref{eq:cubicsZ} along \(D_G\) gives
\((TI-J)D_G=-D_G(T)V\). Thus \(D_G(t)=\det(TI-J)/T^2\).
At \(O\), where \(T\) has a pole and \(J\) is regular, the last
expression has value one. We obtain
\begin{equation}\label{eq:jacZ}
           \delta V=D_G,\qquad \det J=T\operatorname{tr}J .
\end{equation}

Let \(\Phi_j\) be the homogeneous part of degree \(j\).
The degree-four term of \(\det J\) vanishes, since the Jacobian
of \(\Phi_3\) kills the radial vector in characteristic three.
At \(O\), \eqref{eq:jacZ} forces the constant term of the trace
to vanish. At each of the four directions in \(D\), the determinant
has pole order at most three and \(T\) has pole order two. Thus
the quadratic part of the trace vanishes in four distinct directions
and is identically zero. Write \(\operatorname{tr}J=\ell_* V\)
for a scalar row \(\ell_*\). Then
\begin{equation}\label{eq:formZ}
 \det J=\ell_*\Phi,\qquad
 \Phi_3=\binom{a x^3+b y^3+d x^2y}{c x^3+e y^3-dxy^2}.
\end{equation}
The first identity holds as polynomials because both sides have
degree at most three. The second follows by equating the divergence
of \(\Phi_3\) to zero. Euler's identity gives
\begin{equation}\label{eq:EulerZ}
             \delta V=\Phi_3-\Phi_1+\Phi_0-(\ell_*V)V .
\end{equation}

\proofpart{Two degeneracies}
Write \(\Phi_1=M_1 V\). If \(d=0\), then \(\deg\det J\le2\).
Thus \(\ell_*\Phi_3=0\), so \(\ell_*=0\) by independence of
the two leading forms. The constant term gives \(\det M_1=0\).
Now \(\delta^2 V=-M_1\delta V\) by \eqref{eq:EulerZ}. Its entries
span at most one dimension, contrary to the independent cubes in
\eqref{eq:fixedZ} and the invertibility in \eqref{eq:horizontal}.

For \(d\ne0\), the change \(V\mapsto SV\) divides \(d\) by
\(\det S\), as follows from \(J_{\Phi_3}=d V(-y,x)\).
Normalize \(d=1\) over \(K^3\). If \(\ell_*=0\), write
\[
       \Phi_2=\binom{fx^2+gxy+h_2y^2}{i_2x^2+fxy+gy^2}.
\]
In \(\det J=0\) the cubic terms give \(i_2=h_2=0\), and the
quadratic terms give
\[
       M_1=\begin{pmatrix}fg&g^2\\-f^2&-fg\end{pmatrix}.
\]
Consequently \(\Phi(V)=\Phi_3(V-(g,-f)^{\trans})+v_*\) for a
constant vector \(v_*\). If \(v_*=0\), then \(J=0\) at the common
zero, forcing \(dG=0\) there. If \(v_*\ne0\), choose a nonzero row
annihilating \(v_*\). Its product with \(\Phi_3\) has a nonzero
mixed term, hence at least two distinct projective roots over
geometric constants. In each such direction \(\Phi_3\) is nonzero
and proportional to \(v_*\), so scaling gives a point where it is
\(-v_*\). This contradicts support at a single point.

\subsection{Normalizing the two cubics}\label{sec:normZ}
Now \(\ell_*\ne0\). A determinant-one change with first row
\(\ell_*\) keeps \(d=1\) and gives \(\operatorname{tr}J=x\).
Write
\[
 \Phi_2=\binom{fx^2+gxy+h_2 y^2}{i_2x^2+(1+f)xy+gy^2},\qquad
 M_1=\begin{pmatrix}l_0&m_0\\ n_0&-l_0\end{pmatrix}.
\]
Comparing the cubic, quadratic and constant terms in
\(\det J=P^\circ\) gives
\begin{equation}\label{eq:lowerZ}
 \begin{gathered}
 i_2=a,\qquad h_2=-b,\qquad n_0=-f^2+f+ag,\qquad m_0=bf+g^2,\\
 l_0=fg-g+ab,\qquad P^\circ(0)=-l_0^2-m_0n_0 .
 \end{gathered}
\end{equation}
The shear \(y_{\rm new}=y+\beta x\) keeps \(b\) and replaces
\(g,a\) by \(g-b\beta,a-\beta-b\beta^3\). Set the new \(a\) to
zero if \(b=0\), and the new \(g\) to zero otherwise.
The scaling \(x_{\rm new}=\mu x,\ T_{\rm new}=\mu T\)
changes \(b,g\) to \(\mu^2b,\mu g\). Finally write the old
coordinates as \(x+g,y-f\), using the coefficients after the
shear and scaling. From \eqref{eq:lowerZ} the new equations are
\begin{equation}\label{eq:normalZ}
 \begin{aligned}
 \mathsf P&=a x^3+x^2y+b(y^3-y^2)+(ab-g)x-a^2b^2+g^2,\\
 \mathsf Q&=c x^3+a x^2+x(y-y^2)+e y^3-(ab+g)y+q_0,\\
 (\mathsf P,\mathsf Q)&=T(x+g,y-f).
 \end{aligned}
\end{equation}
The quartic is \(G=(x+g)\mathsf Q-(y-f)\mathsf P\).
For the scaling alone, \(\widetilde G(\mu x,y)=\mu^2G(x,y)\)
and \(\widetilde t=t/\mu\), so \(\widetilde\delta=\mu\delta\).
The shear has determinant one and translations leave the derivatives
unchanged. Thus \(\delta V=(-G_y,G_x)^{\trans}\) still holds with
the new coordinates and derivation, as in \eqref{eq:jacZ}.

If \(b=g=0\), then \(a=0\) and \(\mathsf P=x^2y\).
Both lines meet \(\mathsf Q=0\) and there is no intersection at
infinity. Thus the unique intersection is the origin, where both
gradients vanish. This would make the quartic singular. There
remain two cases.
\begin{enumerate}[label=\textup{(\Roman*)}]
 \item \(b=0,\ g=1,\ a=0\). Here the scaling is over \(K^3\).
 \item \(b=-1,\ g=0\). Here \(\mu^2\in K^3\) and \(L=K(\mu)\)
 has degree at most two over \(K\). Since \(\mu\ne0\), applying
 \(\Theta\) to \(\mu^2\) gives \(\mu\in L^3\).
\end{enumerate}
In case \textup{(II)}, when the quadratic extension is nontrivial
its conjugation interchanges the choices of scale and acts by
\begin{equation}\label{eq:signZ}
 (x,y,T,t,a,c,e,f,q_0)\longmapsto(-x,y,-T,-t,-a,c,-e,f,-q_0).
\end{equation}
If \(a=0\) in this case, then
\(\mathsf P=y(x^2-y^2+y)\). Both components must contain the
one intersection with \(\mathsf Q=0\). Again it is the origin,
with both gradients zero. Therefore \(a\ne0\) in case \textup{(II)}.
All the coordinate changes used here are horizontal.

\subsection{The length-nine fibre in the two normal forms}\label{sec:fibreZ}
\proofpart{Case \textup{(I)}}
Here
\[
 \mathsf P=x^2y-x+1,\qquad
 \mathsf Q=cx^3+x(y-y^2)+e y^3-y+q_0 .
\]
The leading forms give \(ce\ne0\). On \(\mathsf P=0\) substitute
\(y=(x-1)/x^2\) to get
\[
 x^6\mathsf Q=c x^9+(q_0+1)x^6+(e-1)x^3-e .
\]
All roots are nonzero and supported at \(x(R)=\zeta\). Hence
\(q_0=-1,\ e=1,\ c\zeta^9=1\). In the general fibre,
\(x^2 y=(1+T)x+T-1\) gives
\[
 0=cx^9-1+T\big((f+1)x^6-x^3\big)+T^2(x^5-x^3)+T^3(x^3+1).
\]
The expression for \(y\) modulo \(T\) shows that \(x-\zeta\)
generates the maximal ideal of \(\cO_{Z,R}/(T)\). This is the
length-nine truncation of a smooth point, so \(x-\zeta\) has order
one. In particular the coefficient of \(T\) at \(\zeta\) is nonzero
by \eqref{eq:eliminateZ}. Set \(X_*=\zeta^3\) and \(E=(f+1)X_*\).
Equation~\eqref{eq:readZ} gives
\[
 \begin{gathered}
 (A,B,C)=-X_*^3\big(X_*(E-1),-(E+1), f+1\big),\\
 v_0^3=-(E-1)^3/X_*,\qquad j_0=-1/\zeta .
 \end{gathered}
\]
Thus \eqref{eq:localZ} becomes
\[
           E^2+E-1=0,\qquad X_*(E+1)^{10}+(E-1)^4=0.
\]
This puts \(E,X_*,c,f\) in \(k\), since \(E+1\ne0\). Both the
equation and its projection are constant in horizontal coordinates,
contradicting Lemma~\ref{lem:constantZ}.

\proofpart{Case \textup{(II)}}
Now \(\mathsf P=a x^3+x^2y-y^3+y^2-a x-a^2\), with \(a\ne0\).
To analyze this cubic over geometric constants take \(\theta^3=-a\).
Its affine singular point is \((\theta,\theta^2)\).
Putting \((x,y)=(\theta+v,\theta^2+\omega v)\) gives
\[
       \mathsf P=v^2\big((\omega+\theta)^2+v L_\omega\big),
       \qquad L_\omega=a+\omega-\omega^3.
\]
Since \(L_{-\theta}=-\theta\ne0\), no nonvertical line through
the singular point is a component. The vertical line is also excluded
by the coefficient of \(y^3\). A line component missing the singular
point would leave a conic of multiplicity two there, itself a union
of lines through the point. Thus the cubic is geometrically integral.
Its normalization is given by
\[
 \begin{aligned}
    X_\omega&=\theta L_\omega-(\omega+\theta)^2,&
    Y_\omega&=\theta^2 L_\omega-\omega(\omega+\theta)^2,\\
    x&=X_\omega/L_\omega,& y&=Y_\omega/L_\omega .
 \end{aligned}
\]
Indeed the three homogenized cubics have no common zero and the
slope gives a birational inverse. The preimage of the singular point
consists just of \(\omega=-\theta\), since the vertical direction maps
to \((\theta,\theta^2+1)\). An integral plane cubic with this
singularity is smooth elsewhere, by the arithmetic genus formula.

The pullback \(L_\omega^3\mathsf Q(X_\omega/L_\omega,Y_\omega/L_\omega)\)
homogenizes to a binary form of degree nine. There is no common zero
at infinity on the plane cubic. The pullback is therefore supported
at a single point of the normalization and is a scalar times the
ninth power of a linear form, including when the point has slope
infinity. Its coefficients at \(\omega^6,\omega^3\) are
\[
              -c+e\theta^3+1,\qquad -c\theta^3+q_0-\theta^3 .
\]
They must vanish. Putting \(h=ae\) eliminates \(\theta\) and gives
\begin{equation}\label{eq:typeIIZ}
 \begin{aligned}
 \mathsf P&=a x^3+x^2y-y^3+y^2-a x-a^2=T x,\\
 \mathsf Q&=(1-h)x^3+a x^2+x(y-y^2)+(h/a)y^3\\
           &\hspace{3em}{}+a y+a(1+h)=T(y-f).
 \end{aligned}
\end{equation}

\subsection{Elimination at the rational pole}\label{sec:elimZ}
We need the equations of the projection, including the first two
powers of \(T\) beyond its special fibre. For either eliminated
variable \(z=x,y\), write
\[
 p=\mathsf P-Tx=\sum_{j=0}^3p_j z^j,\qquad
 q=\mathsf Q-T(y-f)=\sum_{j=0}^3q_j z^j,\qquad
 {[ij]}=p_iq_j-p_jq_i .
\]
Use the eliminant
\begin{equation}\label{eq:bezZ}
 \mathcal R_{z}=a^3\det\begin{pmatrix}
 {[10]}&[20]&[30]\\
 {[20]}&[30]+[21]&[31]\\
 {[30]}&[31]&[32]
 \end{pmatrix}.
\end{equation}
The matrix is that of
\((p(z)q(z')-p(z')q(z))/(z-z')\) in the two power bases through
degree two. Hence the eliminant vanishes for a common root.
For \(N=h-a^2,\ L_0=N^2-h^3\), expansion at \(T=0\) gives
\[
 \begin{aligned}
 {[T^0]}\mathcal R_y&=-aL_0 x^9-a^4(L_0-N),\\
 {[T^0]}\mathcal R_x&= aL_0 y^9-a^7(L_0+N-1).
 \end{aligned}
\]
The leading coefficients are nonzero. They are, up to nonzero
scalars, the homogeneous resultant of the two leading forms, which
have no common direction. Equivalently, take the degree-three
parts of \(p,q\) in the Bézout matrix \eqref{eq:bezZ}. In particular
\(L_0\ne0\). With \(\zeta=x(R),\ \eta=y(R)\) we have
\begin{equation}\label{eq:poleZ}
      \zeta^9=-a^3\frac{L_0-N}{L_0},\qquad
      \eta^9=a^6\frac{L_0+N-1}{L_0}.
\end{equation}

Here the rationality of \(R\) over \(K\) is essential. We know
\(\zeta,\eta\in L\) and \(a,h\in L^3\). Differentiate the first
equation in \(L^3\) by \(\partial=d/d(u^3)\). Both \(\zeta^9\)
and \(a^3\) have derivative zero, so
\[
                0=\partial(N/L_0)
                 =-\frac{N^2+h^3}{L_0^2}\,\partial N .
\]
If \(N^2+h^3=0\), then \(N\ne0\) since \(L_0\ne0\).
Differentiating this vanishing factor gives \(\partial N=0\)
as well. Thus \(N\in L^9\). Introduce the scalars
\begin{equation}\label{eq:auxZ}
 \nu^3=N,\quad \nu\in L^3,\qquad
 \Delta=\nu^2-h,\qquad H=h+\nu^2,\qquad w=f-1-\nu .
\end{equation}
In the rest of the calculation \(w\) denotes this scalar. We have
\(\Delta^3=L_0\ne0\), and \eqref{eq:poleZ} gives
\begin{equation}\label{eq:cuberootZ}
       \zeta^3=-a(\Delta-\nu)/\Delta,\qquad
       \eta^3=a^2(\Delta+\nu-1)/\Delta .
\end{equation}
By \eqref{eq:signZ} and uniqueness of the cube root, \(h,\nu,f\)
are fixed by the possible quadratic conjugation. They therefore
belong to \(L^3\cap K=K^3\), using separability of \(L/K\).

\subsection{Fixed differentials and two local expansions}\label{sec:expZ}
We first determine the operator on the actual quartic. Use
\(G=x\mathsf Q-(y-f)\mathsf P\) from \eqref{eq:typeIIZ}, and
write \(V^{[3]}\) for the column of entrywise cubes. Then
\begin{equation}\label{eq:matrixZ}
 \begin{gathered}
 -\delta^2 V=M V^{[3]}+k_*,\\
 M=\begin{pmatrix}
    f^2+fh+f-a^2+1&(a^2-fh)/a\\
    -a(f^2-f+h)&f^2+f+h+1
    \end{pmatrix},\\
 k_*=\binom{a(f^2-fh-f+a^2)}{a^2(f^2+h+1)},\qquad
 \det M=(f-1)w^3 .
 \end{gathered}
\end{equation}
For a direct verification put \(\mathbf b=(-G_y,G_x)^{\trans}\).
The polynomial identity before restriction to \(G=0\) is
\[
     J_{\mathbf b}\mathbf b+M V^{[3]}+k_*=\binom{x}{y-f-1}G ,
\]
where \(J_{\mathbf b}\) is the Jacobian matrix of \(\mathbf b\).
The determinant in \eqref{eq:matrixZ} is
\((f-1)(f^3+a^2-h-1)\), giving the stated expression by
\eqref{eq:auxZ}. Comparing the coefficients of \(x^3,y^3\) in
\eqref{eq:fixedZ} and \eqref{eq:horizontal} now gives
\begin{equation}\label{eq:invertZ}
             B_*^{[3]}=B_* M,\qquad f-1\ne0,\qquad w\ne0 .
\end{equation}
Here \(B_*\) is invertible because it comes from the two original
differentials, expressed in the current horizontal coordinates.

\proofpart{The expansion in \(x\) when \(H\ne0\)}
Eliminate \(y\) in \eqref{eq:bezZ}. Write \(R_j=[T^j]\mathcal R_y\),
and expand \(R_1\) at \(x=\zeta\) as in \eqref{eq:readZ}.
Using \eqref{eq:cuberootZ} gives
\begin{equation}\label{eq:tableXZ}
 \begin{aligned}
 \Delta^2 U_0&=a^3 w H^3,&
 \Delta U_3&=a^2 H^2(\Delta+\nu w),\\
 U_6&=-ah(hw-\nu\Delta).
 \end{aligned}
\end{equation}
For clarity, the coefficients of \(R_1\) at \(x^6,x^3,1\) before
translation and the derivative of \(R_2\) are
\[
 \begin{aligned}
 {[x^6]}R_1&=-ah(fh+a^2+h),\\
 {[x^3]}R_1&=a^2(-fa^2+fh^2+fh+a^2h+a^2-h^2-h),\\
 {[1]}R_1&=-a^3(fa^2+fh^2+fh+a^2 h+a^2),\\
 R_2'(x)&=\big(ah^2x^3-a^2(a^2-h^2-h)\big)x+a^2(a^2-h)x^3+a^5.
 \end{aligned}
\]
These follow by expanding the three-by-three determinant. For
example \(U_3=[x^3]R_1-\zeta^3[x^6]R_1\). Replacing \(x^3\)
by \(\zeta^3\) in \(R_2'\) gives \(a^2 H^2(\nu x-a)/\Delta\).
This replacement preserves the value and first derivative at \(\zeta\).

Since \(H\ne0\), we have \(U_0\ne0\) by \eqref{eq:invertZ}, and
\((\nu\zeta-a)^3=aH^2/\Delta\ne0\). In \eqref{eq:eliminateZ}
we have \(c_0=-a\Delta^3\). Thus \(x-\zeta\) is a parameter,
and \eqref{eq:readZ} gives
\begin{equation}\label{eq:poleXZ}
 \begin{aligned}
 A&=a^2 wH^3/\Delta^5,& B&=aH^2(\Delta+\nu w)/\Delta^4,\\
 C&=-h(hw-\nu\Delta)/\Delta^3,& v_0^3&=a^2 w^3H/\Delta^2,\\
 j_0&=-\nu/(\nu\zeta-a),& C-Bj_0^3&=H(\nu+w)/\Delta^2 .
 \end{aligned}
\end{equation}
Substituting in \eqref{eq:localZ} yields
\begin{equation}\label{eq:twoZ}
     \Delta^2=H w^2,\qquad
     a^2w^4\Delta^7+(\Delta+\nu w)^{10}=0 .
\end{equation}
Indeed the first equation uses
\(w\Delta(\nu+w)+(\Delta+\nu w)^2=\Delta^2-H w^2\).
The second follows by multiplying \(B^{10}v_0^3+A^7\) by
\(\Delta^{42}/(a^{12}w^3 H^{21})\).

\proofpart{The expansion in \(y\) when \(H=0\)}
Here \(h=-\nu^2,\ \Delta=-\nu^2,\ a^2=-\nu^2(\nu+1)\)
and \(\eta=-(\nu+1)\). In particular \(\nu(\nu+1)\ne0\).
The \(x\)-calculation would have \(U_0=0\). Instead eliminate
\(x\) in \eqref{eq:bezZ}, taking \(R_j=[T^j]\mathcal R_x\).
Expand \(R_1\) in \(y-\eta\) and substitute
\(a^2=h-\nu^3,\ f=1+\nu+w,\ h=-\nu^2\). The coefficients are
\begin{equation}\label{eq:tableYZ}
 \begin{aligned}
 U_0&=\nu^5w(\nu+1)^3,\\
 U_3&=\nu^5(w-\nu)(\nu+1)^2,\\
 U_6&=\nu^5(\nu+1)\big(\nu^2-(\nu-1)w\big).
 \end{aligned}
\end{equation}
Replacing \(y^3\) by \(\eta^3\) in \(R_2'(y)\) gives
\(a\nu^6(\nu+1)^2(y+\nu-1)/\Delta\). We now have
\(c_0=a\Delta^3,\ U_0\ne0\), so \(y-\eta\) is a parameter,
and \(j_0=-1\). The first equation in \eqref{eq:localZ}
gives \(U_0(U_6+U_3)+U_3^2=0\). After cancellation of
\(\nu^{10}(\nu+1)^4\), this says
\[
 0=w\big(\nu^2-(\nu-1)w\big)+(w-\nu)^2+w(w-\nu)(\nu+1)=\nu^2 ,
\]
a contradiction. Hence \eqref{eq:twoZ} holds in every remaining case.

\proofpart{The remaining parameters}
We are treating both alternatives from Section~\ref{sec:pair}. Until
Section~\ref{sec:finishZ}, \(m\) denotes a parameter independent
of the tower index. Put
\[
                    r=-\Delta/w\ne0,\qquad m=\nu/r .
\]
Both belong to \(K^3\). Equations \eqref{eq:auxZ} and
\eqref{eq:twoZ} give
\begin{equation}\label{eq:parametersZ}
 \begin{gathered}
 H=r^2,\qquad h=r^2(1-m^2),\qquad w=r(1+m^2),\\
 f=1+r(m-1)^2,\qquad a^2=r^2(1-m^2-m^3r),\\
 a^2 w=r^3(m-1)^{10}.
 \end{gathered}
\end{equation}
The last equality follows on substituting \(\Delta=-rw,\ \nu=rm\)
into the second equation of \eqref{eq:twoZ} and cancelling \(r^7w^{10}\).
In particular \(1+m^2\ne0\) and \(m\ne1\). Subtracting
\((m-1)^{10}\) from \((1-m^2-m^3r)(1+m^2)\) gives
\(m((1-m)((1-m)^2+m^8)-m^2(1+m^2)r)\). Only for \(m\ne0\)
do we conclude that
\begin{equation}\label{eq:rZ}
                 r=\frac{(1-m)((1-m)^2+m^8)}{m^2(1+m^2)} .
\end{equation}
When \(m=0\), \(a^2=r^2\) and we keep \(r\) as a parameter.

\Needspace{15\baselineskip}
\subsection{Descent of the two rows}\label{sec:descentZ}
We next use the field of definition of the original differentials.
Set
\[
 S=\operatorname{diag}(1,r/a),\qquad
 B^\natural=r^{-1}B_* S^{-1},\qquad
 M^\natural=r^{-2}SM(S^{[3]})^{-1}.
\]
Then
\begin{equation}\label{eq:rowsZ}
 (B^\natural)^{[3]}=B^\natural M^\natural,\qquad
                     B^\natural\in\GL_2(K).
\end{equation}
The first assertion follows from \eqref{eq:invertZ}. For the
second, the two relative differentials \(X_i\,d_{\Rrel}t\)
are defined over \(K\) and were unchanged by the rescaling of
\(t\). In (b) this uses the original \(K\)-rationality of
the three-torsion class in Section~\ref{sec:pair}.
The two basis differentials
\[
                  x\,d_{\Rrel}t,\qquad (r/a)y\,d_{\Rrel}t
\]
are invariant under \eqref{eq:signZ}. In the first one both \(x,t\)
change sign. In the second both \(a,t\) change sign and \(r,y\)
are fixed. The remaining line spanned by \(d_{\Rrel}t\) is preserved.
By uniqueness of coordinates the two columns of \(B_*S^{-1}\)
are fixed. This proves descent to \(K\), also when no quadratic
extension is needed. In fact the entries lie in \(K^3\) by
horizontality.

Put \(I=1+m^2,\ J=1+m-m^4,\ D_*=(1-m)^{10}/I=a^2/r^2\).
Substitution of \eqref{eq:parametersZ} in \eqref{eq:matrixZ} yields
\begin{equation}\label{eq:arithZ}
 \begin{gathered}
 M^\natural=
 \begin{pmatrix}
 (m-1)^4+rJ&-JD_*\\
 -(f^2-f+h)/r&\big((m-1)^4+1-m^2\big)D_*
 \end{pmatrix},\\
 \det M^\natural=(m-1)^{12}I^2 .
 \end{gathered}
\end{equation}
For example, the determinant is \(r^{-4}D_*(f-1)w^3\).
The square in this formula and the rationality in \eqref{eq:rowsZ}
are both needed below.

\subsection{The splitting field and the obstruction of order six}\label{sec:orderZ}
We use \(K_*\) for a parameter field over \(k\), reserving \(K_0\)
for \(\FF_3(u)\) as in Section~\ref{sec:intro}.

\begin{lemma}\label{lem:sixZ}
Let \(K_*=k(\sigma)\subseteq k(u)\) with \(\sigma\) nonconstant.
Suppose \(M_*\in\GL_2(K_*)\) has square determinant in \(K_*\),
and \(B_0\in\GL_2(k(u))\) satisfies \(B_0^{[3]}=B_0 M_*\).
Then \(F_*=K_*(B_0)\) is finite Galois over \(K_*\), and
\(6\nmid[F_*:K_*]\).
\end{lemma}

\begin{proof}
Over an algebraic closure write a solution row of
\(b^{[3]}=bM_*\) as \(c B_0\). The equation is equivalent to
\(c^{[3]}=c\). Thus the nine rows of \(\FF_3^2 B_0\) exhaust
the solutions, all in \(F_*\). The coordinate algebra is finite
because cubes reduce to linear terms. Its Jacobian is invertible
because \(M_*\) is. Thus the coordinates are separable over \(K_*\).
Their conjugates are among the same nine rows, giving normality.

The Galois group acts faithfully on the two-dimensional solution
space. Since \((\det B_0)^2=\det M_*\) and the latter is a square
in \(K_*\), we have \(\det B_0\in K_*\). Thus the group embeds in
\(\operatorname{SL}_2(\FF_3)\). If its order were divisible by six,
Cauchy's theorem would give elements of order two and of order
three. An involution is diagonalizable in characteristic three.
The determinant-one condition forces every nonidentity involution
in this group to be \(-I_2\). It is central, so its product with
the order-three element has order six.

On the other hand, \(K_*\subseteq F_*\subseteq k(u)\). Lüroth's
theorem gives \(F_*=k(z)\) without any separability assumption on
\(k(u)/K_*\). The group fixes \(k\), hence embeds in
\(\operatorname{PGL}_2(k)\). A diagonalizable element of finite
projective order has order equal to that of an eigenvalue ratio,
prime to three. A nondiagonalizable element has a representative
\(I_2+N\) with \(N^2=0\ne N\), and projective order three.
There is no element of order six. This proves the lemma.
\end{proof}

We apply the lemma to \(B_0=B^\natural,\ M_*=M^\natural\) in
each nonconstant case. Write \(d_{ij}=M^\natural_{ij}\) and
\(b=d_{12}\). When \(b\ne0\), a solution row \((X,Y)\) has
\(X=(Y^3-d_{22}Y)/b\), and elimination gives
\begin{equation}\label{eq:scalarZ}
 \begin{gathered}
 Y^9-P_*Y^3+Q_*Y=0,\\
 P_*=d_{22}^3+d_{11}b^2,\qquad Q_*=(\det M^\natural)b^2 .
 \end{gathered}
\end{equation}
Projection onto \(Y\) is injective, so the nine roots all lie
in \(F_*=K_*(B^\natural)\) and generate it. This is the splitting
field in the original rational function field. We normalize every
base valuation to take value one on a local parameter.

\proofpart{The case \(m=0\) with \(r\) nonconstant}
Take \(K_*=k(r)\). From \eqref{eq:arithZ},
\(d_{11}=1+r,\ b=-1,\ d_{22}=-1,\ \det M^\natural=1\).
Thus \(P_*=r,\ Q_*=1\). At \(r=\infty\) some root has negative
valuation, since otherwise all coefficients would be integral.
Its valuation \(v\) satisfies \(9v=3v-1\), or \(v=-1/6\).
The ramification index is divisible by six, hence so is
\([F_*:K_*]\), contradicting Lemma~\ref{lem:sixZ}.

\proofpart{The case of nonconstant \(m\)}
Here \(K_*=k(m)\) contains \(r\) by \eqref{eq:rZ}. The matrix
in \eqref{eq:arithZ} is defined over \(K_*\), its determinant is
a square there and \(b=-JD_*\ne0\) as a rational function.
The valuations at two places of this field are
\begin{equation}\label{eq:placesZ}
 \begin{array}{c|rrrrrr}
       &r &d_{11}&b&d_{22}&P_*&Q_*\\ \hline
 m=0   &-2&-2&0&0&-2&0\\
 m=1   & 1& 1&10&11&21&32
 \end{array}
\end{equation}
Indeed \(J\) and \(I\) are units at both places. Use
\eqref{eq:rZ} and
\((m-1)^4+1-m^2=(m-1)(m^3-m+1)\). The two terms of
\(P_*\) have different valuations in each row. This calculation
uses places of the parameter field and requires no smooth
specialization of the cover there.

At \(m=0\) a negative root valuation exists as before, and
\(9v=3v-2\) gives \(v=-1/3\). At \(m=1\) the minimum of
\(9v,21+3v,32+v\) must be attained twice for each nonzero root.
This leaves \(v=7/2\) or \(11/2\), since at \(v=4\) the middle
term alone is minimal. In a finite extension the value group is
\(\frac1e\Z\) for ramification index \(e\). The two places force
indices divisible by three and two, respectively. Both divide
the degree of the same finite Galois extension \(F_*/K_*\).
This again contradicts Lemma~\ref{lem:sixZ}.

\proofpart{Constant parameters}
If \(m\ne0\) is constant, \eqref{eq:rZ} puts \(r\) in \(k\).
If \(m=0\), we have already excluded nonconstant \(r\).
Then \eqref{eq:parametersZ} gives \(f,h,a^2\in k\), hence \(a\in k\).
Equation~\eqref{eq:typeIIZ} defines the quartic and its projection
over \(k\) in horizontal coordinates. Lemma~\ref{lem:constantZ}
gives the contradiction also when \(J=0\), since this last step
uses no division by \(b\). Both canonical models have now been
excluded.

\Needspace{18\baselineskip}
\subsection{Return to the fixed-point tower}\label{sec:finishZ}
We now restore \(m\) as the length index.

\begin{proof}[Proof of \eqref{eq:lineD}--\eqref{eq:stableD} in Theorem~\ref{thm:D}]
Proposition~\ref{prop:rank} gives \(h_1\le2\).
Each alternative of Section~\ref{sec:pair} yields the two
differentials of Section~\ref{sec:rows}.
Sections~\ref{sec:localZ}--\ref{sec:orderZ} contradict their
existence before using the common residue test. Thus (a) is
impossible and \(h_1\le1\). If \(h_1=1\), the exclusion of (b)
gives \(d_K=1\), since \(D_1\) has order three. In particular
\(J[3](K)=\FF_3D_1\). This is a statement about points over
\(K\). The condition \(h_1=d_K=1\) alone supplies no
involution in this proof. To globalize a single generic
solution, one must still find a representative regular on the
original \(U\), checking every vertical component there.
For the correction by base logarithms in
Section~\ref{sec:residuepair}, this requires common residues.

\proofpart{The first kernel}
By Theorem~\ref{thm:A},
\[
  \cK_1\simeq(E_1\otimes_{\FF_3}k)^{\tau\otimes\varphi},
  \qquad \rho=\tau\otimes1=1\otimes\varphi^{-1}.
\]
If \(h_1=0\), then \(\cK_1=0\). Otherwise choose a basis \(e\)
of \(E_1\), so \(\tau e=\varepsilon e\) with
\(\varepsilon\in\{1,-1\}\). The invariant coefficients solve
\(\varepsilon c^3=c\), giving a line over \(\FF_3\) on which
\(\rho\) acts by \(\varepsilon\). This proves \eqref{eq:lineD}.

On the full path quotient \eqref{eq:path} the return is left shift.
For \(r=1\) or \(2\) according to the sign, write
\((1-\sigma^r)\beta=(1-F\sigma)y\). Solve
\((1-\sigma^r)w=y\) along each residue class, using the full
product of paths. Then \(\beta-(1-F\sigma)w\) is \(r\)-periodic.
For the negative sign no nonzero class is fixed by the return,
so its least possible period is two. For the positive sign it is one.

\proofpart{The Picard term when \(\cK_1\ne0\)}
Assume now that \(\cK_1\ne0\), so \(h_1=d_K=1\).
In \eqref{eq:vertseq} the vertical term is torsion-free.
Indeed the units on the generic open curve are \(K^\times v^{\Z}\)
and the principal vertical relations are the full fibres,
each with multiplicity vector \(\mbf{1}\). For a three-torsion
class in \(J(K)/\langle D_0\rangle\), write \(3T_0=jD_0\).
By \eqref{eq:tame} and the noncube hypothesis, \(3\mid j\).
Then
\[
       T_0-(j/3)D_0\in J[3](K)=\FF_3D_1
                                      \subseteq\langle D_0\rangle .
\]
Thus the quotient has no three-torsion. In particular the
target in \eqref{eq:picinject} is zero. This proves
\(\Pic(U)[3^\infty]=0\) and completes \eqref{eq:rationalD}.

\proofpart{Stabilization}
Lemma~\ref{lem:Pic}, specifically the injection
\eqref{eq:higher}, now gives \(E_m[3]=E_1\) under the indicated
power map. Thus every \(E_m\) is finite cyclic of order three
or nine, since the degree-nine trace kills it. For \(m\ge2\)
the subgroup of \(\Pic(U)/9\) in \eqref{eq:depthtwo} is zero.
It follows that \(E_m\) is precisely the image of \(E_2\)
under the \(3^{m-2}\)-power map, and \(|E_m|=|E_2|\).

\Needspace{14\baselineskip}
The semilinear descent in \eqref{eq:A} identifies the scalar
extensions of \(\cK_m\) and \(E_m\) to \(W_m(k)\). The dimensions
over \(k\) of the successive quotients by powers of three
recover the lengths of the cyclic summands. Hence each \(\cK_m\) is cyclic
of order \(|E_m|\). On the original tower the upward maps of
\eqref{eq:updown} are injective by Theorem~\ref{thm:A}. Equality
of orders makes them isomorphisms from length two onwards.
This argument needs no identification of the two upward maps
on individual representatives. The downward maps are reductions,
whose composites with the upward maps are multiplication by three.

The automorphism groups of \(\Z/3\) and \(\Z/9\) have exponent
dividing six. Thus \(\rho^6=1\) on the stable kernel.
Applying the full-product construction above with \(r=6\)
gives a six-periodic representative of every class in each
\(\cK_m\). The calculation imposes no periodicity condition
on the witness for vanishing. This proves \eqref{eq:stableD}.
\end{proof}

\section{Scope of the results}\label{sec:scope}
Theorem~\ref{thm:A} applies to arbitrary smooth affine bases of
finite type over \(\FF_3\) and finite étale surjections.
The stabilization statement uses the particular Laurent base.
Theorem~\ref{thm:B} distinguishes the two marked coordinates
and their generic Jacobian. Theorem~\ref{thm:C} bounds every
input, including the additional classes detected at higher lengths.
The noncube hypothesis is used both in the two residue equations and
in the adjustment of rational divisor classes. In degree nine it also
separates the two endpoint derivations. When \(\cK_1\ne0\),
the rational three-torsion result in \eqref{eq:rationalD}
eliminates the higher Picard contribution. When \(\cK_1=0\)
we must retain \eqref{eq:higher} and \eqref{eq:depthtwo}.
In that case the argument gives the general bound in
\eqref{eq:D} and leaves open the structure at higher lengths.

The arguments here leave three questions unresolved. The first is whether \(h_1=1\) occurs
for a cover satisfying the hypotheses of Theorem~\ref{thm:D}.
Even under that hypothesis, the argument does not decide which
of the orders three and nine in \eqref{eq:stableD} can occur.
The second is the corresponding divisibility question for general
degree-nine projections with group \(\PSL_2(8)\) outside these
hypotheses. For the third, define
\[
 e_2=\min\{[C:A]: C/A\ \text{connected finite étale},
                         \ \lambda_C\in9T(C)\}.
\]
This set is nonempty. The triangular equation
\((1-\varphi^2)w=[u]_2\) has unit diagonal derivatives. It gives a
finite étale cover of the \(u\)-line of degree \(81\), connected
over \(k\) by the translation calculation in Section~\ref{sec:trans}.
Its pullback to \(X\) is its product with \(\Gm\).
The pair \((wL,F(wL))\)
repeated in \(Q_2\) solves the difference equation for \(\lambda\).
The trace and Lemma~\ref{lem:words} force every degree in the set
to be divisible by nine. This argument does not decide whether \(e_2=9\) in general.

\clearpage
\section*{Author contributions, AI assistance and review}
\addcontentsline{toc}{section}{Author contributions, AI assistance and review}
Rui Hao directed the research on base-change kernels in the fixed-point towers of topological Hochschild homology in characteristic three.

OpenAI's ChatGPT and Codex assisted with the mathematical development, internal checks of the arguments, computational checks, drafting and typesetting. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review. This manuscript makes no claim of priority.

\end{document}